\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=72bp,vmargin=72bp]{geometry}
\usepackage{amsmath,amsthm}
\makeatletter
\providecommand{\IfClassLoadedTF}{\@ifclassloaded}
\makeatother
\IfFileExists{latexml.sty}{\usepackage{latexml}}{\newif\iflatexml}
\iflatexml\else%

\newtheoremstyle{statementstyle}{0pt}{0pt}{\normalfont}{}{}{}{\newline}{%
\Heading{\thmname{#1}\thmnumber{~#2}}{\thmnote{#3}}}
\NewCommandCopy{\Declare}{\newtheorem}
\RenewDocumentCommand{\newtheorem}{s m}{%
  \theoremstyle{statementstyle}
  \AddToHook{env/#2/before}{
  \begin{statementframe}}
    \AddToHook{env/#2/after}{
  \end{statementframe}}
  \IfBooleanTF{#1}{\Declare*{#2}}{\Declare{#2}}%
}
\fi
\newcommand{\PaperTitle}{Sharp separation bounds and Euclidean distortion in Lebesgue spaces}
\newcommand{\PaperAuthor}{Karan Tandon}
\newcommand{\PaperDepartment}{Department of Computer Science}
\newcommand{\PaperUniversity}{Princeton University}
\newcommand{\PaperDate}{1 January 2027}

\usepackage{amsmath}
\providecommand{\tightlist}{\setlength{\itemsep}{0pt}\setlength{\parskip}{0pt}}
\iflatexml\else%
\usepackage{fix-cm}
\usepackage[T1]{fontenc}
\usepackage{tgpagella}
\usepackage[scale=0.94]{FiraSans}
\usepackage[scale=0.94]{FiraMono}
\usepackage{libertinust1math}
\usepackage[stretch=35]{microtype}
\usepackage{ragged2e}
\newcommand{\HeadingEmphasis}{\sffamily\bfseries}
\AddToHook{begindocument/end}{%
  \fontdimen3\font=1.5\fontdimen3
  \fontdimen4\font=1.5\fontdimen4
}
\AtBeginDocument{%
  \let\Normal\normalsize
  \renewcommand{\normalsize}{\Normal\fontsize{12bp}{16bp}\selectfont}
  \normalsize
  \justifying{}
  \setlength{\emergencystretch}{2em}
  \setlength{\parindent}{15bp}
}

\usepackage{mdframed}
\newlength{\RuleWidth}
\newlength{\StatementInset}
\newcounter{statementnumber}[section]
\renewcommand{\thestatementnumber}{\thesection.\arabic{statementnumber}}
\makeatletter
\newcommand{\AfterHeading}{\@afterindentfalse\@afterheading}
\makeatother
\newmdenv[
  leftline=true,rightline=false,topline=false,bottomline=false,
  linecolor=accent,linewidth=\RuleWidth,
  innerleftmargin=\dimexpr\StatementInset-\RuleWidth\relax,
  innerrightmargin=0pt,innertopmargin=0pt,innerbottommargin=0pt,
  skipabove=12bp,skipbelow=12bp
]{statementframe}
\newcommand{\Heading}[2]{%
  {\sffamily\fontsize{14bp}{20bp}\selectfont
    {\bfseries\color{accent}#1}\hspace{9.1bp}%
  \HeadingEmphasis{}#2}%
}

\renewenvironment{proof}[1][\proofname]{%
  \par\addvspace{12bp}
  \pushQED{\qed}%
  \noindent{\sffamily\bfseries\color{accent}#1.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}
\newenvironment{statementblock}[3]{%
  \begin{statementframe}
    \refstepcounter{statementnumber}\label{thm:#2}
    \noindent\hypertarget{result:#2}{}%
    \bookmark[rellevel=1,keeplevel,dest=result:#2]
    {#1 \thestatementnumber\space #3}%
    \Heading{#1~\thestatementnumber}{#3}\par
    \nobreak\vspace{4bp}%
    \AfterHeading%
  }{%
  \end{statementframe}%
}
\newcommand{\prooflink}[2]{%
  \par\nobreak\vspace{4bp}
  \noindent{\fontsize{12bp}{16bp}\selectfont\sffamily
    \hyperlink{proof:#1}{#2 on
  page~\pageref*{proof:#1}}}%
}
\newenvironment{namedproof}[3]{%
  \par\addvspace{12bp}
  \pushQED{\qed}
  \noindent\hypertarget{proof:#2}{}\label{proof:#2}%
  {\sffamily\bfseries\hyperlink{result:#2}{#3 of
  #1~\ref*{thm:#2}}.}\par\nobreak%
  \AfterHeading%
}{%
  \popQED\par\addvspace{12bp}
}

\usepackage{xcolor,titlesec,fancyhdr}
\usepackage{tikz}
\usepackage[labelfont=bf]{caption}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{bookmark}
\definecolor{accent}{HTML}{00605A}
\definecolor{secondaryink}{HTML}{525252}
\definecolor{ink}{HTML}{171717}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={\PaperAuthor},
  pdfdisplaydoctitle=true,pdflang=en-US,colorlinks,allcolors=accent,
bookmarksnumbered=true}
\newcommand{\Running}{%
  \ifnum\PreviousTotalPages<8\relax\else
  \ifnum\value{page}>1\relax
  {\sffamily\fontsize{10bp}{14bp}\selectfont\color{secondaryink}%
    \sbox{0}{\FirstMark{2e-left}}%
  \ifdim\wd0>\linewidth\relax Section~\thesection\else\usebox{0}\fi}%
  \fi
  \fi
}
\let\FootnoteSize\footnotesize
\renewcommand{\footnotesize}{\FootnoteSize\fontsize{10bp}{14bp}\selectfont}
\renewcommand{\footnoterule}{%
  \kern-8bp
  {\color{secondaryink}\hrule width 72bp height 0.5bp}%
  \kern\dimexpr8bp-0.5bp\relax
}
\titlespacing*{\section}{0pt}{20bp}{8bp}
\titlespacing*{\subsection}{0pt}{20bp}{8bp}
\titlespacing*{\subsubsection}{0pt}{20bp}{8bp}

\titleformat{\section}
{\sffamily\fontsize{16bp}{20bp}\selectfont\bfseries\raggedright}
{\color{accent}\thesection}{10.4bp}{}
\titleformat{\subsection}
{\sffamily\fontsize{14bp}{20bp}\selectfont\bfseries\raggedright}
{\thesubsection}{9.1bp}{}
\titleformat{\subsubsection}
{\sffamily\fontsize{12bp}{16bp}\selectfont\bfseries\raggedright}
{\thesubsubsection}{7.8bp}{}
\newcommand{\Leaf}{%
  \pgfpathmoveto{\pgfpointxy{0.02}{0.02}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.98}{0.02}}{\pgfpointxy{0.98}{0.98}}
  \pgfpathquadraticcurveto{\pgfpointxy{0.02}{0.98}}{\pgfpointxy{0.02}{0.02}}
  \pgfusepath{fill}
}
\newcommand{\Corner}{%
  \begin{tikzpicture}[x=0.2\Side,y=-0.2\Side]
    \foreach \i in {0,...,4}{
      \foreach \j in {0,...,4}{
        \ifnum\numexpr\i+\j\relax<5
        \pgfmathtruncatemacro{\tone}{100-13*(\i+\j)}
        \begin{scope}[shift={(-1-\i,\j)},
          rotate around={90*(\i+\j):(0.5,0.5)},color=accent!\tone]
          \Leaf
        \end{scope}
        \fi
      }
    }
  \end{tikzpicture}%
}
\newlength{\Side}
\newlength{\Bloom}
\newcommand{\Divider}{%
  \noindent\makebox[\linewidth][s]{%
    \color{accent}\leaders\hrule height 0.75bp\hfill
    \kern8bp
    \raisebox{\dimexpr(0.75bp-\height)/2\relax}[0pt][0pt]{%
      \begin{tikzpicture}[x=0.35355\Bloom,y=0.35355\Bloom]
        \foreach \angle in {45,135,225,315}{
          \begin{scope}[rotate=\angle]
            \Leaf
          \end{scope}
        }
      \end{tikzpicture}%
    }%
    \kern8bp
    \leaders\hrule height 0.75bp\hfill
  }\par
}
\newcommand{\Byline}[2]{%
  \par\addvspace{20bp}
  {\fontsize{13bp}{20bp}\selectfont
  {\color{accent}\bfseries#1}, #2\par}
}
\renewcommand{\maketitle}{%
  \begingroup
  \sffamily\raggedright{}
  {\fontsize{12bp}{16bp}\selectfont\color{secondaryink}\PaperDate%
    \ifdim\Side>0pt\relax
    \hfill
    \raisebox{\dimexpr\fontcharht\font`0-\height\relax}[0pt][0pt]{%
    \Corner}%
    \fi
  \par}
  \addvspace{8bp}
  {\fontsize{22bp}{28bp}\selectfont\bfseries
    \ifdim\Side>0pt\relax
    \addtolength{\linewidth}{-\dimexpr\Side+8bp\relax}
    \setlength{\hsize}{\linewidth}
    \fi
    \setlength{\rightskip}{0pt plus \linewidth}
    \setlength{\parfillskip}{0pt}
  \PaperTitle\par}
  \Byline{\PaperAuthor}
  {\PaperDepartment, \PaperUniversity}
  \endgroup
}
\renewenvironment{abstract}{%
  \par\addvspace{20bp}
  \pdfbookmark[1]{\abstractname}{abstract}
  \noindent{\sffamily
    \fontsize{16bp}{20bp}\selectfont\bfseries
  \color{accent}\abstractname\par}
  \nobreak\vspace{4bp}
  \setlength{\parindent}{0pt}
  \setlength{\parskip}{8bp}
  \ignorespaces%
}{%
  \par\nobreak\vspace{12bp}
  \setlength{\parskip}{0pt}
  \nointerlineskip\Divider%
}
\fi
\iflatexml%
\usepackage{amssymb}
\usepackage{xcolor}
\definecolor{accent}{HTML}{00605A}
\usepackage{hyperref}
\title{\PaperTitle}
\author{\PaperAuthor\\\PaperDepartment, \PaperUniversity}
\date{\PaperDate}

\theoremstyle{definition}

\newenvironment{statementblock}[3]{%
  \begin{#1}[#3]\label{thm:#2}%
    \def\End{
  \end{#1}}%
}{\End}

\newcommand{\prooflink}[2]{\par\hyperlink{proof-#1}{#2}\par}
\newenvironment{namedproof}[3]{%
  \begin{proof}[\hypertarget{proof-#2}{\mbox{}}#3 of #1~\ref{thm:#2}]%
  }{
\end{proof}}
\fi
\begin{document}
\iflatexml\else%
\raggedbottom{}
\color{ink}
\fi

\maketitle
\begin{abstract}
  How often must a random partition separate nearby points?
How much must a single Euclidean embedding stretch some pair
to preserve distances at every scale? We answer two conjectures
about the worst costs on subsets of $L_p$ with at most $n$
points, where $n\ge 2$.
Write $D=\log(en)$. All comparison constants are absolute.

The separation modulus has order $D^{1/p}$ for $1\le p\le 2$
and $\min\{D,\sqrt{pD}\}$ for $2<p\le\infty$. The same bounds
hold when $n$ limits the doubling constant. This resolves
Naor's conjecture near one. For $2\le p\le\infty$, the worst
Euclidean distortion has order $\min\{D,\sqrt{p}\,D^{1/2-1/p}\}$.
In particular, it is sublogarithmic exactly when $p=o(\log n)$,
as conjectured by Naor and Ren.

For separation we estimate how much a reversible walk remembers
about its starting neighborhood and use a direct random observation
near one. For distortion we split the time of a heat flow between
smoothing before a square and smoothing after it. The difference
between the two costs is visible in iterated $p$-Wasserstein
spaces over the line. For $2\le p<\infty$, the second iteration
increases worst Euclidean distortion by a factor of order
$D^{1/p}$ over the first. All further iterations have the same
order as the second.

\end{abstract}

\section{One scale or all of them?}

Put three points at $0,1,2$ on the real line. A partition into
sets of diameter at most one must cut one of the two unit gaps.
Choosing which gap to cut by a fair coin gives each neighboring
pair separation probability $1/2$. This is optimal, since the
two probabilities must add up to at least one. Yet the three
points embed in Hilbert space without any distortion.

How far apart can these two costs get? Take at most $n\ge2$
points in $L_p$ and put $D=\log(en)$. For a random partition into
sets of diameter at most $\Delta$, the cost is the smallest
factor one must put in front of $d(x,y)/\Delta$ to bound the probability of separating any
pair. We can choose a new partition law at each scale. For
Euclidean distortion we need a single noncontracting map that
stretches no pair by more than the stated factor.

\subsection{Two conjectures}

Write $S_p(n)$ and $c_2^n(L_p)$ for the respective worst
costs. In the first estimate the answer is unchanged up
to absolute factors if $n$ bounds the doubling constant
instead of the number of points. We prove
\[
 \begin{aligned}
 S_p(n)&\asymp
   \begin{cases}
      D^{1/p} & 1\le p\le2,\\
      \min\{D,\sqrt{pD}\} & 2<p\le\infty,
   \end{cases}\\[3pt]
 c_2^n(L_p)&\asymp
    \min\{D,\sqrt p\,D^{1/2-1/p}\}\qquad(2\le p\le\infty).
 \end{aligned}
\]
At $p=4$ the first cost has order $\sqrt D$ and the second
has order $D^{1/4}$. We will see both quantities again when
we compare probability measures.

Near $p=1$, Naor's upper bound for separation loses a factor
$1/(p-1)$. Theorem~\ref{thm:separation} removes it, resolving
his conjecture that an absolute constant
suffices~\cite[Theorem~81 and Conjecture~82]{naor}.
The key near one is a single random observation whose
sensitivity to translation stays bounded as $p$ decreases.

For $p>2$, Naor and Ren~\cite[Theorem~1.1]{nr} proved
sublogarithmic Euclidean distortion for
$p=o((\log n)^{1/6}/(\log\log n)^{1/3})$.
Theorem~\ref{thm:distortion} gives $O(\sqrt{pD})$, resolving
their Conjecture~1.2 throughout $p=o(\log n)$. The examples
of Jaffe, Lee and Moharrami~\cite{jlm} together with Elkin
and Neiman~\cite{en} show that this range is maximal.

For fixed $2<p<\infty$, Li~\cite{li} gives the order
$(\log n)^{1/2-1/p}$ with constants depending on $p$.
Theorem~\ref{thm:heatlaw} gives the second estimate,
including the sharp dependence on $p$. Simply tracking
two separate estimates from Li's proof can already cost
order $\log n$ for $p$ of order $(\log n)^{1/3}$. A product
of a cycle and a cube incurs both losses simultaneously.
At that exponent the sharp cost is only of order
$(\log n)^{2/3}$.

\subsection{How the proofs fit together}

For the first estimate, imagine that a walk starts near a
hundred nearly coincident sites. Identifying one by name
costs information even when any of them would do. We ask
how much a reversible walk remembers about its starting
neighborhood. This controls the square roots of local
label probabilities. A shared random choice turns those
probabilities into a partition. Keeping the vectors instead
lets us assemble a Euclidean map across scales.

For the sharp distortion estimate, the obstacle is the loss
in estimating two gradients separately. We split the time
of a heat flow between smoothing before a square and smoothing
after it. The positive error made in this comparison also
appears with a favorable sign in an energy identity. Averaging
the split pays for both the error and the reconstruction of
the function. The display shows where the arguments meet.
\[
\begin{array}{rcl}
 \text{Observation near one}&\longrightarrow&\text{Separation}\\
 &\nearrow&\\[-5pt]
 \text{Local label probabilities}&\longrightarrow&
                   O(\sqrt{pD})\text{ distortion}\\
 &&\downarrow\\
 \text{Heat estimate and examples}&\longrightarrow&
                    \text{Sharp distortion above two}
\end{array}
\]
Sections~\ref{sec:1}--\ref{sec:10} prove the separation law.
Sections~\ref{sec:12}--\ref{sec:15} give the distortion
bounds. The local map also controls each pair in terms of
the mass near either endpoint. The sharp heat estimate
concerns the worst pair.

Near $p=2$, interpolating Li's weighted gradients with
Hilbert contractions gives the upper limit in
Theorem~\ref{thm:transition}. Varying the heights in the
examples gives the same lower limit. Below two a gap in
multiplicative constants remains as $p$ decreases to one.
At a single threshold, however, the sharp loss for
$1\le p\le2$ is $D^{1/p-1/2}$. Stopping the walk when it
strays too far from its initial label gives this loss and
the corresponding Markov type bound
(Theorem~\ref{thm:threshold}).

\subsection{What extra geometry buys}

With only the number of points prescribed, a lower bound
may rely on large local neighborhoods. We build the layers directly
in $L_p$ to control their doubling constant. A single
set then tests every smaller target exponent $q\ge2$
(Theorem~\ref{thm:targetlaw}). Conversely, grouping scalar
differences by slope allows one coordinate to serve many
scales. This gives the sharp cost of lowering the exponent
in a range of $q$ (Theorem~\ref{thm:lowerpower}) and improves
the Euclidean bound for small doubling constants
(Corollary~\ref{thm:doublingpower}).

Two uses of the local maps are worth distinguishing.
For extension we average over scales as in Lee and
Naor~\cite{ln}, now choosing them by local growth. One
random choice of a site for every query controls all
expected distances at once. Its cost in Hilbert space
is sharp (Corollary~\ref{thm:retraction}). The lower bound
of Naor and Rabani~\cite{rabani} allows the source to vary.
For distortion we retain the dependence on a prescribed
measure. This connects terminal and prioritized
embeddings~\cite{efn,bfn} with moment bounds~\cite{abn}.
Using the short lines of copies of Chan et al.~\cite{cdgks},
we make a single example test many tolerances. Dimension
$O(\log n)$ suffices up to constants by
Johnson and Lindenstrauss~\cite{jl}.

The general comparison starts with Bourgain's logarithmic
bound~\cite{bourgain} and the Markov type estimates
of~\cite{npss,dlp}. The information argument is related
to work on harmonic functions~\cite{bdky}. Two limits
explain our use of local information. First, slow motion
alone can lose the full threshold bound, even with metric
cotype two~\cite{mncotype,emn}. We apply the argument of
Eskenazis, Mendel and Naor~\cite{emn} to the super-expanders
of Mendel and Naor~\cite{mnexpand}. Second, at $p=1$ even
a random Hilbert map that preserves each pair with constant
probability pays the deterministic order of Chang, Naor
and Ren~\cite{cnr} in worst mean stretch. The obstruction
uses the diamond construction~\cite{diamonds}.

\subsection{Where the two costs meet}

Return to $p=4$. Start with the line and replace points by
probability measures, using fourth-power transport costs
and taking fourth roots. Repeat this operation. At the first
step, sorting gives one common order. At the second step,
the optimal matching can change from pair to pair. Here are
the worst orders on at most $n$ points.
\[
\begin{array}{rccc}
 & \text{First step}&\text{Second step}&\text{Every later step}\\
 \text{Separation}&\sqrt D&\sqrt D&\sqrt D\\
 \text{Distortion}&D^{1/4}&\sqrt D&\sqrt D
\end{array}
\]
For general $2\le p<\infty$, the second step multiplies
the worst distortion by order $D^{1/p}$
(Corollary~\ref{thm:depthratio}). We combine the sharp heat
bound at the first step with the separation examples and
a lift of the walk through all the matchings.

Section~\ref{sec:19} first isolates a single moving atom
in the construction of Andoni, Naor and Neiman~\cite{ann}.
Section~\ref{sec:20} uses Zolotov's quotient
theorem~\cite{zolotov} and the smoothness inequality of
Ricard and Xu~\cite{rx}. For the lower bound we apply the
coset matching of Khot and Naor~\cite{kn} to a different
ground distance. For varying exponents the ratio of the upper
and lower bounds can tend to infinity only if the last
exponent divided by the largest earlier one tends to
infinity while the last exponent is $o(\log\log n)$.

\subsection{The separation modulus}

Two points lie one step apart on a line. Cut the line into intervals of length \(\Delta>1\) after choosing a uniform shift. Their chance of separation is \(1/\Delta\). Now place the points in \(\ell_p^d\) and cut each coordinate independently into intervals of length \(\Delta/d^{1/p}\). The boxes have the right diameter. A unit step along a coordinate is already cut with probability \(\min\{1,d^{1/p}/\Delta\}\).

Which dimension should matter if we only have \(N\) points? The Boolean cube on \(\log_2 N\) bits suggests a logarithmic dimension. But \(N\) points may have arbitrarily many coordinates. We will make them pay for the number of nearby labels they need to distinguish, even when a label must serve points outside the original set.

At scale \(\Delta>0\) we must partition a metric space into sets of diameter at most \(\Delta\). We can randomize the partition. Its cost is the least \(\sigma\) for which

\[   \Pr\{x,y\text{ lie in different parts}\}
                 \le \sigma\, d(x,y)/\Delta\]

for all pairs. The \textbf{separation modulus} is the supremum over scales of the infimum of this cost. Random partitions use the countable ordered measurable convention of \href{https://arxiv.org/pdf/2502.10543v3\#page=10}{Naor and Ren, Section 1.3}. For every index and closed test set the event that the indexed part meets the set must be measurable. A set is \(N\)-doubling if every ball of radius \(2r\) in the set is covered by at most \(N\) balls of radius \(r\) centered in the set. All balls are closed.

Take \(L_p\) to mean real \(L_p([0,1])\). The upper bounds work for arbitrary real \(L_p\) spaces. Write \(S_p(N)\) for the supremum of the separation modulus over subsets of real \(L_p\) of size at most \(N\), and \(S_p^d(N)\) for the supremum over \(N\)-doubling subsets. For \(D\ge1\) set

\[   F_p(D)=
   \begin{cases}
       D^{1/p} & 1\le p\le2,\\
       \min\{D,\sqrt{pD}\} & 2<p<\infty,\\
       D & p=\infty .
   \end{cases}\]

\begin{statementblock}{Theorem}{separation}{Uniform separation}

For \(N\ge2\), uniformly in \(1\le p\le\infty\),

\[       S_p(N)\asymp S_p^d(N)\asymp F_p(\log(eN)).\]

\prooflink{separation}{Proof}\end{statementblock}

This resolves \href{https://arxiv.org/pdf/2112.11523v5\#page=44}{Naor\textquotesingle s Conjecture 82}. For \(1<p\le2\) his Theorem 81 gives the matching lower bound in \(\ell_p\) and an upper bound with an extra factor \(1/(p-1)\). Send the unit vectors of \(\ell_p\) to normalized indicators of disjoint intervals. This isometry into \(L_p\) lets us apply the first line of \(F_p\), removing the factor uniformly as \(p\) decreases to one.

In particular, for any sequence \(p=p(N)\) the separation modulus in either problem is \(o(\log N)\) exactly when

\[       (p-1)\log\log N\longrightarrow\infty
             \qquad\text{and}\quad p=o(\log N).\]

Indeed the ratios to \(D\) on the two sides are \(\exp(-(p-1)\log D/p)\) and \(\min(1,\sqrt{p/D})\). For example, when \(p=1+1/\sqrt{\log\log N}\) there is a sublogarithmic bound. At \(p=1+1/\log\log N\) the full logarithmic cost remains. At the other end, \(p=\sqrt{\log N}\) gives order \((\log N)^{3/4}\).

Above two, \href{https://arxiv.org/pdf/2502.10543v3\#page=11}{Naor and Ren, Theorem 1.10 and Remark 1.11} give \(O(p^2\sqrt{\log N})\) and ask about the range \((\log N)^{1/4}\lesssim p=o(\log N)\). Our upper and lower bounds agree there. Their \href{https://arxiv.org/pdf/2502.10543v3\#page=12}{Theorem 1.12} already gives the square-root order for each fixed finite \(p\ge2\) in the doubling problem.

\textbf{Why nearby labels suffice.} The common step is to assign to a query point a probability law on nearby sites. If the laws at \(x,y\) differ little in total variation, one common drawing rule can usually give them the same label. This is enough for partitions. For extension, average prescribed vectors against the laws. Only the expected distance between paired labels matters.

The number of sites and the number of queries play different roles. Even a finite set of sites may require an operator on an infinite space. We pay for the growth in the number of sites around a query. This allows both a fixed-radius neighborhood theorem and a smaller loss for extension, where the radius is ours to choose.

\begin{statementblock}{Theorem}{extension}{One random retraction and linear extension}

For a set \(T\) of \(k\ge2\) sites in \(L_p\), there is a random map \(R:L_p\to T\) fixing every site with

\[ \mathbb E\|R(x)-R(y)\|_p\le C F_p(D)\|x-y\|_p,
 \quad D=\frac{\log(ek)}{1+\log\log(ek)} .\]

The same law serves every pair. For a nonempty \(N\)-doubling set of sites take \(D=\log(eN)\) and allow values in the closure. The constants are absolute.

\prooflink{extension}{Completion}\end{statementblock}

The expectation is taken separately for each pair. Individual realizations need not be Lipschitz. For any Banach space \(Z\) the rule \(Ef(x)=\mathbb E f(R(x))\) extends Lipschitz data \(f:T\to Z\) linearly, with the same seminorm bound. On the closure use the continuous extension of \(f\). In Hilbert space the bound for the random map is sharp. The lower bound uses the fact that every output must be a site and leaves the optimal linear extension norm open.

For varying \(p\) this finite-site estimate is \(o(\log k/\log\log k)\) whenever \((p-1)\log\log k\to\infty\) and \(p=o(\log k/\log\log k)\), by the same ratio calculation. See \href{https://arxiv.org/pdf/2502.10543v3\#page=8}{Naor and Ren, Remark 1.8}. Necessity for extension remains open. Above two the same bound also holds with \(k\) counting distinct prescribed values. In that form the averaging rule may depend on the values.

\textbf{Euclidean distortion.} Can one map all the points into a Hilbert space without contracting any pair, while keeping the largest expansion small? A new difficulty is that one map must work at every scale. Our distortion theorem gives a bound in terms of reversible walks. For subsets of \(L_p\) of size at most \(n\), write \(c_2^n(L_p)\) for the worst minimum expansion under this noncontraction requirement. Then

\[    c_2^n(L_p)\lesssim\sqrt{p\log n}\quad (2\le p<\infty).\]

For \(p=o(\log n)\) this gives the sublogarithmic bound of \href{https://arxiv.org/pdf/2502.10543v3\#page=5}{Naor and Ren\textquotesingle s Conjecture 1.2}. For \(p\ge c\log n\) with fixed \(c>0\), they observe that \(\ell_\infty^n\) embeds into \(L_p\) with distortion at most \(n^{1/p}\le e^{1/c}\). Every \(n\)-point metric embeds isometrically into \(\ell_\infty^n\) by taking distances to its points. Thus the logarithmic lower bound for general metrics applies up to a factor depending only on \(c\). When \(p\ge\max(2,\log\log n)\) we obtain the sharp order \(\min\{\log n,\sqrt{p\log n}\}\). For example when \(p=\sqrt{\log n}\), the distortion and separation problems both cost order \((\log n)^{3/4}\). In this same range \(p\ge\max(2,\log\log n)\), imposing a doubling bound \(\lambda\) above an absolute constant gives sharp order

\[             \sqrt{\min\{p,\log\lambda,\log n\}\,\log n}\]

for distortion. At \(p=2\), distortion is one. For fixed \(2<p<\infty\) see the stronger dependence on \(n\) in \href{https://hexagonmath.org/pdf/2612.04510v1\#page=1}{Li\textquotesingle s main theorem}.

\textbf{From one bad pair to a distribution.} Give the points any probability weights. Choose a starting point and draw the other endpoint from these weights, taking stretch zero at a repeated point. One noncontracting map works from every starting point and for every moment \(q\ge1\). In the last display we can replace \(\log n\) by \(s=\min\{q,\log(en)\}\) to bound the \(L_q\) norm of stretch. The order is again sharp for \(p\ge\max\{2,\log s\}\). One example forces all these orders simultaneously, even when both endpoints are drawn independently and uniformly. Thus even when some pair must expand by a logarithmic factor, the mean stretch from each point can stay bounded.

\textbf{What has to survive a change of scale?}

Consider two points close enough that a common random label is likely. If the mismatch probability is of order \(r\), the indicator vectors of the labels differ by order \(\sqrt r\) in root mean square norm. A Hilbert sum over large scales cannot pay even this modest loss in the exponent. We need unit vectors that move by order \(r\). Taking the square roots of \textbf{arbitrary} label laws has exactly the same defect.

Above two we begin with a walker carrying a label chosen near its starting position. Each step smooths the posterior distribution of the label. The information lost in that step controls the \textbf{squared} distance between square roots of the posterior laws. Two choices make this calculation useful. Adding a small reference mass specific to each label charges only for local growth. We allow the stationary law to test any one vertex and the edge weights to test any one pair. A single minimax argument meets all these tests. A flat region can reuse exactly the same vector, so arbitrarily many empty scales cost nothing.

For partitions below two we use observations. Near one, the probability of leaving a translated cube detects the \(p\)-th power of distance. A density vanishing at the boundary for \(p>1\) controls the cost of moving the observation. Near two a stable linear measurement and Gaussian noise suffice. Both tests use the same local rule for handling an observation accepted by no neighbor.

Throughout, \(c,C\) denote positive numerical constants that can change from line to line. Logarithms are natural unless a base is displayed. Write \(m(x,s)\) for the number of sites within \(s\) of \(x\).

\section{Noise on a cube near exponent one}\label{sec:1}

Fix \(1\le p\le3/2\). In any dimension \(d\) let \(Z\) have independent coordinates with common density

\[          b_p(t)=\frac p2(1-|t|)^{p-1}{\bf1}_{\{|t|<1\}} .\]

\begin{statementblock}{Lemma}{cube}{Translation of the product law}

For every \(u\in\mathbb R^d\),

\[ \begin{aligned}
  \|\mathcal L(Z+u)-\mathcal L(Z)\|_{\rm TV}
           &\le C\|u\|_p,\\
  1-\|u\|_p^p&\le \Pr\{Z+u\in[-1,1]^d\}
           \le \exp(-\|u\|_p^p/8).
 \end{aligned}\]

\end{statementblock}

\begin{namedproof}{Lemma}{cube}{Proof}

Total variation is half the first norm distance between densities. For a coordinate shift of absolute size \(s\le1\), exactly \(s^p/2\) of its probability leaves the interval. For \(1<s<2\) at least half leaves, and for \(s\ge2\) all of it leaves. The union bound and independence give the second line. In particular, at \(p=1\) the uniform cube and its translate overlap in a proportion at least \(1-\|u\|_1\), which also proves the first line in that case.

Let \(p>1\). The extension of \(b_p\) by zero is absolutely continuous with integrable derivative. Its logarithmic derivative on the interior, up to sign, is \((p-1)\operatorname{sgn}(t)/(1-|t|)\) almost everywhere. For \(\|z\|_p=1\), integrating the absolute directional derivative of the product density in direction \(z\) gives

\[         (p-1)\mathbb E\left|\sum_i z_i\epsilon_i R_i\right|,
 \quad R_i=(1-|Z_i|)^{-1},
 \quad \Pr\{R_i>s\}=s^{-p}\quad(s\ge1).\]

Here the signs \(\epsilon_i\) are independent and uniform, independently of the magnitudes. Split at \(|z_i| R_i=1\). On the large terms, direct integration gives

\[    (p-1)\sum_i\mathbb E[|z_i|R_i{\bf1}_{|z_i|R_i>1}]
                         =p\sum_i |z_i|^p=p .\]

For the remaining terms the second moment of the signed sum before multiplying by \(p-1\) is at most

\[     \sum_{i:z_i\ne0} p|z_i|^2
             \int_1^{1/|z_i|} s^{1-p}\,ds
       \le \frac{p}{2-p}\sum_i|z_i|^p\le3 .\]

Thus the integrated derivative is bounded absolutely. Integrate along the translation segment, using absolute continuity of finite products on lines and Fubini. This proves the first line. The factor \(p-1\) in the density\textquotesingle s derivative cancels the cost of rare large terms exactly.\end{namedproof}

\subsection{What a random distance must pay}\label{what-a-random-distance-must-pay}

Could a better random map into Hilbert space remove the loss near one? In \href{https://arxiv.org/pdf/2112.11523v5\#page=83}{Naor\textquotesingle s proof of Theorem 81, (278)--(281)} the normalized random distance has the same law for every pair. It has a constant chance to preserve a fixed fraction of the distance, but its mean grows near one. We isolate this trade-off even for nonlinear maps with different laws on different pairs.

\begin{statementblock}{Theorem}{random-distance}{Preserving each pair with constant probability}

Fix \(1\le p\le2\) and \(d\ge1\). For each \(d\)-dimensional subspace \(X\) of \(L_p\), consider random maps \(F\) from \(X\) into Hilbert space. For each fixed pair \(x\ne y\) require the stretch \(L_{xy}=\|F(x)-F(y)\|_2/\|x-y\|_p\) to be at least one with probability at least \(1/2\). For every \(0<r<2\),

\[ \sup_X\inf_F\sup_{x\ne y}\mathbb E L_{xy}^r
 \asymp_r 1+\int_1^{d^{1/p}}t^{r-p-1}\,dt .\]

The lower bound holds on the binary cube in \(\ell_p^d\). For each \(X\) one random linear functional attains all the upper bounds up to these factors. In particular the optimal worst-case mean has order \(1+\min\{\log d,1/(p-1)\}\), taking \(1/0=\infty\).

\end{statementblock}

\begin{namedproof}{Theorem}{random-distance}{Proof}

\textbf{Why every scale contributes.} Let \(L\) be the image length of a uniform edge of the binary cube. For \(1\le t\le d^{1/p}\) take a uniform face of dimension \(k=\lceil t^p\rceil\). Its opposite corners are at distance at least \(t\). Apply the Hilbert cube inequality after replacing squared image distances \(u^2\) by \(1-\exp(-u^2/t^2)\). These are squared Hilbert distances since the Gaussian kernel is positive semidefinite, by expanding the exponential of the inner product after factoring out the diagonal terms. The mean squared diagonal is at most \(k\) times the mean squared edge. Indeed in the expansion in products of coordinate signs, a nonconstant coefficient contributes four times its squared norm on the left if its degree is odd, and four times its degree times its squared norm on the right.

Averaging over faces gives uniform edges. The diagonal contributes at least \((1-e^{-1})/2\) in expectation. Hence

\[ \mathbb E\min\{1,L^2/t^2\}\gtrsim 1/k\gtrsim t^{-p}.\]

Integrate against \(t^{r-1}dt\). The integral on the left extended to \((0,\infty)\) equals \(2\mathbb E L^r/(r(2-r))\). Each edge also has \(r\)th moment at least \(1/2\). This proves the lower bound.

\textbf{Sampling directions.} We give the short argument for Lewis position. Represent the \(p\)th power of the norm by \(\int|\langle u,x\rangle|^p\,d\mu(u)\) on the Euclidean unit sphere, with \(\int uu^\top d\mu(u)=I\). To see this, write the basis functions as a vector \(b\) and maximize \(|\det A|\) subject to \(\int\|Ab\|_2^p\le d\). The constraint is compact since each row is bounded in the norm of \(X\). The maximum is positive and the constraint is tight. Use the directions \(u=Ab/\|Ab\|_2\) with weights \(\|Ab\|_2^p\), ignoring zeros. This just changes basis. Varying \(A\) to \((I+tB)A\) and rescaling to restore the constraint gives \(\operatorname{tr}B=\int\langle Bu,u\rangle\,d\mu(u)\) by differentiating the log determinant at zero. The derivatives under the integral are dominated locally by a constant times \(\|Ab\|_2^p\). This proves the identity. In particular \(\mu\) has mass \(d\), and a unit vector \(x\) of \(X\) has \(\|x\|_2\le1\) since \(\|x\|_2^2\le\|x\|_2^{2-p}\int|\langle u,x\rangle|^p d\mu(u)\).

\textbf{The matching map.} Put \(T=(16d)^{1/p}\). Draw \(d\) independent directions \(u_i\) from \(\mu/d\) and independently draw i.i.d. weights \(W_i\in[1,T]\) with \(\Pr(W_i>t)=(1-p/2)t^{-p}\) for \(1\le t<T\). The coefficient is chosen so that for \(0<a\le1\),

\[ \mathbb E\min\{1,a^2W_i^2\}
 =a^2+(2-p)a^2\int_1^{\min(T,1/a)} t^{1-p}\,dt
 \le a^p,\]

with equality for \(a\ge1/T\). Write \(Z_i=W_i\langle u_i,x\rangle\) and \(S=\sum_i\min\{1,Z_i^2\}\). For unit \(x\) the small coordinates lose at most \(d/T^p\), so \(\mathbb E S\ge15/16\). On \([0,1]\) the chord joining the endpoints of \(e^{-3s}\) lies above the curve. Independence therefore gives

\[ \Pr(S<1/25)\le e^{3/25}\mathbb E e^{-3S}
 \le \exp(3/25-(1-e^{-3})15/16)<0.47 .\]

Thus \(F(x)=100\langle g,Z\rangle\) for an independent standard Gaussian vector \(g\) satisfies the pair requirement. Indeed on \(S\ge1/25\) the conditional standard deviation is at least \(20\), so the conditional failure probability is below \(0.04\) and the success probability exceeds \(0.53\cdot0.96\).

For \(t\ge1\), applying the truncated second moment estimate with \(a=|\langle u_i,x\rangle|/t\) and summing gives \(\Pr(\|Z\|_2\ge t)\le t^{-p}\). Also \(\mathbb E\|Z\|_2^2=T^{2-p}\|x\|_2^2\le T^{2-p}\). Use the first tail up to \(T\) and the second moment beyond it. The latter costs at most \(rT^{r-p}/(2-r)\) in the moment integral. This proves the upper bound since \(T\) is within a constant factor of \(d^{1/p}\) and the Gaussian contributes only a constant depending on \(r\).\end{namedproof}

\subsection{What if only the number of points is bounded?}\label{what-if-only-the-number-of-points-is-bounded}

At \(p=1\) the binary cube alone gives only order \(\log\log n\) for the mean on \(n\) points. In fact the worst optimal mean over sets of at most \(n\) points of \(L_1\) is of order \(\sqrt{\log n}\). The same holds for the \(r\)th root of the optimal \(r\)th moment for each \(r\ge1\). The upper bound follows from \href{https://arxiv.org/pdf/2410.21931v3\#page=14}{Chang, Naor and Ren, Theorem 20}, by approximating by simple functions as below and using their deterministic embedding. For each fixed \(0<r<1\) the cost stays bounded by the random distance theorem on the span.

For the lower bound use the diamond recursion of \href{https://arxiv.org/pdf/math/0407520\#page=1}{Lee and Naor}. Squared distances could charge a rare expansion too much. Instead we will use a convex function with linear growth. Start with the indicators of the empty set and the whole unit interval. On each directed edge from \(A\) to \(B\) with \(A\subset B\), halve \(B\setminus A\) in measure. Insert the two midpoints obtained by adding either half to \(A\). Replace the edge by the two directed paths through these midpoints. The distance between the midpoints equals the old edge length. In \(k\) rounds we use \(O(4^k)\) points.

Let \(D\) bound the expected stretch of every pair, and let \(v\) be the image increment on a uniform edge at some level divided by its original length. The four normalized children are \(v\pm u,v\pm w\). With probability at least half the midpoint distance survives, so \(\|u-w\|\ge2\). If \(D\le\sqrt k/4\), with probability at least \(1/4\) this happens while \(\|v\|\le\sqrt k\), by Markov\textquotesingle s inequality.

Put \(\phi(v)=\sqrt{k+\|v\|^2}\). On that event one of \(u,w\) has length at least one. The average of \(\phi\) on the two corresponding children exceeds \(\phi(v)\) by at least \(c/\sqrt k\). Indeed the symmetric average increases with the step length by convexity, and on the first unit segment in either direction the second derivative is at least \(k/(k+4k)^{3/2}\). All other symmetric averages cost nothing in this lower bound. Summing the expected gains over \(k\) levels gives a gain of order at least \(\sqrt k\). Since \(\phi(v)\le\sqrt k+\|v\|\), this forces \(D\gtrsim\sqrt k\). The larger values of \(D\) already satisfy the claim. Take \(k\) of order \(\log n\), using a pair for bounded \(n\).

These obstructions concern an intermediate random distance. They allow arguments with smaller typical distances or different maps at different scales. The translated cube needs only a test at the requested scale.

\subsection{Repetition at one scale}\label{repetition-at-one-scale}

A finite configuration in \(L_p\) may be mapped to a finite-dimensional \(\ell_p^d\) with all distances between one half and twice their original values. Approximate the finitely many functions by simple functions on one common partition to accuracy below a quarter of the least positive distance, and absorb the atom measures into the coordinates. Repeated points use the same approximation. A singleton requires no approximation. Write \(x'\) for the resulting vector at \(x\).

At scale \(s\) use \(m\) independent observations of \(x'+32s Z\). A candidate \(a\) passes one observation if the observed vector lies in \(a'+32s[-1,1]^d\). Its pass probability is at least \(9/10\) for \(\|x-a\|_p\le s\) and at most \(1/10\) for \(\|x-a\|_p\ge B_0s\) with an absolute \(B_0\). The first line of the lemma in dimension \(md\) bounds total variation between the joint observations at \(x,y\) by

\[                 C m^{1/p}\|x-y\|_p/s .\]

Indeed the translation consists of \(m\) copies of the same vector. Estimating total variation separately for each copy would lose this power.

\subsection{A direct finite proof near one}\label{a-direct-finite-proof-near-one}

Here is the finite upper bound of Theorem \ref{thm:separation} for \(1\le p\le3/2\) in one observation. Set \(D=\log(eN)\), \(s=\Delta/(128D^{1/p})\), and observe \(x'+sZ\). Choose the first site in a fixed order whose translated cube \(a'+s[-1,1]^d\) contains the observation. The query itself qualifies. Each site at distance above \(\Delta/4\) qualifies with probability at most \(\exp(-16^p D/8)\le e^{-2D}\). Thus the selected law has mass at least half within \(\Delta/4\) of \(x\). It costs at most \(C d(x,y)/s\) in total variation since the selection rule depends only on the observation.

Multiply by a cutoff that equals one up to \(\Delta/4\) and decreases linearly to zero at \(\Delta/2\). Normalize again. The cutoff adds at most \(4d(x,y)/\Delta\) to the first norm difference and normalization costs at most a factor of four. To draw all labels together on a finite set, repeatedly propose a uniform site and an independent uniform mark in \([0,1]\). Each point takes the first proposal whose mark is below its probability for the site. The chance the first proposal accepted by either point is accepted by only one is the sum of absolute differences divided by the sum of maxima. This is at most twice total variation. Equal labels give diameter at most \(\Delta\), as required.

For a query outside the sites, even its nearest site can fail. Repeating a test helps with that error. The danger in the other direction is a label far away. There may be arbitrarily many such labels. A local normalization will let us ignore them.

\section{Recovery below two from one batch}\label{sec:2}

Let \(1\le p\le2\). Take finite sets \(Y,S\subset L_p\) of queries and sites, respectively, and \(v>0\), \(H\ge1\). There is an absolute \(B\ge 16\) for which it suffices to assume

\[        0<m(x,v),\quad m(x,Bv)\le e^H m(x,v)
                          \quad (x\in Y).\]

\begin{statementblock}{Lemma}{recovery}{Local recovery}

There are probabilities \(\pi_x\) on \(S\) supported within \(Bv\) of \(x\) with

\[  \|\pi_x-\pi_y\|_{\rm TV}
       \le C H^{1/p}\|x-y\|_p/v .\]

\end{statementblock}

\begin{namedproof}{Lemma}{recovery}{Proof}

The sites beyond \(Bv\) may have any distribution. First we supply the test still needed for exponents close to two.

\subsection{Stable measurements near exponent two}\label{stable-measurements-near-exponent-two}

In this step \(3/2\le p\le2\). Take a random linear functional \(A\) on the finite span with \(\mathbb E\exp(itAz)=\exp(-|t|^p\|z\|_p^p)\). For completeness, the integral of \(1-\cos(tu)\) against a suitable multiple of \(t^{-1-p}dt\) on the positive axis equals \(|u|^p\) for \(p<2\). Using real and imaginary parts of \(e^{itu}-1\) and integrating also over the underlying measure space realizes \(\|x-y\|_p^p\) as a squared Hilbert distance. This is immediate at two. The Gaussian kernel on this Hilbert space is positive definite by the exponential series for the inner product after removing diagonal factors. Bochner\textquotesingle s theorem on the finite span now gives \(A\).

For a unit vector its output \(U_p\) has uniformly bounded density by Fourier inversion. Also \(\mathbb E|U_p|\le C\) by the same cosine integral at exponent one, since \(\int_0^\infty (1-e^{-t^p})t^{-2}dt\) is bounded uniformly for \(p\ge3/2\). For a matrix \(A_m\) of independent such rows and an independent standard Gaussian vector \(g\) of length \(m\), conditioning first on the matrix and then on \(g\) gives

\[ \sqrt{2/\pi}\,\mathbb E\|A_m z\|_2
   =\mathbb E|\langle g,A_m z\rangle|
   =\mathbb E|U_p|\,\mathbb E\|g\|_p\,\|z\|_p
   \le C m^{1/p}\|z\|_p .\]

At scale \(s\) observe the matrix and \(A_m x+s g\). A translation by \(z\) of a standard Gaussian changes its law in total variation by at most \(\|z\|_2\) by projection on the translation line. Conditioning on the matrix gives the same cost \(C m^{1/p}\|x-y\|_p/s\) as the cube observation.

A row passes for site \(a\) when its absolute residual after subtracting the row applied to \(a\) is at most \(R s\). Choose an absolute \(R\) so its pass probability is at least \(9/10\) when \(\|x-a\|_p\le s\), by the first moment. For \(\|x-a\|_p\ge B_0 s\) the pass probability is at most \(1/10\) by the uniform density bound, increasing \(B_0\) if necessary for both observation types.

\subsection{A small denominator that moves with the query}\label{a-small-denominator-that-moves-with-the-query}

Use one batch at scale \(v\), with \(\lceil C_1 H\rceil\) independent trials of the appropriate kind. For the cube use one approximation on \(Y\cup S\). A site passes if it passes at least half the trials. By the binomial tail bound, for a large absolute \(C_1\) each site within \(v\) fails with probability at most \(e^{-6H}\), and each site at distance at least \(B_0v\) passes with probability at most \(e^{-6H}\). The law of the batch changes in total variation by at most \(CH^{1/p}d(x,y)/v\). Here \(d\) denotes \(L_p\) distance.

If the passing sites always included a neighbor, we might sample among them, discarding remote sites with a smooth cutoff. When all neighbors fail, moving the cutoff even slightly could switch the answer completely. Give the sampling rule the option of returning no label instead.

For a \emph{fixed} batch let \(I_a\) indicate that site \(a\) passes. Set \(R=B_0+2\), increasing \(B_0\) if necessary so that \(B=R+2\ge16\). Use a cutoff \(\chi_x(a)\) equal to one up to distance \(Rv\), decreasing linearly to zero at \((R+1)v\). Return the subprobability vector

\[ u_x(a)=\chi_x(a) I_a,\qquad
 L_x=\sum_a\chi_x(a),\qquad
 r_x=\frac{u_x}{\max\{\|u_x\|_1,e^{-2H} L_x\}} .\]

The missing mass is the probability of no answer. Write \(m=m(x,v)\). Under the batch law at \(x\), the chance that fewer than \(m/2\) of those \(m\) neighbors pass is at most \(2e^{-6H}\) by Markov\textquotesingle s inequality. Otherwise \(\|r_x\|_1=1\) since \(e^{-2H}L_x\le e^{-H}m\).

Compare the two rules at distance \(\delta=d(x,y)\le v\), still using the batch law at \(x\). A cutoff can change only at distance at least \(B_0v\) from \(x\), among at most \(e^Hm\) sites. Hence

\[ \mathbb E_x\|u_x-u_y\|_1\le e^{-5H}m\,\delta/v,\qquad
 |L_x-L_y|\le e^Hm\,\delta/v .\]

When half the neighbors pass, their cutoffs at both queries are one, so both denominators use the first term. In general the denominator at \(x\) is at least \(e^{-2H}m\). Writing \(D_x,D_y\) for the denominators, we have

\[ \begin{aligned}
 D_x\|r_x-r_y\|_1
   &\le\|u_x-u_y\|_1+|D_x-D_y|\\
   &\le2\|u_x-u_y\|_1+
           e^{-2H}|L_x-L_y|\,{\bf1}_{\{\text{fewer than half pass}\}} .
 \end{aligned}\]

Taking expectations gives \(O(\delta/v)\) after division. Changing the batch law costs \(O(H^{1/p}\delta/v)\) more. Normalize the expected vectors, whose masses exceed \(1/2\). This proves the lemma, since for \(\delta>v\) the assertion is automatic. No test at a second distance was needed.\end{namedproof}

\section{A bound for any metric}\label{sec:3}

Suppose \(1\le m(x,v)<\infty\) and \(m(x,2v)\le e^H m(x,v)\) on a set of query points, with \(H\ge1\). Normalize the weights \((2-d(x,a)/v)_+^m\) over sites \(a\), with \(m=\lceil H\rceil+1\). This gives laws of total variation cost at most \(CHd(x,y)/v\), supported within \(2v\).

Indeed write \(s_a,t_a\) for the bases at \(x,y\) and \(W=\sum_a(s_a^m+t_a^m)\). The union of the supports has size at most \(e^H W\) since every site within \(v\) has weight at least one. By the power rule and Hölder\textquotesingle s inequality the first norm change before normalization is at most

\[    (m d(x,y)/v)\sum_a \bigl(\max\{s_a,t_a\}\bigr)^{m-1}
        \le (m d(x,y)/v)(e^H W)^{1/m} W^{1-1/m}.\]

Divide by the larger total weight, at least \(W/2\), and use the triangle inequality for the change of normalizer.

\section{How a walk forgets a nearby label}\label{sec:4}

If a walker reports a nearby site at time zero, how much can we learn about that report from the walker\textquotesingle s later position? Little change in the posterior distributions along edges will give a cheap partition. But a walk on a very large space could forget many bits on a rare long trip. We shall charge only the information needed to locate a label within a ball of fixed radius.

Here is a familiar sufficient condition. For every finite stationary reversible chain mapped into \(X\), write \(X_j\) for its position in \(X\) at time \(j\) and suppose

\[ \mathbb E d(X_0,X_t)
       \le M\sqrt{t\,\mathbb E d(X_0,X_1)^2} \qquad(t\ge1).     \tag{1}\]

Take \(M\ge1\). Markov type two with constant \(M\) suffices by Cauchy-Schwarz. For Hilbert space \(M=1\) follows from the spectral theorem applied to the scalar coordinates and \(1-\lambda^t\le t(1-\lambda)\) on \([-1,1]\).

We need only a \textbf{return probability}. Use the same \(M\) for every chain and every time horizon. For each lazy stationary reversible chain on a finite subset of \(X\) and integer \(h\ge1\), take \(J\) uniform on \(\{0,\ldots,h-1\}\) independently. Assume

\[  \Pr\!\left\{d(X_0,X_J)\le
              2M\sqrt{h\,\mathbb E d(X_0,X_1)^2}\right\}
                  \ge \tfrac12 .                             \tag{1'}\]

Lazy means holding at each point with probability at least half. Markov\textquotesingle s inequality gives (1\textquotesingle) from (1). We do not require a bound on the mean of the exceptional distances in the argument using (1\textquotesingle).

Let \(T\) be a finite set of sites, \(Y\subset X\) a finite set of queries and \(v>0\), \(H\ge1\). We can even measure distance to the sites in a second metric space. Map queries by any 1-Lipschitz map into that space and write \(\rho(x,a)\) for the distance from the image of \(x\) to site \(a\). Use \(\rho\) for all ball counts. Assume

\[       0<m(x,v),\quad m(x,16v)\le e^H m(x,v)
                  \qquad(x\in Y).                            \tag{2}\]

There is a random assignment of sites to all queries, each within \(8v\) in \(\rho\), for which

\[      \Pr[\text{different assignments at }x,y]
            \le C M\sqrt H\, d(x,y)/v .                       \tag{3}\]

The distinction between the two metrics lets us count distinct prescribed values in a Lipschitz extension problem. For partitions take the identity map. With \(Y=T\) of size \(k\) and \(H=\log(ek)\) we obtain parts of diameter at most \(16v\).

\section{The information in a ball}\label{sec:5}

Fix a lazy reversible chain with stationary law \(\sigma\) on the queries. Given \(X_0\), draw a label uniformly among the sites within \(v\), independently of the future. Let \(p_j(x,a)\) be its conditional probability of being \(a\) given \(X_j=x\). By reversibility \(p_{j+1}=Pp_j\) for the transition matrix \(P\). Discard any states of zero mass.

Ordinary entropy would continue to charge for distinguishing labels even when most are far away. Instead add a small reference mass to each label before taking logarithms. Set

\[  r_a=\frac1{64m(a,8v)},\qquad
  \Phi_a(z)=(z+r_a)\log(1+z/r_a)-z,\qquad
  f_{ja}(x)=\sqrt{p_j(x,a)+r_a}-\sqrt{r_a}.\]

Two ball inclusions explain the choice. If \(p_0(x,a)>0\) then \(m(a,8v)\le m(x,16v)\), so \(p_0(x,a)/r_a\le64e^H\). Conversely, for all labels within \(4v\) of \(x\), each \(8v\)-ball contains every such label. Thus the reference masses of those labels sum to at most \(1/64\).

Consider the decreasing nonnegative quantity

\[  I_j=\sum_{x,a}\sigma_x\Phi_a(p_j(x,a)),
         \quad I_0\le \log(1+64e^H)\lesssim H.               \tag{4}\]

Indeed \(\Phi_a(z)\le z\log(1+z/r_a)\). Expand \(I_j-I_{j+1}\) by averaging from \(y\) to \(x\) with weights \(\sigma_xP_{xy}\). Stationarity gives the first term. Subtracting the tangent at each new mean changes nothing. With \(s=p_j(y,a)+r_a\) and \(t=p_{j+1}(x,a)+r_a\), the remainder is

\[          s\log(s/t)-s+t\ge(\sqrt s-\sqrt t)^2\]

by \(\log u\le u-1\) at \(u=\sqrt{t/s}\). To compare \(f_j(y)\) and \(f_j(x)\) insert \(f_{j+1}(x)\) between them. The cost of the second leg is at most twice the diagonal contribution since \(P_{xx}\ge1/2\). Thus

\[     \sum_{x,y}\sigma_xP_{xy}\|f_j(x)-f_j(y)\|_2^2
                      \le6(I_j-I_{j+1}).\]

For related information estimates see \href{https://arxiv.org/pdf/1111.4853v2\#page=12}{Benjamini, Duminil-Copin, Kozma and Yadin, Lemma 7 and Theorem 8}.

\subsection{Energy and retained mass}\label{energy-and-retained-mass}

Write \(\sigma_xP_{xy}=\tau c_{xy}\) on distinct states, \(c_{xy}=c_{yx}\ge0\), and put \(W=\sum_{e=xy}c_e d(x,y)^2\), counting each unordered pair once. Multiply \(f_{ja}(x)\) by a cutoff equal to one within \(4v\) of \(a\), zero at and beyond \(8v\), linear in between. Denote the new vectors by \(g_j(x)\). The squared norms of both vectors are at most one since \(f_{ja}(x)^2\le p_j(x,a)\). We have

\[ \begin{aligned}
 \mathbb E_J\sum_{e=xy}c_e\|g_J(x)-g_J(y)\|_2^2
             &\lesssim H/(h\tau)+W/v^2,\\
 \mathbb E_J\sum_x\sigma_x\|g_J(x)\|_2^2
             &\ge \tfrac12\Pr\{d(X_0,X_J)\le2v\}-1/64 .
 \end{aligned}                                               \tag{5}\]

For the first line sum the entropy drops. The extra cost comes from squaring the change of the \(1/(4v)\)-Lipschitz cutoffs. For the second, use \(f_{ja}(x)^2\ge p_j(x,a)/2-r_a\) within \(4v\) and the bound on the reference masses. If the walk moves at most \(2v\), its original label is within \(3v\).

The estimate we will use is uniform over the choice of stationary law. Fix symmetric edge weights \(c_e\) with \(W>0\). For \textbf{any} positive probability vector \(\sigma\), set \(P_{xy}=\tau c_{xy}/\sigma_x\) off the diagonal and choose \(h\tau=v^2/(2M^2W)\). An integer \(h\) large enough leaves holding probability at least half. The mean squared step is \(2\tau W\), so (1\textquotesingle) gives probability at least one half in (5). Hence

\[ \mathbb E_J\sum_x\sigma_x\|g_J(x)\|^2\ge15/64,\qquad
 \mathbb E_J\sum_{e=xy}c_e\|g_J(x)-g_J(y)\|^2
                \lesssim M^2HW/v^2.                         \tag{6}\]

A large average norm need not give a usable vector at every point. But the estimate holds for every stationary law. We can let the law concentrate wherever mass is missing.

\section{A local Hilbert map with unit vectors}\label{sec:6}

The walk proof controls more than the probability of separating a pair. With the same hypotheses (1\textquotesingle) and (2) there are nonnegative unit vectors \(q_x\in\ell_2(T)\), supported on \(T\cap B_\rho(x,8v)\), such that

\[        \|q_x-q_y\|_2\le CM\sqrt H\,d(x,y)/v .                 \tag{7}\]

Thus the \textbf{square roots} of the probabilities can be made Lipschitz. Applying the square root directly to a total variation estimate would lose half the exponent. The crucial choice is to mix squared coordinates. This also gives (3). The laws \(q_x^2,q_y^2\) have total variation at most \(\|q_x-q_y\|_2\) by Cauchy-Schwarz applied to the difference of squares. A common draw costs at most twice this variation. Repeatedly sample a uniform label \(a\) and an independent uniform \(u\in[0,1]\). Each point accepts the first label with \(u\le q_x(a)^2\). At the first acceptance by either point, the probability of a mismatch is at most the sum of absolute differences divided by the sum of coordinatewise maxima, as claimed.

\subsection{Test every point and pair at once}\label{test-every-point-and-pair-at-once}

Let \(u\) range over nonnegative arrays with the allowed support and row sums at most one. Give the tester a probability vector \(\sigma\) on the points and nonnegative edge weights \(c\) with \(\sum_e c_e d_e^2=1\). A single query is trivial. For a small absolute \(\eta>0\) consider

\[ \sum_x\sigma_x\left(1-\sum_a u_{xa}\right)
  +\frac{\eta v^2}{M^2H}\sum_{e=xy} c_e
      \|\sqrt{u_x}-\sqrt{u_y}\|_2^2 .                         \tag{8}\]

For fixed tests take \(u_x=g_J(x)^2\) coordinatewise. By (6) the expected cost is at most \(1-15/64+1/64\), so one choice of \(J\) suffices. This holds even for tests with zero vertex weights, by approximation and compactness.

The expression is affine in the tests and convex in \(u\), since \((\sqrt a-\sqrt b)^2=a+b-2\sqrt{ab}\) and the geometric mean is concave. Both domains are compact and convex. The minimax theorem therefore supplies one array with cost at most \(1-14/64\) for every test. Concentrate \(\sigma\) at any point to see that every row has mass at least \(14/64\). Concentrate \(c\) on any pair to obtain (7) for the square roots up to an absolute constant. Normalizing each vector to unit length multiplies the bound by at most \(2/\sqrt{14/64}\), by the triangle inequality.

\section{How to save a logarithm of a logarithm}\label{sec:7}

Let \(T\subset X\) be finite of size \(k\ge2\). Set

\[         K=\sqrt D,\quad D=\frac{L}{1+\log L},
                      \quad L=\log(ek).\]

Suppose \(A\ge K\) and laws on \(T\) supported within \(Bv\) of each query with total variation cost \(CA d(x,y)/v\) are available on every finite set of queries meeting the corresponding growth test with \(H=C_0D\). We shall obtain an extension operator of norm \(O(A)\). We construct one random assignment \(R\) with \(\mathbb E d(R(x),R(y))\lesssim A d(x,y)\). Laws \(\pi_x\) with small transport cost between each pair would already suffice for linear extension by averaging. But a coupling for one edge might conflict with the choices on the other edges. We share the randomness at each decision, starting with the coarsest choice.

Work first with finite \(X\). Write \(d(x,T)\) for height. For a dyadic height \(w\) take \(Y=\{x:w/2\le d(x,T)\le2w\}\) and the radii \(v=512w\,2^i\) for \(0\le i\le\lfloor\log_2 K\rfloor\). Write \(m(x,s)=|T\cap B(x,s)|\) with closed balls. Set \(H=C_0 K^2\) for a sufficiently large absolute constant. Call \(x\) good at \(v\) if \(m(x,Bv)\le e^H m(x,v)\), with the corresponding fixed expansion factor \(B\). Take \(16\) for (2), the absolute constant from the recovery lemma below exponent two, and \(2\) for arbitrary metrics.

For every \(x\) at least half the radii have the entire \(v/4\)-neighborhood in \(Y\) good. Indeed it suffices that \(m(x,2Bv)\le e^H m(x,v/2)\) by ball inclusion. The sum over \(i\) of the logarithms of these ratios is at most \(\lceil\log_2(4B)\rceil\log k\) by telescoping. Each failing radius costs at least \(H\). The number of radii times \(H\) is at least a large multiple of \(L\) since \(1+\lfloor\log_2 K\rfloor\gtrsim 1+\log L\).

Write \(Y_v\) for the good set, and take \(\lambda_v(x)=\min(1,4d(x,Y\setminus Y_v)/v)\) with value one for an empty complement. Normalize these weights by their sum to obtain \(p_v(x)\). The denominator is at least half the number of radii. Choose a band by linear interpolation in log height. At height \(b>0\) its weight at \(w\) is \((1-|\log_2(b/w)|)_+\). Within that band choose \(v\) with weights \(p_v(x)\), then a site from the local law. At height zero keep the site. Use the common proposal sampler of the finite separation proof. Share one proposal stream for the bands, a fresh independent stream for each band\textquotesingle s radii, and another for the labels at each band and radius. Thus, even conditional on agreement so far, the next disagreement probability is at most twice the relevant total variation.

Write \(\delta=d(x,y)\) and \(h\) for the larger height. Every output is within \(O(Kh)\) of its query. If \(\delta\ge h/4\) this suffices since \(K\le A\). Otherwise the band weights change by \(O(\delta/h)\) in total variation. Different bands thus contribute \(O(K\delta)\). Given a common band, \(w\asymp h\) and

\[       \sum_v |p_v(x)-p_v(y)|\lesssim \delta/w\]

since each unnormalized weight is \(4/v\)-Lipschitz and their sum is at least half the number of radii. Different radii contribute another \(O(K\delta)\). At a common radius the probability of different sites is at most \(CA\delta/v\) and even different sites cost at most \(2Bv+\delta\). This gives the asserted bound.

For arbitrary \(X\) use weak-star compactness of the Radon probability measures on \(T^X\) by the Riesz representation and Banach-Alaoglu theorems. Fixing a site and imposing a bound on the expected distance of two outputs are closed conditions, since they involve continuous functions of finitely many coordinates. Every finite list holds for some law by the construction on the indicated points together with \(T\). The finite intersection property gives a single law.

\section{Finite subsets of smooth Lebesgue spaces}\label{sec:8}

Let \(e_k(X)\) be the worst Lipschitz extension factor from at most \(k\) points of \(X\) to all of \(X\), over all Banach targets. \href{https://arxiv.org/pdf/math/0410422\#page=2}{Naor, Peres, Schramm and Sheffield, Theorem 1.2} give Markov type two constant at most \(4\sqrt{p-1}\) for \(L_p\) when \(2\le p<\infty\). Substitution in (1), the local estimate (3) and averaging at the preceding value of \(D\) yield

\[       e_k(L_p)\lesssim\sqrt{p-1}\, K .\]

In particular the bound for Hilbert space is \(o(\sqrt{\log k})\). This rules out the growth \(\asymp_p\sqrt{\log k}\) contemplated for fixed finite \(p\ge2\) in \href{https://web.math.princeton.edu/~naor/homepage\%20files/distortion-separation-growth-NEW.pdf\#page=5}{Naor and Ren, Remark 6}. It does not settle the Hilbert space order.

At \(p=\log\log k\) the upper bound is \(O(\sqrt{\log k})\). \textbf{Sharpness is unverified.} The remark reports a matching lower bound. However, the displayed discretization in \href{https://web.math.princeton.edu/~naor/homepage\%20files/distortion-separation-growth-NEW.pdf\#page=6}{Section 1.2.1} uses \(m^{O(m)}\) points for loss \(m^{1/2-1/p}\). With \(m\) a small constant times \(\log k/\log\log k\) this gives order \(K\), short by \(\sqrt{\log\log k}\). The same distinction occurs in \href{https://arxiv.org/pdf/2502.10543v3\#page=7}{Remark 1.6 and Section 1.2.1 of the arXiv version}. The \href{https://arxiv.org/pdf/1506.04398\#page=2}{Naor and Rabani lower bound on page 2} allows arbitrary source metrics. Applying it here would require a further argument about the source. We leave sharpness open.

\section{Linear extension from finite and doubling sets}\label{sec:9}

Let \(T\) be a nonempty subset of a metric space \(X\). We want to assign every \(x\in X\) a probability on nearby members of \(T\) so that averaging \textbf{any} Lipschitz data over these probabilities gives a Lipschitz extension, regardless of the Banach space containing the data. We allow points of \(\bar T\) as sites, with their values given by continuity. A set is \(\lambda\)-doubling if each of its balls of radius \(2r\) can be covered by \(\lambda\) balls of radius \(r\) in the set.

\begin{namedproof}{Theorem}{extension}{Completion of the proof}

Use \(D=\log(ek)/(1+\log\log(ek))\) for finite sets or \(D=\log(e\lambda)\) for \(\lambda\)-doubling sets. Write \(A=F_p(D)\). There is also a version for every metric space with \(A=D\) and one under (1\textquotesingle) with \(A=M\sqrt D\). All three follow from the same argument. At any retained radius we need laws supported within \(Bv\) of each query with total variation cost \(C A d(x,y)/v\). Increase the absolute \(B\) to cover all three local estimates. Use \(H=C_0D\). Below two use recovery. Under (1\textquotesingle) take marginals of the random assignment. Above two use (1) with \(M\le4\sqrt{p-1}\) for finite \(p\), or the metric bound whenever cheaper.

For finite sets apply the averaging lemma to these laws. For each fixed \(1<p<2\) the doubling estimate gives \(o(\log\lambda)\) as asked after \href{https://arxiv.org/pdf/2502.10543v3\#page=9}{Naor and Ren, Theorem 1.9}. For finite sets compare with their (1.9) and Theorem 1.5. The gain over the \((\log k)^{1/p}\) estimate at fixed \(1<p<2\) is a factor of order \((\log\log k)^{1/p}\).

\subsection{Counting distinct values instead of sites}\label{counting-distinct-values-instead-of-sites}

Here is the stronger conclusion above two. Under (1\textquotesingle) let \(T\subset X\) now be arbitrary and let \(f:T\to V\) be a 1-Lipschitz map to a metric space. Take all closures of values in the metric completion of \(V\). Count the distinct values of \(f\), or use the doubling constant of its image. With the same \(D\) as before there are probabilities \(\pi_x\) on \(\overline{f(T)}\) of finite support, equal to \(\delta_{f(x)}\) on \(T\), realized on one probability space so that the expected distance between the outputs at \(x,y\) is at most

\[                C\min(D,M\sqrt D)\,d(x,y).\]

Thus \textbf{one} rule extends \(g\circ f\) for every Lipschitz map \(g:f(T)\to Z\) into every Banach space \(Z\), linearly in \(g\). In particular take \(g\) to be the inclusion if \(V\) is itself a Banach space. The choice of rule can depend on \(f\). Linearity in arbitrary data on \(T\) follows by taking \(f\) to be the identity.

To see this, join \(X\) and \(f(T)\) along \(f\). The distance from \(x\in X\) to \(a\in f(T)\) in the resulting space is

\[              \rho(x,a)=\inf_{t\in T}
                 \{d(x,t)+d_V(f(t),a)\}.\]

Indeed give each site a zero length edge to its image, take path distance and identify points at distance zero. A detour through \(X\) cannot shorten distances between values since \(f\) is 1-Lipschitz. The map from \(X\) into this quotient is 1-Lipschitz and distance to \(f(T)\) is exactly \(d(x,T)\). Count labels and measure support in the quotient. Measure distances between queries in \(X\). These are precisely the hypotheses for (2) and (3), and the elementary bound for arbitrary metrics uses only the 1-Lipschitz property of distance to a label.

For finite image use the averaging argument, first imposing any finite list of pair constraints and then compactness. Points of height zero take their unique values by continuity. In the argument for doubling sets below, take the nets in the image and keep the same convention for distances. In both cases the cost of moving between labels is measured in that completion. This proves the asserted bound also for arbitrary sources with the \(D\) term alone.

\subsection{A comparison for fixed exponents above two}\label{a-comparison-for-fixed-exponents-above-two}

The idea of averaging at several scales already appears in \href{https://web.math.princeton.edu/~naor/homepage\%20files/EXTdiff.pdf\#page=20}{Lee and Naor, Theorem 4.3}. For fixed \(2\le p<\infty\) one can also recover the power of \(D\) by combining our averaging with \href{https://arxiv.org/pdf/2502.10543v3\#page=12}{Naor and Ren, Theorem 1.14} and \href{https://arxiv.org/pdf/2502.10543v3\#page=14}{their Lemma 1.16}.

For this comparison only, strengthen the good-radius test to \(m(x,2^{j+1}v)\le e^{2^j H}m(x,v)\) for all \(j\ge0\). This still leaves at least half the radii good in the required neighborhoods. Indeed for each \(j\) the corresponding sum of logarithms in the telescoping argument costs at most \((j+3)\log k\), and \(\sum_{j\ge0}(j+3)/2^j=8\). On this good set put \(\delta=Cpv\) and \(\delta_t=2^t\delta\) with \(C\) large enough that their neighborhood at scale \(\delta_t\) contains the \(3v\) neighborhood. Inside any ball of radius \(2\delta_t+\varepsilon\) take a maximal \(3v\)-separated net of good points. Its \(v\)-balls have disjoint site sets. Recenter the whole count at the net member minimizing \(m(x,v)\), within radius \(4\delta_t+2\varepsilon+v\). By this stronger test the logarithm of the net size is \(O(H\delta_t/v)\) for \(\varepsilon<v\). Their local estimate therefore gives local radial separation cost \(O(p^2\sqrt{H\delta_t/v})\). One net point needs only one part. Summing with weights \(2^{-t}\) in Lemma 1.16 gives \(O(p^{5/2}\sqrt H)\) at scale \(\delta\). Label each cluster by a site near a member. Support of order \(pv\) and this separation bound suffice in the averaging proof with loss \(O(p^{5/2}\sqrt D)\). The walk argument gives the smaller factor \(\sqrt p\) and also works under (1).

\subsection{Doubling sets, with no cardinality bound}\label{doubling-sets-with-no-cardinality-bound}

For dyadic \(w\) take \(v=512w\) and fix a maximal \(v/8\)-separated net \(S\) in \(T\). At every point \(x\) in the band \(w/2\le d(x,T)\le2w\), some member of \(S\) is within \(v\). A ball of radius \(2^{j+1}v\) about \(x\) intersects \(S\) in at most \(\lambda^{j+7}\) points. Indeed if nonempty, recenter on one such point and halve the doubled radius \(j+7\) times. Each final ball has diameter strictly below the net spacing. Thus the growth condition holds with \(H=C_0D\), and there is no need to average over radii.

On any finite set of band points retain only the finitely many net points within \(v\) of at least one of them. Each local construction yields laws supported within \(Bv\) for an absolute \(B\), with the same total variation estimate. Use the common sampler on this finite alphabet and the same interpolation of bands, now with just one radius per band. For \(\delta\le v\) a disagreement costs at most \((2B+1)v\), and for \(\delta>v\) use support alone. Changing bands costs \(O(\delta)\) in expectation as before.

At each positive height only two bands can occur. The full nets supply only finitely many eligible sites in those bands within \(Bv\) of this point. At height zero use the unique limit in the closure. These finite output sets are fixed before choosing the list of queries. Apply the same compactness argument to probability laws on their product and average the prescribed values. Every output uses only finitely many sites.\end{namedproof}

\subsection{Why a common choice costs more than its mean can reveal}\label{why-a-common-choice-costs-more-than-its-mean-can-reveal}

A different coupling on each pair would give a bound for the Wasserstein distance between the laws, as in \href{https://arxiv.org/pdf/1609.01450\#page=7}{Ambrosio and Puglisi, Definition 2.7}. What forces a loss when all pairs must use one random map?

\begin{statementblock}{Corollary}{retraction}{Optimal retractions in Hilbert space}

In Euclidean dimension \(d\ge1\) the worst expected stretch of an optimal random retraction onto at most \(k\ge2\) sites has order \(\sqrt{\min\{d,\log(ek)/(1+\log\log(ek))\}}\). For \(\lambda\)-doubling sites with \(\lambda\ge2\) it has order \(\sqrt{\min\{d,\log(e\lambda)\}}\), allowing values in the closure. In infinite-dimensional Hilbert space omit the dimension cap. Both lower bounds already hold on finite sets of queries.

\end{statementblock}

\begin{namedproof}{Corollary}{retraction}{Proof}

The upper estimates follow from Theorem \ref{thm:extension}. For the dimension cap use that any subset is \(5^d\)-doubling, by packing disjoint balls of radius \(r/2\) around \(r\)-separated points of a \(2r\)-ball. For the lower bounds make the sites dense in a ball. The mean map must then follow the identity in every direction. A realization, however, takes only finitely many values. Its variation is concentrated on jumps, each of which detects a single direction.

Write \(d\) temporarily for the dimension of the example. Take a \(\delta=1/(4\sqrt d)\) net \(T\) of the closed Euclidean unit ball with at most \((1+2/\delta)^d\) points by maximal packing. Suppose a random retraction onto \(T\) has expected stretch at most \(B\) on each pair in the ball. Assume \(B\le\sqrt d\), since otherwise there is nothing to show. Its mean \(g\) satisfies \(|g(x)-x|\le(B+1)\delta\le1/2\) by comparison with a nearest site. With \(\phi(x)=(1-|x|)_+\), integration by parts gives

\[ \int\phi\,\operatorname{div}g
 \ge d\int\phi-\tfrac12\int|\nabla\phi|
 =\tfrac{d-1}2\int\phi .\]

We justify the upper estimate carefully. The coordinate variables have a jointly measurable version. Evaluate them on measurable nearest points of successive finite \(2^{-j}\) nets. The expected successive differences are summable uniformly in the query, so the limit agrees almost surely with the original variable at each fixed query. Use a fixed site on the exceptional set where no limit exists.

For each fixed unit direction \(v\) and each nonnegative smooth test function \(\psi\) compactly supported in the open ball,

\[ \mathbb E\int\psi\,d|D_vR|\le B\int\psi .\]

Indeed the expected weighted integral of the norm of the directional difference quotient is at most the right side. Pass to the distributional derivative by lower semicontinuity and Fatou. Equivalently, first test against smooth vector fields bounded in norm by \(\psi\) and take their supremum, using a countable dense family. Applying this argument to coordinate directions with an exhaustion proves that almost every realization is of bounded variation on the ball. Use smooth interior approximations of \((1-\varepsilon-|x|)_+\), then let \(\varepsilon\downarrow0\) to obtain the same inequality for \(\phi\).

Such a finite-valued map has purely singular derivative. Indeed it is approximately constant to first order at almost every point by the density theorem on its level sets. The differentiation theorem for functions of bounded variation identifies this zero approximate derivative with the density of the absolutely continuous part. By \href{https://arxiv.org/pdf/1601.06543\#page=2}{Alberti\textquotesingle s rank-one theorem, as stated in De Philippis and Rindler, Theorem 1.5}, write \(DR=a\otimes b\,|DR|\) with both factors unit almost everywhere for the variation measure, using the Euclidean matrix norm. For uniform \(v\) on the sphere the average of \(|b\cdot v|\) is at least \(c/\sqrt d\) by the second and fourth moments. Hence

\[ \int\phi\,\operatorname{div}g
 \le \mathbb E\int\phi\,d|DR|
 \le C\sqrt d\,B\int\phi .\]

The first inequality uses \(|\operatorname{tr}(a\otimes b)|\le1\) and distributional integration against the mean. The second averages the directional bound. All integrals are justified by the coordinate variation estimates. Comparison gives \(B\gtrsim\sqrt d\) for \(d\ge2\). If every finite enlargement of \(T\) admitted stretch below the lower bound with a fixed strict margin, compactness as above would give the same on the ball. Therefore finite enlargements suffice. Choose \(d\) a small constant times \(\log(ek)/(1+\log\log(ek))\) in the finite case, rounding down. In both cases stop at the available ambient dimension. For the doubling bound take \(d=\lfloor\log_5\lambda\rfloor\) subject to that cap and use \(\lambda(T)\le5^d\) by volume packing. Two sites handle bounded scales.\end{namedproof}

\section{The sharp transition for random partitions}\label{sec:10}

\begin{namedproof}{Theorem}{separation}{Proof}

\subsection{Upper bounds for separation}\label{upper-bounds-for-separation}

Put \(D=\log(eN)\) and \(v=\Delta/(2B)\) with \(B\ge8\) large enough for all three support bounds. Take a maximal \(v/8\)-separated net of the given set \(Y\). In balls of radius \(2^{j+1}v\) the number of net points is at most \(\exp(CD(j+1))\) by cardinality or doubling. With \(H=CD\), the best local estimate yields probabilities \(\pi_x\) on net points within distance \(\Delta/2\) of \(x\). Their total variation differences are bounded by the factor \(CF_p(D)\) times \(d(x,y)/\Delta\). For \(2\le p<\infty\) take marginals of the random assignment with the Markov type input of Theorem \ref{thm:extension}. Use the metric estimate when cheaper and at infinity. For infinite sets impose total variation constraints on finite collections of points and use compactness of the locally finite support simplices as in the net argument.

\subsection{A common draw on the whole space}\label{a-common-draw-on-the-whole-space}

The net is countable by the ball bounds. Give each label an independent rate-one Poisson clock with independent uniform marks, accepting a ring when its mark is below \(\pi_x(a)\). Use the first accepted ring in continuous time. Only finitely many clocks can matter at any point. Almost surely every clock has marks arbitrarily close to zero and no two rings coincide, so all points are assigned simultaneously. Work on this full probability event. The first ring accepted at either of two points is accepted at both with probability \(\sum_a\min(\pi_x(a),\pi_y(a))/\sum_a\max(\pi_x(a),\pi_y(a))\). Thus separation has probability at most twice total variation. Points assigned the same label form one part of diameter at most \(\Delta\).

For the strong measurability condition fix a closed test set and a label. Only points within distance \(\Delta/2\) of the label can select it. All their eligible labels belong to a single finite net ball. Conditional on the sequence of clock identities in this finite superposition, the event that some point of the test set first accepts at a specified ring depends on finitely many independent uniform marks. It increases in the earlier marks and decreases in the last mark. Such a set is measurable under completed Lebesgue measure. To see this, reflect the last coordinate, then the boundary in the open cube meets each line parallel to the positive diagonal at most once and hence has measure zero. The identities through that ring have only finitely many possibilities. A countable union over rings proves the condition, even for incomplete doubling sets. Work on the completion of the probability space. Empty parts can be skipped in net order by using the entire space as a test set.

\subsection{Lower bounds}\label{lower-bounds}

Take the Boolean cube \(\{0,1\}^m\) on \(m=\lfloor\log_2 N\rfloor\) bits. For \(1\le p<2\) use its usual coordinate embedding in \(\ell_p^m\). For \(p\ge2\) send \(x\) to the function \(\sum_{i=1}^m x_i\epsilon_i\) on the uniform sign cube with independent signs \(\epsilon_i\). Edges have length one. At Hamming distance \(h\) the latter distance is at least \(c\min(h,\sqrt{ph})\). For \(p\ge h\) use the following event. Absorb the \(h\) nonzero coefficients of the difference into their signs. All \(h\) resulting signs are positive with probability \(2^{-h}\). For \(2\le p<h\) put \(q=\lfloor p/2\rfloor\) and retain just the terms with \(q\) distinct indices occurring twice in the \(2q\)-th moment. These contribute

\[              \binom hq(2q)!/2^q\ge (c qh)^q ,\]

which suffices by monotonicity of moments. These finite function spaces embed isometrically into the corresponding \(L_p\) by equal-measure intervals.

Take \(\Delta\) a small absolute multiple of \(m^{1/p}\) below two and of \(\min(m,\sqrt{pm})\) otherwise. Each part lies in a Hamming ball of radius \(m/8\) about any of its points, so its size is at most \(2^{c_0m}\) for an absolute \(c_0<1\) by the binomial bound. A set of size \(s\) spans at most \(s\log_2(s)/2\) edges. To see this, induct on dimension, splitting sizes \(a\le b\) across one bit and counting at most \(a\) crossing edges. The loss in the two inductive bounds pays \(a\) since base-two binary entropy at \(a/(a+b)\) is at least \(2a/(a+b)\) by concavity. Thus every partition cuts at least a fraction \(1-c_0\) of all cube edges. Averaging over the partition law forces \(\sigma\ge(1-c_0)\Delta\). The cube has at most \(N\) points and therefore doubling constant at most \(N\).\end{namedproof}

\section{Fixed-radius neighborhoods}\label{sec:11}

The upper bounds at scale \(\Delta\) still hold for the entire \(c\Delta\) neighborhood of \(Y\) in \(L_p\) with an absolute \(c>0\). Keep the net of \(Y\) unchanged and take \(c\Delta\le v/2\). Each neighborhood point has a net point within \(v\) by approximation. Recenter any nonempty counting ball on a net point and double its radius for the same packing estimate. All arguments on finite sets of query points, the compactness step and the finite clock test continue to apply. This compares directly with \href{https://arxiv.org/pdf/2502.10543v3\#page=12}{Naor and Ren, Theorem 1.14}. The neighborhood may be much larger than the original set. The guarantee concerns that specified scale only.

\section{From reversible motion to Euclidean distortion}\label{sec:12}

\begin{statementblock}{Theorem}{distortion}{Euclidean distortion and terminal distances}

Every \(n\)-point metric space satisfying (1\textquotesingle) embeds into Hilbert space with distortion at most \(CM\sqrt{\log n}\) for \(n\ge2\). Thus for \(2\le p<\infty\)

\[              c_2^n(L_p)\le C\sqrt{p\log n},                  \tag{9}\]

where \(c_2^n\) denotes the worst Euclidean distortion of at most \(n\) points. Distortion is the least Lipschitz constant after requiring that no pair contracts.

In fact the number of points can be replaced by the mass of a single ball, and the set of queries can be infinite. Let \(X\) satisfy (1\textquotesingle) and let its points have images under any 1-Lipschitz map into a metric space with distance \(\rho\). Use \(\rho(x,y)\) also for distance between images. Fix a probability \(\nu\) on a nonempty finite set \(T\) of terminals in the image space. Give each terminal positive mass, write \(\nu_*\) for the smallest mass and put \(b(x)=\rho(x,T)\). There is one Hilbert map \(F\) with

\[ \begin{aligned}
   \|F(x)-F(y)\|
      &\le C M d(x,y)\sqrt{\log(e/a(x,y))},\\
   a(x,y)&=\max\{\nu_*,\nu(B_\rho(x,d(x,y)))\},\\
   \|F(x)-F(y)\|&\ge \rho(x,y)
       \quad\text{if }\rho(x,y)\ge64\min\{b(x),b(y)\}.
 \end{aligned}\]

\prooflink{distortion}{Proof}\end{statementblock}

Divide (9) by \(\log n\). The ratio is at most \(C\sqrt{p/\log n}\), which tends to zero throughout \(2\le p=o(\log n)\). This resolves \href{https://arxiv.org/pdf/2502.10543v3\#page=5}{Conjecture 1.2 of Naor and Ren}. Their Question 1.3 asks for the sharp power of \(\log n\) at each fixed \(p\), which (9) alone does not supply for \(p>2\).

Apply the first line in either order. To recover the finite theorem, take the identity and give every point mass \(1/n\). With \(k\) equally weighted terminals the map is globally \(CM\sqrt{\log(ek)}\)-Lipschitz and contracts no terminal pair, including pairs with only one terminal. The reduction of \href{https://arxiv.org/pdf/1603.02321\#page=9}{Elkin, Filtser and Neiman, page 9} needs a Lipschitz extendable embedding on the terminals. Here we produce the map on the whole space directly.

On an ordered finite metric space give point \(j\) mass proportional to \(1/j^2\). Then no distance contracts, and every pair involving point \(j\) expands by at most \(CM\sqrt{\log(ej)}\). Even the two points of lowest priority pay a constant times \(M\) if a fixed fraction of the mass is within their mutual distance of one of them. For comparison, \href{https://arxiv.org/pdf/1609.08801\#page=7}{Bartal, Filtser and Neiman, Corollaries 2 and 3} give Hilbert bounds \(O(\log(ej))\) for general metrics and \(O(\sqrt{\tau\log(ej)})\) under \(\tau\)-decomposability. They also bound the dimension. Our hypothesis concerns the motion of walks. On \(n\ge2\) points we too may take dimension \(O(\log n)\) by Johnson-Lindenstrauss. Indeed, on the span of the images take \(m\) independent standard Gaussian rows divided by \(\sqrt m\). Each nonzero squared distance is multiplied by a variable of law \(\chi_m^2/m\), outside \([1/2,2]\) with probability at most \(2e^{-cm}\) by the exponential moment bound. Take \(m=\lceil C\log n\rceil\), union bound over pairs and rescale by \(\sqrt2\).

\begin{namedproof}{Theorem}{distortion}{Proof}

The point of (7) is that squared costs add across scales. To make their sum depend on \(n\), each point must pay for growth near itself. Even an additive one per scale could cost the logarithm of the aspect ratio.

\subsection{Choosing the local cost}\label{choosing-the-local-cost}

We can make the same map pay the smaller of two prices. Write \(\psi(u)=\min\{u,M\sqrt u\}\). At growth \(H\ge1\) we may replace \(M\sqrt H\) in (7) by \(\psi(H)\). Indeed, the power weights for a general metric also give unit vectors. Take \(l=\lceil H\rceil+1\) and normalize the vector with coordinates \(\sqrt{\nu(a)}(2-\rho(x,a)/v)_+^l\). For two such vectors before normalization let \(W\) be the sum of their squared norms. The union of the supports has mass at most \(e^H W\) by (2), now counting sites by mass. The power rule and Hölder bound their distance by

\[   \frac{l\,d(x,y)}v(e^HW)^{1/(2l)} W^{1/2-1/(2l)}.\]

The larger norm is at least \(\sqrt{W/2}\). Normalization costs at most twice its reciprocal. This proves the linear price \(CH\). We choose the better construction for each growth class, before comparing any pair.

First take \(X\) finite. Measure \(m(x,r)\) by \(\nu\) in the image space. The local estimate (7) applies unchanged. Indeed in (2) and (4) draw the first label proportionally to its mass inside the ball and use \(r_a=\nu(a)/(64m(a,8v))\). The bound on \(p_0/r_a\) and the sum of the \(r_a\) over nearby labels are unchanged. These are the only places the choice of mass enters.

For dyadic \(v\) and \(b(x)\le v/2\) put

\[       G_v(x)=\log\frac{m(x,32v)}{m(x,v/2)} .\]

\textbf{How many times does one increase in mass cost us?} Fix a dyadic \(v_0\ge2b(x)\) and write \(\Delta_j\) for the logarithm of the mass ratio from radius \(2^j v_0/2\) to twice that radius. A dot marks an increment used in the row sum. The two lines isolate a single column.

\[\begin{array}{rccccc|c|cccccc}
 j &0&1&2&3&4&5&6&7&8&9&10&11\\
 G_{v_0}    &\bullet&\bullet&\bullet&\bullet&\bullet&\bullet&&&&&&\\
 G_{2v_0}   &&\bullet&\bullet&\bullet&\bullet&\bullet&\bullet&&&&&\\
 G_{4v_0}   &&&\bullet&\bullet&\bullet&\bullet&\bullet&\bullet&&&&\\
 G_{8v_0}   &&&&\bullet&\bullet&\bullet&\bullet&\bullet&\bullet&&&\\
 G_{16v_0}  &&&&&\bullet&\bullet&\bullet&\bullet&\bullet&\bullet&&\\
 G_{32v_0}  &&&&&&\bullet&\bullet&\bullet&\bullet&\bullet&\bullet&\\
 G_{64v_0}  &&&&&&&\bullet&\bullet&\bullet&\bullet&\bullet&\bullet
\end{array}\]

The first six rows all use \(\Delta_5\). The seventh starts just beyond it. Continue the pattern downwards. Since \(32v/(v/2)=2^6\), row \(2^k v_0\) uses exactly the columns \(k\le j\le k+5\). Each increment occurs at most six times, and exactly six times for \(j\ge5\). Summing by columns and telescoping the increments gives

\[       \sum_{v\ge v_0}G_v(x)\le6\log\frac1{m(x,v_0/2)}.      \tag{10}\]

For \(i\ge0\) let \(Y_i\) be the points satisfying (2) with \(H=2^i\). On each \(Y_i\) use the cheaper unit vectors \(q_i\). If \(b(x)\le v/2\) and \(2^i\ge G_v(x)\) then \(B_d(x,v/2)\subset Y_i\) by ball inclusion. Stop at the least index \(L\) with \(2^L\ge\log(e/\nu_*)\). A query far from all terminals belongs to none of these sets. Give such points a common extra coordinate called the default. To combine the maps put

\[    \theta_i(x)=\frac{\pi}{2}\min\{1,4d(x,X\setminus Y_i)/v\},
    \qquad
    b_i(x)=\sin\theta_i(x)\prod_{l<i}\cos\theta_l(x),\]

taking \(\theta_i=\pi/2\) for an empty complement. Set \(b_*=\prod_{i=0}^L\cos\theta_i\). Then \(\sum_i b_i^2+b_*^2=1\) and \(b_i\) vanishes outside \(Y_i\). Use \(Q(x)=\bigoplus_i b_i(x)q_i(x)\oplus b_*(x)e_*\), interpreting a zero summand as zero even where \(q_i\) is undefined.

For \(d(x,y)\le v/8\) and \(b(x)\le v/2\) there are no contributions beyond the first \(I\) with \(2^I\ge\max(1,G_v(x))\), including from the default. Indeed the angle at \(I\) is \(\pi/2\) at both points. Each \(b_i\) is \(C(i+1)/v\)-Lipschitz by the product rule. Thus

\[ \begin{aligned}
     \|Q(x)-Q(y)\|_2^2
        &\le C \sum_{i\le I} ((i+1)^2+\psi(2^i)^2)
                           \frac{d(x,y)^2}{v^2}\\
        &\le C' \psi(1+G_v(x))^2\frac{d(x,y)^2}{v^2}.
 \end{aligned}\]

Here the smaller coefficient pays for changing the unit vector, so only coefficients need comparison if a point is missing. The final sum is geometric up to a constant since \((i+1)^2\lesssim 2^i\le\psi(2^i)^2\) and each doubling at least doubles the squared price. Without the restriction on \(b(x)\) sum all the way to \(L\) and include the default. Its coefficient costs \(O((L+1)/v)\) in Lipschitz norm. This gives the same bound with \(\log(e/\nu_*)\) in place of \(1+G_v(x)\).

\subsection{No charge at points with little growth}\label{no-charge-at-points-with-little-growth}

Call \(x\) flat if \(m(x,4v)<\tfrac32 m(x,v/2)\). Use \(\rho\) for distances in this paragraph. Two flat points at distance at most \(2v\) have distance at most \(v\). Otherwise the two \(v/2\) balls would be disjoint and both contained in each \(4v\) ball, impossible at the point with the smaller count. Thus distance at most \(2v\) is an equivalence relation on the flat points, by the triangle inequality. Each class has diameter at most \(v\), and distinct classes are more than \(2v\) apart.

For each class choose one additional unit coordinate, labelled by a terminal within \(v/2\) of a representative. Such a terminal exists by flatness. Let \(r\) be distance in \(\rho\) to the flat set and put \(\beta=\frac{\pi}{2}\min(1,(4r/v-1)_+)\), taking \(\beta=\pi/2\) if that set is empty. Set

\[             Q_v(x)=\sin\beta(x) Q(x)\oplus
                         \cos\beta(x)e_{\mathrm{class}(x)} .\]

Where the second coefficient is positive the class is unique. Otherwise the summand is zero. Every nondefault coordinate has a label within \(8v\) in \(\rho\). For \(d(x,y)\le v/8\) two positive second coefficients use the same class. If \(x\) is flat the vectors coincide. Otherwise, provided \(b(x)\le v/2\), the inequality \(G_v(x)\ge\log(3/2)\) absorbs the constant term and the cost of changing \(\beta\). Consequently

\[        v^2\|Q_v(x)-Q_v(y)\|_2^2
            \le C\psi(G_v(x))^2d(x,y)^2
               \quad(d(x,y)\le v/8,\ b(x)\le v/2).             \tag{11}\]

\subsection{Sum the scales}\label{sum-the-scales}

Use the orthogonal sum of \(v(Q_v(x)-Q_v(o))\) for a fixed basepoint \(o\). For a pair at distance \(\delta=d(x,y)>0\), scales \(v<8\delta\) cost \(O(\delta^2)\) in squared distance by the unit norm. For \(v\ge8\delta\) consider three cases.

\begin{itemize}
\tightlist
\item
  When \(v\ge2b(x)\), apply (10) and (11) starting at the least such scale above or equal to \(8\delta\). The denominator in (10) is at least \(a(x,y)\).
\item
  When \(b(x)/2\le v<2b(x)\) there are at most two dyadic scales. Here \(b(x)>\delta\), so \(a(x,y)=\nu_*\). The bound with \(\log(e/\nu_*)\) pays for the whole sum at those scales, including the Lipschitz cutoff \(\beta\).
\item
  When \(v<b(x)/2\), both vectors use only the default. Indeed the points are farther than \(v\) from every terminal and farther than \(v/2\) from the flat set.
\end{itemize}

This proves convergence and the upper bound. Now suppose \(D=\rho(x,y)>0\) and \(b(x)\le D/64\). At the dyadic scale \(D/32\le v<D/16\), the vector at \(x\) has no default coordinate. The remaining supports at \(x,y\) are disjoint, since any shared label would give \(D\le16v\). Thus this summand contributes \(\sqrt2\,v\) in distance. Rescaling by an absolute factor gives the lower bound.

For arbitrary \(X\) impose the pair inequalities on a Gram matrix with the image of one fixed point set to zero. Cauchy-Schwarz and the upper estimate bound each entry. Positive semidefiniteness on every finite set and the pair requirements are closed conditions. Every finite list is feasible by the finite argument, since \(T\) lies in the auxiliary space and can be kept fixed. Product compactness and the Hilbert realization of a positive semidefinite kernel finish the proof of Theorem \ref{thm:distortion}.\end{namedproof}

\subsection{Where the fixed-exponent estimates lose uniformity}\label{where-the-fixed-exponent-estimates-lose-uniformity}

Could tracking the constants in \href{https://hexagonmath.org/pdf/2612.04510v1\#page=6}{Li\textquotesingle s proof, Sections 5 and 6} give (9)? We exhibit one graph on which the separate estimates together cost at least order \(\log N\) already at \(p\asymp(\log N)^{1/3}\). A cycle forces two large operator costs. A cube makes the entropy budget sharp.

Write \(E_A=\sum_e A_e\|\partial_e f\|_p^2\) for a map \(f\) on \(N\) vertices, with \(\partial_e\) the difference across an unordered pair and \(A_e\) its nonnegative weight. Let \(D\preceq B\) mean that the \(D\)-energy of every real function is bounded by its \(B\)-energy. We use \href{https://hexagonmath.org/pdf/2612.04510v1\#page=8}{Li\textquotesingle s choice for \(p>2\)} of vertex masses \(s_x=\sum_{e\ni x} B_e\|\partial_e f\|_p^2\). Put \(Lu(x)=s_x^{-1}\sum_y B_{xy}(u(x)-u(y))\), \(H=\sqrt L\) and \(K_t=(I+tL)^{-2}\). For a stochastic matrix \(K\) let \(h_e(K)\) be the Euclidean distance between the entrywise square roots of its two endpoint rows. Set

\[  w_e=\int_0^\infty h_e(K_t)^2\,dt,\qquad
  W=\sum_e D_e w_e,\quad Y=\sum_x s_x\|Hf(x)\|_p^p.\]

Take the \textbf{best} constant \(R\) in Li\textquotesingle s Lemma 6 on this graph, in norm form. For all real \(u\) it must satisfy

\[  \sum_e D_e w_e^{1-p/2}|\partial_e u|^p
      \le R^p\sum_x s_x |Hu(x)|^p .\]

Apply this to each coordinate of \(f\), sum, then use Hölder with weights \(D_e w_e\). The resulting bound is

\[   \left(\frac{E_D}{E_B}\right)^{1/2}
       \le R\left(\frac{Y}{E_B}\right)^{1/p}
              \left(\frac W{E_B}\right)^{1/2-1/p}.\]

\textbf{One graph for all three factors.} Take \(p\ge3\), \(m=2\lceil e^p\rceil\), \(d=\lceil p^3\rceil\) and \(V=C_m\times\{0,1\}^d\times\{0,1\}\). The \(B\)-edges move one cycle step, flip one cube bit or flip the last bit, with weights \(1,1/d,3\) respectively. For each cycle or cube move, take a \(D\)-edge making that move and flipping the last bit, at half the move\textquotesingle s weight. Then \(D\preceq B\). Indeed, sum over both orientations and split each diagonal into the move followed by the last flip. The inequality \((a+b)^2\le2a^2+2b^2\) pays for the move, and the total incoming weight of ordinary moves is three.

Let \(g(j)\) be distance from zero on the cycle. The map \(f(j,z,b)=(g(j),g(j+1),z,b)\) is injective. All masses equal \(s=2\cdot2^{2/p}+4\), so \(E_B=Ns/2\). On functions of \(j\) alone, \(H=\sqrt{2/s}\,H_0\) with \(H_0=\sqrt{I-P}\) for the neighbor average \(P\). Since \((I-P)g=\delta_{m/2}-\delta_0\) and \(I-P\) has Fourier eigenvalues \(2\sin^2(\pi k/m)\), inversion gives

\[  -H_0 g(0)=\frac{\sqrt2}m
      \sum_{\substack{1\le k<m\\ k\ \mathrm{odd}}}
           \frac1{\sin(\pi k/m)}\gtrsim\log m .\]

The vertices with \(j=0\) alone give \((Y/E_B)^{1/p}\gtrsim m^{-1/p}\log m\gtrsim p\).

\textbf{Two different lengths.} On a cube diagonal the sign of the flipped cube bit is an eigenfunction of \(L\) with eigenvalue \(2/(ds)\). Testing the two rows on this sign gives total variation at least \((1+2t/(ds))^{-2}\), hence the same lower bound on \(h_e(K_t)\) by Cauchy-Schwarz. Thus \(w_e\gtrsim d\) there and \(W/E_B\gtrsim d\).

On a cycle diagonal, instead, \(w_e\lesssim\log m\). Indeed, \(K_t=\int_0^\infty a e^{-a}e^{-atL}\,da\) by spectral calculus. Squared Hellinger distance is jointly convex by concavity of the geometric mean. The heat kernel factors, and the cube marginals agree. Changing variables \(r=at\) therefore gives

\[   w_e\le\int_0^\infty h_e(Q_r)^2\,dr,\]

where \(Q_r\) is the heat kernel on the cycle and last bit alone, keeping mass \(s\) at each vertex. The sum of its row entropies weighted by \(s\) is at most \(2ms\log(2m)\). Differentiating at \(r>0\) and summing over unordered edges gives a derivative at least \(4\sum_e B_e h_e(Q_r)^2\) by \((a-b)(\log a-\log b)\ge4(\sqrt a-\sqrt b)^2\). This dominates the corresponding sum on cycle diagonals by \(D\preceq B\) on the smaller graph, applied to the square roots of the columns. All \(2m\) diagonals are equivalent by symmetry. Integration proves the bound.

\textbf{The scalar test.} Solve \(Hu(j)=g(j)-g(j-1)\) on the cycle with zero mean. The right side has absolute value one. Taking a forward difference gives \(u(j+1)-u(j)=-\sqrt{2s}\,H_0g(j)\) since \(H\) commutes with shifts. The cycle diagonals from \(j=0\) to \(j=1\) alone force

\[ R\gtrsim m^{-1/p}\frac{\log m}{(\log m)^{1/2-1/p}}
       \gtrsim \sqrt p .\]

Thus even with the exact \(Y,W\) the product costs at least \(c p^{3/2}d^{1/2-1/p}\gtrsim\log N\), whereas \(E_D/E_B\) stays bounded. The loss concerns the separate estimates with these masses. A joint estimate could exploit the difference between the scalar test and the coordinates of \(f\).

\subsection{How much mass do we need to see?}\label{how-much-mass-do-we-need-to-see}

We can choose how far to look for mass even \textbf{after} the map is fixed. This removes the support assumption on the measure. Take any \(X\) satisfying (1\textquotesingle), any 1-Lipschitz map to a metric space \(Z\) with image distances \(\rho\) and any Borel probability \(\nu\) on \(Z\). There is a single Hilbert map \(F\) such that for every ordered pair \(x\ne y\), writing \(\delta=d(x,y)\), we have

\[ \rho(x,y)^2\le\|F(x)-F(y)\|^2
 \le C\inf_{R\ge\delta}
 \left\{R^2+\delta^2\psi\left(\log\frac1{\nu(B_\rho(x,R))}\right)^2\right\}.\]

A zero mass costs infinity. Some finite radius always has positive mass. For the identity map this controls all pairs, even if the measure misses an open set. For instance, with all mass at one point \(o\), every distance from \(o\) has constant distortion independently of \(M\). There is no global Lipschitz claim for pairs far from the support.

First take finitely many queries and a finitely supported probability giving positive mass to every query image. Use its atoms as terminals. Thus \(b(x)=0\) on the queries and all image distances survive. In the very same sum, pay \(O(R^2)\) for \(v<8R\) by the unit norm. For larger scales (10) and (11) give total squared cost at most \(C\delta^2\psi(\log(1/\nu(B_\rho(x,R))))^2\). Indeed \(\sum_v\psi(G_v)^2\le\psi(\sum_v G_v)^2\) by applying the two bounds separately, and \(\psi(6u)\le6\psi(u)\). In particular there is no additive charge inside the logarithm. If the ball contains all the mass, every larger scale costs zero.

For a finite list of pairs and radii of positive ball mass, partition \(Z\) into the atoms of the finite algebra generated by these balls. Put the mass of each positive atom at one point of that atom. Mix in a fraction \(\eta>0\) of the uniform law on the query images. This preserves at least \(1-\eta\) of each indicated mass. Let \(\eta\) tend to zero. With one image fixed at the origin the resulting Gram matrices have a convergent subsequence. Indeed we may add one finite radius of positive mass for each pair with the basepoint before taking the limit. The same bounds make the product compactness argument above apply to all pairs and radii at once.

In particular, for the identity and any Borel probability on \(X\), fix \(x\) and \(0<\varepsilon<1\). The points \(y\ne x\) with stretch greater than \(C\sqrt{1+M^2\log(1/\varepsilon)}\) lie in a Borel set of mass at most \(\varepsilon\). Take \(R=d(x,y)\). The closed balls about \(x\) with mass less than \(\varepsilon\) have a countable cofinal subfamily, so their union has mass at most \(\varepsilon\). This formulation needs no measurability of \(F\).

\section{Matching examples for growing exponents}\label{sec:13}

For \(2\le p\le\log n\) we have

\[     c_2^n(L_p)\ \ge\ c p
          \left(\frac{\log n}{p}\right)^{1/2-1/p}.             \tag{12}\]

In particular, for \(p\ge\max(2,\log\log n)\) including infinity,

\[             c_2^n(L_p)\asymp\min\{\log n,\sqrt{p\log n}\}.    \tag{13}\]

\subsection{Which lower bounds already follow from earlier work?}\label{which-lower-bounds-already-follow-from-earlier-work}

There is a short route to (12) and to the lower bound in (13). In fact it also respects a prescribed doubling bound \(\lambda\) when \(p\ge\log\log n\). We give the reduction to distinguish the role of the direct construction below.

Put \(B=\min\{p,\log\lambda,\log n\}\), with \(\lambda\) at least a sufficiently large absolute constant. By \href{https://arxiv.org/pdf/0910.0277\#page=3}{Jaffe, Lee and Moharrami, Theorem 1.1}, using their Claim 2.7 and Corollary 3.5, take a metric on at most \(n\) points with doubling constant \(O(e^{cB})\) and Euclidean distortion \(\gtrsim\sqrt{B\log n}\), for a small absolute \(c>0\). Here and below bounded sizes cost only an adjustment of constants. By \href{https://drops.dagstuhl.de/storage/00lipics/lipics-vol099-socg2018/LIPIcs.SoCG.2018.36/LIPIcs.SoCG.2018.36.pdf\#page=11}{Elkin and Neiman, Theorem 7}, taking all points as terminals and error \(1/2\), this metric embeds with distortion at most \(3/2\) into \(\ell_\infty^D\) for \(D\lesssim e^{O(cB)}\log n\). The identity into \(\ell_p^D\) costs at most \(D^{1/p}\lesssim(\log n)^{1/p}\). Any subsequent Hilbert embedding must therefore have distortion at least a constant times \(\sqrt{B\log n}/(\log n)^{1/p}\). Without a doubling restriction this gives (12) since \(p^{1/p}\) is bounded.

If \(p\ge\log\log n\) the total distortion \(K\) into \(L_p\) is absolutely bounded. An image ball pulls back into a ball of the same radius after rescaling to avoid contraction. Halving the radius \(\lceil\log_2(2K)\rceil\) times before mapping forward covers the image ball at half the radius. Thus a sufficiently small \(c\) and large lower cutoff on \(\lambda\) keep the image doubling constant at most \(\lambda\).

For smaller \(p\) this last argument can lose the prescribed doubling bound. We instead build the layers directly in \(L_p\). On each replacement we interpolate the old coordinates and add coordinates to separate the new branches. We need large distances within the middle layers and small distances on the final edges. We never need to preserve every graph distance.

\subsection{One replacement}\label{one-replacement}

Take an integer \(b\ge2\) and a bounded degree expander on \(N=\lceil e^{C_0 b}\rceil\) vertices with \(C_0\) absolute. For completeness, take the undirected multigraph of \(100\) independent uniform permutations, with one edge per input per permutation. For a set of size \(a\le N/2\) the chance that fewer than \(10a\) of its outgoing arcs leave is at most \(\binom{100a}{10a}(a/N)^{90a}\). Indeed prescribe the arcs that have to stay inside and sample without replacement within each permutation. After counting sets the sum of the bounds is at most

\[        \sum_{a\le N/2}\big[e(10e)^{10}(a/N)^{89}\big]^a<1 .\]

Fix a successful graph. The average of the permutations and their inverses has conductance at least \(1/20\). Make this kernel half lazy to obtain a uniform reversible kernel \(P\) with nonnegative spectrum. Cheeger\textquotesingle s inequality bounds its norm on mean-zero functions by \(1-c\). The result also holds for Hilbert-valued functions by applying it in coordinates.

For \(p\ge b\) use the vectors \(u_i\) of truncated distances \(\min(b,d_G(i,j))\) to all vertices \(j\), on the uniform probability space. Each has \(L_p\) norm at most \(b\). Neighbors differ by at most one. Two independent uniform vertices have mean squared \(L_p\) distance between these vectors at least \(c b^2\). In fact a ball of graph radius \(b\) occupies at most half the graph for \(C_0\) large by the degree bound. For distance at least \(b\) the single coordinate at one endpoint contributes at least \(b/N^{1/p}\gtrsim b\) to the norm.

Start with one edge of nominal length one from \(0\) to \(1\). We keep this first coordinate, called height, throughout. Put \(q=3b+2\). To replace a directed edge from \(z\) to \(z'\) of nominal length \(s\) take \(q\) steps of height \(a=s/q\). In the old coordinates the point at step \(h\) is \((1-h/q)z+(h/q)z'\). There is just one edge at the start and one at the end. In between, use layers \(j=0,\ldots,3b\) at steps \(h=j+1\). Give layer \(j\) the new coordinates

\[          a\min\{j/b,1,(3b-j)/b\}\,u_i .\]

Follow one path through the replacement. The two bullets are shared by every path. Numbers above arrows count child edges of nominal length \(a\). The lower line shows only the new expander coordinates, which vanish off this replacement.

\[ \begin{array}{ccccccccccc}
 z &\xrightarrow{1}&\bullet&\xrightarrow{b}&(b,i)
 &\xrightarrow{b}&(2b,i')&\xrightarrow{b}&\bullet&\xrightarrow{1}&z'\\
 0&&0&\nearrow&a u_i&\xrightarrow{\ P^b\ }&a u_{i'}&\searrow&0&&0
 \end{array}\]

Choose an expander vertex \(i\) at the first bullet and keep it fixed while the coefficient rises. Take \(b\) steps of \(P\) at full amplitude, ending at \(i'\). Keep \(i'\) fixed as the coefficient falls. Thus a step on a ramp costs at most \(a\|u_i\|_p/b\le a\) or the same with \(i'\). A middle step costs at most \(a\) because it joins neighbors or stays put. Jumping directly to full amplitude could cost order \(ab\) in one step.

All blocks combine by the \(p\)-sum or the maximum at infinity. One more coordinate per new vertex will keep different branches apart even after many replacements. Give each new vertex a coordinate equal to \(a\) there and zero at all other vertices of this generation and all older ones. Subsequent replacements interpolate these coordinates just like all others. The cost on any child edge, measured in units of \(a\), is at most one in the expander block and one on each of two vertex coordinates. Thus the \(p\)-th power of the edge length divided by \(a^p\) increases by at most three over the analogous parent ratio. At infinity the ratio stays one.

\subsection{Why Hilbert stretch accumulates}\label{why-hilbert-stretch-accumulates}

Consider a noncontracting map into Hilbert space defined on all points of the construction, retaining the old points at every step. Sample a path in the replacement by starting with a uniform index and using \(P\) in the middle. Let \(Z_h\) be its Hilbert image after step \(h=0,\ldots,q\), \(m_h\) its mean and \(V_h\) its mean squared deviation from that mean. In each middle layer \(V_h\gtrsim a^2 b^2\) by the independent pair estimate and noncontraction. For each middle transition,

\[   \mathbb E\|Z_{h+1}-Z_h\|^2-\|m_{h+1}-m_h\|^2
     \ge V_h+V_{h+1}-2(1-c)\sqrt{V_hV_{h+1}}
     \ge c(V_h+V_{h+1}).\]

This uses the spectral bound between the two centered layer functions, which need not coincide. Freezing the index throughout the middle would preserve each variance but lose this gain. Two identical centered functions could then move together at zero cost. On the ramps and the two end edges the left side is nonnegative. The mean increments sum to the displacement between the parent images. By Cauchy-Schwarz, averaging over all \(q\) child steps therefore gives

\[    \frac{1}{q}\sum_{h<q}
      \frac{\mathbb E\|Z_{h+1}-Z_h\|^2}{a^2}
         \ge \frac{\|m_q-m_0\|^2}{s^2}+c' b^2 .\]

Select a child realizing at least this average and repeat. After \(l\ge1\) replacements of every edge the Hilbert stretch on some final edge relative to nominal length is at least \(c b\sqrt l\). Its \(L_p\) length divided by its nominal length is at most \((3l+1)^{1/p}\), with value one at infinity. The number of points, including all intermediate layers, is at most \(\exp(C_1 b l)\) since one edge produces \(O(bN)\) edges and vertices.

\subsection{Counting branches in a ball}\label{counting-branches-in-a-ball}

The example has doubling constant at most \(\exp(C_2 b)\) independently of \(l\) and \(p\). The short common ends of the replacement preserve the degree of each old vertex, as in \href{https://arxiv.org/pdf/0910.0277\#page=2}{the use of tails by Jaffe, Lee and Moharrami}. Here we need control in the actual \(L_p\) metric. A ball could meet many branches that are far apart in the graph. This is why we kept a coordinate for each new vertex.

At generation \(j\) the height step is \(s_j=q^{-j}\). Every vertex in the final set lies over an edge of generation \(j\), meaning that it is a descendant in that replacement, endpoints included. Its projection to the coordinates through generation \(j\) lies on the straight segment joining the endpoints, at the prescribed height. The remaining coordinates have norm at most \(2s_j\). Indeed in the next generation their new contribution has norm at most \((b+1)s_{j+1}\), interpolation never increases this bound and later generations give a geometric series.

Consider a ball of radius \(r>0\). Choose the largest \(j\le l\) with \(s_j\ge8r\), taking \(j=0\) if none exists. If \(j>0\), round each height to the nearest generation-\(j\) height, breaking ties downwards, and take the corresponding endpoint of its edge. There are at most two rounded heights. At each rounded height there can be only one such endpoint in the list. Indeed all vertices at an interior grid height first appeared at the same generation \(i\le j\), determined by the grid. A point rounding to one of them has at least \(s_i/2\) in its identifying coordinate by interpolation along the generation-\(i\) edge. A point rounding to a different vertex at that height has zero there. Their distance would exceed \(2r\). Heights zero and one each have a unique vertex.

All degrees are at most \(\exp(O(b))\), so the ball meets descendants of at most \(\exp(O(b))\) edges at level \(j\). This is immediate also for \(j=0\). Refine each edge another four generations or until the construction ends. This still gives at most \(\exp(O(b))\) edges. If we have reached the last generation, count endpoints. Otherwise \(s_{j+4}<8r/q^3\le r/64\). Over each of these edges the projections of the points in the ball lie on a segment of length at most \(2r\), because projection is contractive. Divide it into pieces of length at most \(r/4\). Points projecting to the same piece are at distance at most \(r/4+4s_{j+4}\le r/2\). One center from each nonempty piece therefore suffices.

\subsection{Joint dependence on size, doubling and exponent}\label{joint-dependence-on-size-doubling-and-exponent}

Write \(D(n,\lambda,p)\) for the supremal Euclidean distortion of \(\lambda\)-doubling subsets of \(L_p\) with at most \(n\) points. For \(n\ge2\), \(2\le p\le\infty\) and \(\lambda\) at least an absolute constant \(\lambda_0\), put \(B=\min\{p,\log\lambda,\log n\}\). Then

\[ \sqrt{B\log n}\left(1+\frac{\log n}{B}\right)^{-1/p}
 \lesssim D(n,\lambda,p)
 \lesssim \min\{\sqrt{B\log n},\sqrt p\,(\log n)^{1/2-1/p}\}.\]

For large \(n\), choose \(b=\max(2,\lfloor c B\rfloor)\) and \(l=\lfloor\log n/(C_1 b)\rfloor\). For \(c\) sufficiently small and \(\lambda_0\) sufficiently large, \(b\le p\), \(e^{C_2 b}\le\lambda\) and \(l\asymp\log n/B\). The construction gives the lower bound. A pair handles bounded \(n\). The first upper bound combines the distortion theorem, Bourgain\textquotesingle s bound and the measured descent estimate recalled below. The second follows from the uniform distortion theorem proved later, which uses only the unrestricted layered examples for its lower bound. At infinity keep the first term.

The first estimate matches when \(p\ge\max\{2,\log\log n\}\). The second also gives sharpness whenever \(B\ge p/2\), since its ratio to the displayed lower estimate is \(\sqrt{p/B}\,(1/\log n+1/B)^{1/p}\). For instance at \(p=4\) even a sufficiently large constant doubling bound allows the full order \((\log n)^{1/4}\).

\subsection{Choosing the parameters}\label{choosing-the-parameters}

For large \(n\) take \(b=\max(2,\lfloor c_1\min(p,\log n)\rfloor)\) and \(l=\lfloor\log n/(C_1 b)\rfloor\), with \(c_1\) small. This gives (12). For \(p\ge\log\log n\) the factor \((3l+1)^{1/p}\) is absolutely bounded. For \(p\ge\log n\) the lower bound has order \(\log n\). The upper bound in (13) follows from (9) and Bourgain\textquotesingle s general \(O(\log n)\) embedding theorem, also recalled in \href{https://arxiv.org/pdf/2502.10543v3\#page=3}{Naor and Ren, Section 1.1}. Bounded \(n\) is covered by adjusting constants.

Thus for sequences \(p(n)\ge2\) the distortion is \(o(\log n)\) exactly when \(p=o(\log n)\). On any subsequence with \(p\ge c\log n\) the lower bound is logarithmic. In the range of (12), the right side there equals \(c p^{1/p}\sqrt p\,(\log n)^{1/2-1/p}\). Together with (13) this confirms the lower estimate suggested after \href{https://arxiv.org/pdf/2502.10543v3\#page=6}{Naor and Ren, (1.6)}.

\href{https://hexagonmath.org/pdf/2612.04510v1\#page=1}{Li\textquotesingle s main theorem} reports the sharper order in \(n\) at each fixed finite \(p>2\), with constants depending on \(p\). \href{https://hexagonmath.org/pdf/2612.04510v1\#page=4}{Li\textquotesingle s Lemma 4} also bounds a square root energy using entropy. That argument integrates over a family of squared resolvents. Here we localize the information about a label and sum the growth costs at each point. The estimates (9) and (12) still differ by a factor of order \((\log n/p)^{1/p}\) for \(2\le p\le\log n\). The joint heat estimate in the uniform distortion theorem closes this gap for sets with a cardinality bound.

\section{The transition at the Hilbert exponent}\label{sec:14}

How rapidly can the distortion grow if the exponent tends to two? Even convergence to the Hilbert exponent does not guarantee bounded distortion. We first give a quantitative estimate on both sides of two, then combine it with (13).

\begin{statementblock}{Theorem}{transition}{Distortion near two}

Let \(c_2^n(L_p)\) be the supremum over sets of two to \(n\) points in real \(L_p\) of the least Lipschitz constant of a noncontracting Hilbert embedding. For \(n\ge2\) and \(1<p<\infty\) put \(a=|1/2-1/p|\) and \(r=\max\{p,p/(p-1)\}\). With absolute positive constants \(c,C\),

\[   (c\log n)^a\le c_2^n(L_p)\le(Cr^3\log n)^a .\]

In particular, as \(p\to2\),

\[   \log c_2^n(L_p)=a\log\log n+O(|p-2|)\]

uniformly in \(n\). If \(n\to\infty\), \(p\to2\) and \(|p-2|\log\log n\to\alpha\in[0,\infty]\), the distortion tends to \(e^{\alpha/4}\) since \(a=|p-2|/(2p)\).

\end{statementblock}

\href{https://hexagonmath.org/pdf/2612.04510v1\#page=1}{Li\textquotesingle s main theorem} gives the power of \(\log n\) for each fixed exponent. We use his two weighted gradients. For the upper limit at two, Li\textquotesingle s Lemmas 3 and 6 at \(4/3\) and \(4\) suffice. Fix the graph and both measures before interpolating each operator with its Hilbert contraction. This puts the endpoint constants inside a power tending to zero. The lower limit requires the same care with constants in the examples. For large \(r\) the point is to stop a reverse martingale \textbf{before} taking conditional expectations. This gives a square root loss in the large-exponent gradient and matches the separate costs in the common example.

\subsection{Exact finite witnesses}\label{exact-finite-witnesses}

For \(p\le2\) take the sign cube of dimension \(k=\lfloor\log_2 n\rfloor\). For a Hilbert map, the mean squared distance to the antipode is at most the sum over the \(k\) coordinates of the mean squared distance on flipping that coordinate. Indeed in the orthonormal sign monomial basis the squared norm of the coefficient indexed by \(S\) enters with factors \(4\,1_{\{|S|\text{ odd}\}}\) and \(4|S|\). Noncontraction and an upper Lipschitz bound \(K\) give \(k^{2/p}\le kK^2\).

For \(p>2\) change the heights in \href{https://hexagonmath.org/pdf/2612.04510v1\#page=9}{Li\textquotesingle s quadrilaterals}. For \(k=\lfloor\log_4 n\rfloor\ge1\) start with the segment from \(0\) to \(e_1\) in \(\ell_p^{k+1}\). In round \(j+1\), \(0\le j<k\), replace each current edge \(x,y\) by the four edges from its ends to the pair

\[      (x+y)/2\ \pm\ 2^{-j-1}e_{j+2}.\]

Reuse the coordinate throughout the round and retain old points. Count edges with multiplicity. There are at most \(2+2(4^k-1)/3\le4^k\) points. Every level \(j\) edge has \(j+1\) nonzero increments, each of magnitude \(2^{-j}\). The new pair is at distance \(2^{-j}\). In Hilbert space the sum of the four squared sides is at least the sum of the two squared diagonals by the parallelogram identity. For a noncontracting map the sum of squared image lengths therefore increases by at least \(4^j2^{-2j}=1\) each round. Hence \(k+1\le K^2(k+1)^{2/p}\). The coordinate identity attains \(K=(k+1)^a\) by the norm comparison. On the sign cube scale the coordinate identity by \(k^a\) to attain \(K=k^a\). A pair suffices for \(n<4\).

\subsection{Two gradients on a finite graph}\label{two-gradients-on-a-finite-graph}

Fix a set \(V\) of \(N\ge2\) vertices. Orient its unordered pairs arbitrarily and write \(\partial_e\) for the difference. For nonnegative weights \(A\) let \(E_A(f)=\sum_e A_e\|\partial_e f\|^2\), in the norm of the target. Write \(D\preceq B\) if \(E_D\le E_B\) on all real functions. It suffices to bound \(E_D(f)/E_B(f)\) by \(K^2\) for the given distinct points \(f:V\to L_p\) and every such pair of weights. Indeed the cone of squared Hilbert distances is closed by recovering the Gram matrix with one point anchored at zero. If it misses the box with intervals \([d_e^2,K^2d_e^2]\), \(d_e=\|\partial_e f\|_p\), strict separation gives a functional \(B-D\) nonnegative on the cone and strictly negative on the box. Its maximum there is \(K^2E_B(f)-E_D(f)\) using disjoint positive and negative parts. This contradicts the bound.

We may add small positive weights to \(B\) and pass to a limit, so assume its support is connected. For positive vertex masses \(s_x\) of sum \(m\) use the operators on \(\ell_2(s)\)

\[ L u(x)=s_x^{-1}\sum_y B_{xy}(u(x)-u(y)),\qquad
 H=\sqrt L,\quad R_t=(I+tL)^{-1},\quad K_t=R_t^2.\]

Thus \(\|Hu\|_2^2=E_B(u)\). Write \(H^\dagger\) for the inverse on mean-zero functions extended by zero on constants. For \(A\preceq B\) and lengths \(\rho_e>0\) on its support put

\[ J_{A,\rho}u(e)=\partial_e u/\rho_e,\qquad
 T_{A,\rho}=J_{A,\rho}H^\dagger,\qquad
 \mu_e=A_e\rho_e^2.\]

The operator \(T_{A,\rho}\) from vertex to edge functions is a contraction at exponent two, and \(T_{A,\rho}Hu=J_{A,\rho}u\) since gradients kill constants. We will use two bounds on these same weighted spaces at other exponents. When \(A=B\), the adjoint for these measures satisfies \(T_{B,\rho}^* J_{B,\rho}u=Hu\) by the identity of forms.

\subsection{The gradient with a local mass constraint}\label{the-gradient-with-a-local-mass-constraint}

Suppose \(\sum_{e\ni x}A_e\rho_e^2\le s_x\). For \(1<q<2\), \href{https://hexagonmath.org/pdf/2612.04510v1\#page=3}{Li, Lemma 3} gives

\[   \|J_{A,\rho}u\|_q^q\le\frac{2}{q-1}\|Hu\|_q^q .\]

Here is the argument. For \(\lambda>0\) minimize \(\langle z-u,H(z-u)\rangle_s/2+\lambda\sum_x s_x|z_x|\). A minimizer exists by coercivity. For \(b=H(u-z)\) and \(h=Hu\), the optimality conditions give \(|b|\le\lambda\) and \(b=\lambda\,\mathrm{sign}(z)\) where \(z\ne0\). In particular \(\langle b,Hz\rangle_s\ge0\). Indeed \(H\) is a positive multiple of \(\int_0^\infty(I-R_t)t^{-3/2}dt\) by scalar spectral calculus, and \(R_t\) is reversible and stochastic by the minimum principle. Expand the form into pair differences of \(b\) and \(z\), which have the same sign. It follows that

\[ \|b\|_2^2\le 2\langle b,h\rangle_s-\|b\|_2^2
     \le\sum_x s_x\big(h_x^2-(|h_x|-\lambda)_+^2\big).\]

Edges meeting \(\{z\ne0\}\) have mass at most \(\|b\|_2^2/\lambda^2\). The others have \(A\)-energy at most \(E_B(u-z)=\|b\|_2^2\). Hence the integral of \(\min(\lambda^2,|J_{A,\rho}u|^2)\) against \(\mu\) is at most \(2\|b\|_2^2\). Integrate in \(\lambda\) with weight \(\lambda^{q-3}\). Splitting at \(|v|\), the two scalar integrals of \(\min(\lambda^2,v^2)\) and \(v^2-(|v|-\lambda)_+^2\) are \(2|v|^q/[q(2-q)]\) and \(2|v|^q/[q(q-1)(2-q)]\), respectively. This proves the claim. Taking \(u=H^\dagger h\) costs at most two for subtracting the mean. In particular \(\|T_{A,\rho}\|_{r'\to r'}\lesssim r\) for \(r\ge4\), where \(r'=r/(r-1)\).

\subsection{The gradient with an entropy budget}\label{the-gradient-with-an-entropy-budget}

For a stochastic matrix \(K\) let \(h_e(K)\) be the Euclidean distance between the square roots of its endpoint rows. Take \(\rho_e=\sqrt{w_e}\) where

\[    w_e=\int_0^\infty h_e(K_t)^2\,dt.\]

These numbers are positive by continuity at zero and finite by spectral convergence to stationarity with error \(O(t^{-2})\) and strictly positive limiting row. As in \href{https://hexagonmath.org/pdf/2612.04510v1\#page=4}{Li, Lemma 4},

\[             \sum_e A_e w_e\le (m/4)\log N .\]

Indeed the weighted sum of row entropies of \(R_t\) starts at zero and is at most \(m\log N\). Its derivative for \(t>0\) is \(\sum_z\langle L K_t(\cdot,z),\log R_t(\cdot,z)\rangle_s\) since \(R_t'=-L K_t\). Replacing \(\log R_t\) by \(\log K_t\) can only decrease this expression since \(t L K_t=R_t-K_t\) and the logarithm is increasing. All entries are positive by connectedness and the minimum principle. Expanding the form and using \((b-c)(\log b-\log c)\ge4(\sqrt b-\sqrt c)^2\) gives a lower bound \(4\sum_e B_e h_e(K_t)^2\). Apply \(A\preceq B\) to each square root column and integrate.

We claim that for \(r\ge4\),

\[      \|T_{A,\sqrt w}\|_{r\to r}\lesssim\sqrt r .\]

The next two steps keep track of the constants in the large-exponent estimate of \href{https://hexagonmath.org/pdf/2612.04510v1\#page=6}{Li, Lemma 6}. Normalize both measures \(s,\mu\) by \(m\), writing \(\pi,\nu\) for the results. The operator norm is unchanged.

\textbf{Reconstruction.} Fix consecutive integers \(l\le j\le b\) and \(t_j=u2^j\) with \(1\le u\le2\), also defining \(t_{b+1}\). For vertex functions \(g_j\) put

\[    Ug(e)=\frac1{\sqrt{w_e}}\partial_e
                 \sum_{j=l}^b \sqrt{t_j}K_{t_j}g_j .\]

We need one mean square bound and one pointwise bound.

\[ \begin{aligned}
    \|Ug\|_{L_2(\nu)}^2 &\lesssim\sum_j\|g_j\|_{L_2(\pi)}^2,\\
    |Ug(xy)|^2 &\le 4\sum_j
                 \big[K_{t_j}g_j^2(x)+K_{t_j}g_j^2(y)\big].
 \end{aligned}\]

In the second line \(K_t g^2(x)\) means \((K_t(g^2))(x)\). For the first bound use \(A\preceq B\) and Cauchy-Schwarz on each eigenspace of \(L\). The sum \(\sum_j t_j\lambda/(1+t_j\lambda)^4\) is bounded by two geometric series. For the second, if \(0\le t\le v\) and \(v>0\), the stochastic reversible matrices

\[ Q_{t,v}=K_t^{-1}K_v
    =\big((t/v)I+(1-t/v)R_v\big)^2\]

compose and \(K_tQ_{t,v}=K_v\). Hellinger distance decreases under a stochastic matrix by Cauchy-Schwarz in each column. Hence \(\sum_j t_j h_e(K_{t_j})^2\le2w_e\) by integrating on \([t_j/2,t_j]\). Factor each row difference as the difference of square roots times their sum, then apply Cauchy-Schwarz in the row entries and in \(j\).

\textbf{Stopping on one path.} Start a chain at time zero with law \(\pi\) and use transitions \(Q_{t,v}\) through \(t_l,\ldots,t_{b+1}\). Each marginal is \(\pi\). For real vertex data \(h\) the conditional mean of \(h(X_0)\) given the path from time \(t_j\) onward is \(M_j=(K_{t_j}h)(X_{t_j})\) by reversibility. Thus \(M_j\) is a martingale in decreasing index order. Write

\[ d_j=M_j-M_{j+1},\quad S_j^2=\sum_{k=j}^b d_k^2,\quad S=S_l.\]

For \(\lambda>0\) take

\[ g_j(x)=\mathbb E[d_j\mid X_{t_j}=x],\qquad
 g_j^0(x)=\mathbb E[d_j1_{\{S_j\le\lambda\}}\mid X_{t_j}=x].\]

The cutoff uses only the future from \(t_j\) onward. Thus conditioning also on \(X_0\) leaves these conditional means unchanged. Jensen\textquotesingle s inequality and the partial sums give

\[ \begin{aligned}
   \sum_j (K_{t_j}((g_j^0)^2))(x)
    &\le\mathbb E\Bigl[\sum_j d_j^2 1_{\{S_j\le\lambda\}}
                           \mid X_0=x\Bigr]\le\lambda^2,\\
   \sum_j\|g_j-g_j^0\|_{L_2(\pi)}^2
    &\le\mathbb E[S^2 1_{\{S>\lambda\}}].
 \end{aligned}\]

Consequently \(|Ug^0|\le\sqrt8\lambda\) and

\[  \nu\{|Ug|>4\lambda\}\lesssim
     \lambda^{-2}\mathbb E[S^2 1_{\{S>\lambda\}}].\]

Integration against \(r\lambda^{r-1}\) costs a factor \(r/(r-2)\le2\) before taking roots, so \(\|Ug\|_{L_r(\nu)}\lesssim\|S\|_r\).

For completeness \(\|S\|_r\lesssim\sqrt r\,\|h\|_{L_r(\pi)}\). In forward martingale order let \(Z_i\) be the values, \(b_i=Z_i-Z_{i-1}\) and \(V_i^2=\sum_{j=1}^i b_j^2\). If \(b_i^2\le V_{i-1}^2/r\) apply the mean value theorem. Otherwise \(V_i^2\le(r+1)b_i^2\). Together these yield

\[ V_i^r-V_{i-1}^r\le Cr V_{i-1}^{r-2} b_i^2
                        +(r+1)^{r/2}|b_i|^r .\]

In expectation replace \(b_i^2\) in the first term by \(Z_i^2-Z_{i-1}^2\). Summation by parts and monotonicity bound the sum before the factor \(Cr\) by \(\mathbb E[S^{r-2}Z_{\rm end}^2]\). For the other term, \(|(x+y)/2|^r+|(x-y)/2|^r\le(|x|^r+|y|^r)/2\) by the parallelogram identity and convexity. Conditional Jensen on the midpoint thus gives \(\sum_i\mathbb E|b_i|^r\le2^{r-1}\mathbb E|Z_{\rm end}|^r\). Apply Hölder to the first sum. If it accounts for at least half of \(\mathbb E S^r\), division gives the desired bound. Otherwise take roots in the second sum. Finally \(\|Z_{\rm end}\|_r\le\|h\|_{L_r(\pi)}\).

By composition \(K_{t_j}g_j=(K_{t_j}^2-K_{2t_j}^2)h\). Integrating \(Ug\) over \(1\le u\le2\) with measure \(du/u\) joins consecutive dyadic intervals. Minkowski preserves the bound up to an absolute factor. As the index range exhausts the integers the vertex sum after integration tends to

\[   \int_0^\infty (K_t^2-K_{2t}^2)h\,\frac{dt}{\sqrt t}
      =\gamma H^\dagger h,\qquad
   \gamma=\int_0^\infty
   \frac{(1+v)^{-4}-(1+2v)^{-4}}{\sqrt v}\,dv .\]

The constant eigenspace cancels. On eigenvalue \(\lambda>0\) substitute \(v=t\lambda\). The integral converges absolutely, \(0<\gamma<\infty\), and finitely many eigenspaces suffice. This proves the claimed norm bound.

\subsection{Returning to distances}\label{returning-to-distances}

For \(r\ge2\) let \(U_r\) bound the local gradient norm at \(r'\) and \(V_r\) the entropy gradient norm at \(r\). We may take

\[                   U_r V_r\le(Cr^3)^{1/2-1/r}.\]

For \(r\ge4\) this follows from the product \(O(r^{3/2})\), since \(r^{3/r}\) is bounded and \(1/2-1/r\ge1/4\). For \(2\le r\le4\) interpolate each fixed operator between exponent two and its endpoint \(4/3\) or \(4\) by Riesz-Thorin. The interpolation weight on the latter is \(4(1/2-1/r)\). The norm at two is at most one also for complex scalars. At the other endpoint splitting into real and imaginary parts costs at most two, absorbed before interpolation.

Suppose \(p>2\), so \(r=p\). Choose \(s_x=\sum_{e\ni x}B_e d_e^2\), whence \(m=2E_B(f)\). Use the adjoint identity on \(B\) with local lengths \(d_e\), then the entropy gradient on \(D\). Applying both scalar estimates coordinatewise and integrating over the underlying \(L_p\) space gives

\[ \begin{aligned}
  Y&=\sum_x s_x\|Hf(x)\|_p^p\le U_r^p E_B(f),\\
  \sum_e D_e w_e(d_e/\sqrt{w_e})^p&\le V_r^p Y .
 \end{aligned}\]

Hölder on the edge measure of mass at most \(m\log N/4\) now gives \(E_D(f)^{1/2}\le U_rV_r(\log N/2)^a E_B(f)^{1/2}\).

Suppose \(p<2\), so \(r'=p\). If \(E_D(f)>0\), choose \(s_x=\sum_{e\ni x}D_e d_e^2+E_D(f)/N\) so \(m=3E_D(f)\). Apply the local gradient on \(D\) and the adjoint of the entropy gradient on \(B\). This time

\[ E_D(f)^{1/p}\le U_rY^{1/p}
  \le U_r V_r
    \left(\sum_e B_e w_e(d_e/\sqrt{w_e})^p\right)^{1/p}
  \le U_r V_r (3 E_D(f)\log N/4)^a E_B(f)^{1/2}.\]

Divide by \(E_D(f)^a\). This proves the estimate, including the trivial cases \(E_D(f)=0\) and \(p=2\).

\subsection{What the separate estimates can deliver}\label{what-the-separate-estimates-can-deliver}

For \(p\ge4\) the product on the right of Li\textquotesingle s separated bound, using the actual \(Y\), \(W=\sum_e D_e w_e\) and the best scalar constant \(R\) in his Lemma 6, satisfies

\[ R (Y/E_B(f))^{1/p}(W/E_B(f))^a
      \lesssim p^{3/2}(\log N)^a .\]

Indeed \(R\le V_p\). In the common cycle and cube example \(N=4\lceil e^p\rceil 2^{\lceil p^3\rceil}\), the same product is at least a constant times this upper bound. Thus the separate losses are simultaneously attained, even with disjoint edge supports. This conclusion applies to the indicated product with Li\textquotesingle s vertex masses. The actual energy ratio \(E_D(f)/E_B(f)\) in that example stays bounded.

\textbf{Where do these estimates lose most?} Write \(L=\log n\) and \(T=\log L\). For \(4\le p\le L\), put \(B=\sqrt p\,L^{1/2-1/p}\). Then

\[       B\lesssim c_2^n(L_p)
            \lesssim B\min\{p,e^{T/p}\}.\]

Indeed (12) gives the lower bound since \(p^{1/p}\) is bounded. The transition theorem costs at most \(p\) times this scale, while (9) costs \(L^{1/p}\) times it. The first factor grows and the second decreases. For large \(n\) they cross at \(p\log p=T\), hence at \(p\) of order \(T/\log T\). This is the largest factor left by these estimates. The common example tests the separate estimates and gives no such loss for the distortion itself.

\section{The sharp dependence above two}\label{sec:15}

The separate scalar estimates can be large on the same graph. What if we could pass directly from the differences on the supply edges to those on the demand edges? We will do this by watching a function relax to its mean under heat flow. The integral of its rate of change recovers the function up to a constant, which disappears on taking differences.

\begin{statementblock}{Theorem}{heatlaw}{Uniform Euclidean distortion above two}

For \(n\ge2\) write \(D_n=\log(en)\). Uniformly for \(2\le p\le\infty\) we have

\[       c_2^n(L_p)\asymp
       \min\{D_n,\sqrt p\,D_n^{1/2-1/p}\}.\]

At infinity take the first term. All comparison constants are absolute.

\end{statementblock}

\begin{namedproof}{Theorem}{heatlaw}{Proof}

\subsection{How much smoothing can follow the square?}\label{how-much-smoothing-can-follow-the-square}

There are two costs. Squaring a smoothed derivative is cheap by convexity. Smoothing the square is more expensive, but lets us discard a different set of vertices at each cutoff height. We average over the split between these operations. The extra term that we must pay for now will control the variation of a weight in the energy estimate.

Recall that \(B\) gives the supply weights on unordered edges, \(s_x\) is the mass at vertex \(x\) and \(L\) is the positive graph Laplacian for these choices. Take a real function \(u\) on the vertices. For the heat operator \(P_t=e^{-tL}\) put

\[ u_t=P_tu,\quad G_t=Lu_t,\qquad
 \Gamma(v)(x)=\frac1{2s_x}\sum_y B_{xy}(v(x)-v(y))^2.\]

Thus \(L(v^2)=2vLv-2\Gamma(v)\). For \(0\le a\le 1/4\) set

\[ F(t,a)=P_{at}(G_{(1-a)t}^2),\qquad
 A_t=G_t^2+\int_0^{1/4} F(t,a)\,da .\]

The two smoothing times add up to \(t\). Moving some smoothing outside the square only increases the answer by Jensen. We need this larger quantity to reconstruct \(u\) after discarding selected vertices. For \(2<p<\infty\) we claim

\[ \left\|\left(\int_0^\infty A_t\,dt\right)^{1/2}\right\|_{L_p(s)}
       \lesssim \sqrt p\,\|\sqrt{\Gamma(u)}\|_{L_p(s)}.       \tag{H1}\]

Put \(r=p/2-1\), \(V_t=\delta+\int_t^\infty A_z\,dz\) with \(\delta>0\). Time derivatives and integrals below are justified by exponential decay on the finite mean-zero spectrum, uniformly over the indicated \(a\). The extra cost of smoothing after the square is itself a gradient term. Indeed, writing \(J(t,a)=P_{at}\Gamma(G_{(1-a)t})\), differentiation gives

\[ \partial_a F=2tJ,\quad \partial_t F=-LF-2(1-a)J.\]

The same term enters with opposite signs. More precisely, put

\[ S_t=2\Gamma(G_t)+2\int_0^{1/4}(1-a)J(t,a)\,da .\]

Integrating the first derivative in \(a\) and the second in time gives

\[ 0\le A_t-\tfrac54 G_t^2
   =2t\int_0^{1/4}(1/4-a)J(t,a)\,da\le t S_t/4,
 \quad LV_t=A_t-\int_t^\infty S_z\,dz .\]

Since \(V_t\) decreases pointwise, the second identity implies

\[ \begin{aligned}
 \int_0^\infty\langle LV_t,V_t^r\rangle_s\,dt
 &\le\int_0^\infty\langle A_t-tS_t,V_t^r\rangle_s\,dt\\
 &\le\int_0^\infty\langle 5G_t^2-3A_t,V_t^r\rangle_s\,dt .
 \end{aligned}                                               \tag{H2}\]

The first inequality integrates \(V_t^r\) from \(0\) to \(z\) before pairing with \(S_z\).

\subsection{Paying for the variation of the weight}\label{paying-for-the-variation-of-the-weight}

On each edge interpolate \(u_t,G_t,A_t,V_t\) affinely on a unit interval. Write primes for interval derivatives and set \(\mathcal I(H)=\sum_e B_e\int_0^1 H_e(x)\,dx\). If \(v\) is affine on each edge and \(w\) is continuous and edgewise smooth, \(\mathcal I(v'w')=\langle Lv,w\rangle_s\) by the fundamental theorem of calculus. Thus for \(E(t)=\mathcal I((u_t')^2V_t^r)\) we have

\[ \begin{aligned}
 E'(t)
 &=-2\langle G_t^2,V_t^r\rangle_s
   +r\mathcal I\big((2u_t' G_t V_t'-(u_t')^2 A_t)V_t^{r-1}\big)\\
 &\le-2\langle G_t^2,V_t^r\rangle_s+\langle LV_t,V_t^r\rangle_s .
 \end{aligned}\]

In the first line apply the interval identity with \(w=G_t V_t^r\). For the second, \(A_t\ge G_t^2\) even inside each interval by convexity, so the expression in parentheses is at most \((V_t')^2\). Apply the identity again with \(v=V_t\) and \(w=V_t^r\).

Integrate and use (H2). Since \(G_t^2\le4A_t/5\) at vertices, we obtain

\[ E(0)\ge\frac35\int_0^\infty \langle A_t,V_t^r\rangle_s\,dt
      =\frac{6}{5p}\sum_x s_x(V_0(x)^{p/2}-\delta^{p/2}).\]

Conversely bound \(V_0^r\) on each edge by the sum of its two endpoint values. Hölder on the vertices gives

\[ E(0)\le 2\langle\Gamma(u),V_0^r\rangle_s
 \le 2\|\sqrt{\Gamma(u)}\|_{L_p(s)}^2
       \|\sqrt{V_0}\|_{L_p(s)}^{p-2}.\]

Let \(\delta\) decrease to zero. This proves (H1).

\subsection{Reconstructing the function with one cutoff}\label{reconstructing-the-function-with-one-cutoff}

Use the same demand weights \(D\preceq B\) as in the transition theorem. Use the heat kernel for the entropy lengths, writing

\[       w_e=\int_0^\infty h_e(P_t)^2\,dt,\quad \nu_e=D_e w_e.\]

These lengths are positive and finite by continuity at zero and exponential convergence at infinity. For \(4\le p<\infty\), we will show

\[   \left(\sum_e \nu_e
          \left|\frac{\partial_e u}{\sqrt{w_e}}\right|^p\right)^{1/p}
     \lesssim\sqrt p\,\|\sqrt{\Gamma(u)}\|_{L_p(s)}.           \tag{H3}\]

Put \(b=1/16\) and on a finite time interval \([0,T]\) define

\[        Mg(e)=w_e^{-1/2}\partial_e\int_0^T P_{bt} g_t\,dt.\]

For any square integrable family \(g_t\),

\[ \begin{aligned}
  \|Mg\|_{L_2(\nu)}^2&\le(2b)^{-1}\int_0^T\|g_t\|_{L_2(s)}^2\,dt,\\
  |Mg(xy)|^2&\le(2/b)\int_0^T
                (P_{bt}g_t^2(x)+P_{bt}g_t^2(y))\,dt .
 \end{aligned}\]

Indeed use \(D\preceq B\) and Cauchy-Schwarz in each positive eigenspace, where \(\int_0^\infty\lambda e^{-2bt\lambda}dt=1/(2b)\). For the second line factor the row difference through square roots and use Cauchy-Schwarz over time and vertices. These are the heat versions of the two reconstruction bounds used above.

Now take \(g_t=G_{(1-b)t}\) and \(V=V_0\) at \(\delta=0\). We need control even if the heat operator in the second line starts at a later time \(z\).

\[  \int_z^T P_{b(t-z)}g_t^2\,dt\le 16V,\quad 0\le z\le T .     \tag{H4}\]

Indeed for \(0\le c\le b\) write \(g_t=P_{ct}G_{(1-b-c)t}\). Apply Jensen and average over \(c\). At fixed \(t>0\) put

\[        v=t-bz,\quad a=\frac{b(t-z)+ct}{v}.\]

The resulting integrand is \(F(v,a)\), with \(0\le a\le2b/(1-b)<1/4\), \(dc=(v/t)\,da\le da\) and \(dv=dt\). This proves (H4). A single choice of \(c\) would sample just a curve in this integral. The average fills a region inside the strip \(0\le a\le1/4\), so the same \(V\) controls every delayed start \(z\).

Keep \(g_t\) only on vertices with \(V\le\lambda^2\), calling the result \(g_t^0\). We claim that

\[ Z_z=\int_z^T P_{b(t-z)}(g_t^0)^2\,dt\le16\lambda^2\]

everywhere. This follows on the retained vertices from (H4) and positivity. Elsewhere \(Z_T=0\) and \(\partial_z Z_z=bL Z_z\). Run time backwards. At the first contact from below with \(16\lambda^2+\varepsilon(1+T-z)\), the maximizing vertex has \(L Z_z\ge0\), so its backward derivative is nonpositive. The barrier has strictly positive backward derivative. This contradiction proves the claim as \(\varepsilon\downarrow0\).

Take \(z=0\). The pointwise reconstruction bound now gives \(\|Mg^0\|_\infty\le C\lambda\). For the rest use the Hilbert bound and \(\int_0^T g_t^2dt\le V/(1-b)\) to obtain

\[ \nu\{|Mg|>2C\lambda\}
 \lesssim \lambda^{-2}\sum_{V(x)>\lambda^2}s_x V(x).\]

Integrating against \(p\lambda^{p-1}d\lambda\) costs a factor \(p/(p-2)\le2\) on the right. Thus \(\|Mg\|_{L_p(\nu)}\lesssim
\|\sqrt V\|_{L_p(s)}\). Finally \(\int_0^T P_{bt}g_t\,dt=u-P_Tu\) and the last term tends to a constant. Let \(T\) tend to infinity and apply (H1) to prove (H3).

\subsection{Entropy and distortion}\label{entropy-and-distortion}

The entropy of the stationary measure \(\pi=s/m\) pays for the lengths. With \(\mathcal H(\pi)=-\sum_x\pi_x\log\pi_x\) we have

\[           \sum_e D_e w_e\le (m/4)\mathcal H(\pi)
                         \le(m/4)\log N .\]

Indeed \(P_t\) is stochastic with positive entries for \(t>0\) by the exponential series for \(cI-L\) with \(c\) sufficiently large and connected support. Differentiate \(\sum_x s_x\mathcal H(P_t(x,\cdot))\) from zero to its limit \(m\mathcal H(\pi)\). As for the resolvent, expanding the form against the logarithm bounds the derivative below by \(4\sum_e B_e h_e(P_t)^2\ge4\sum_e D_e h_e(P_t)^2\).

Take \(4\le p<\infty\) and distinct points \(f:V\to L_p\). Choose \(s_x=\sum_y B_{xy}d_{xy}^2\), so \(m=2E_B(f)\). Apply (H3) pointwise in the underlying measure space of \(L_p\). The triangle inequality in \(L_{p/2}\) gives

\[ \|\Gamma(f)(x)\|_{p/2}\le
       (2s_x)^{-1}\sum_y B_{xy}d_{xy}^2=1/2 .\]

Thus the \(L_p(\nu)\) norm of \(d_e/\sqrt{w_e}\) is at most \(C\sqrt p\,m^{1/p}\). Hölder gives

\[   E_D(f)\lesssim p\,\mathcal H(\pi)^{1-2/p}E_B(f).\]

Apply the cone comparison and Bourgain\textquotesingle s bound. For \(2\le p\le4\) the transition theorem already suffices. For \(4\le p\le\log n\) the lower bound follows from (12) since \(p^{1/p}\) is bounded. For \(p\ge\log n\) use (13), including infinity. Bounded \(n\) only changes absolute constants. This proves the uniform distortion theorem.\end{namedproof}

\subsection{One formula for the logarithm}\label{one-formula-for-the-logarithm}

\begin{statementblock}{Corollary}{logarithm}{All exponents}

Put \(T=\log\log n\). As \(n\to\infty\), uniformly for \(1\le p\le\infty\),

\[ \log c_2^n(L_p)
  =\left|\frac1p-\frac12\right|
     \left(T+\log\min\{p,\log n\}+O(\log T)\right).\]

In particular the distortion tends to one exactly when \(|p-2|\log\log n\to0\). The error is inside the parentheses. The formula controls the logarithm even arbitrarily close to two. For \(p\ge2\) the error inside the parentheses is \(O(1)\). Below two it can still lose a power of \(T\) in distortion.

\end{statementblock}

\begin{namedproof}{Corollary}{logarithm}{Proof}

\textbf{Three ranges.} For \(4\le p\le\log n\) take logarithms in the uniform distortion theorem. Replacing \(\tfrac12\log p\) by \((\tfrac12-1/p)\log p\) costs at most \((\log p)/p\). For \(p\ge\log n\) the distortion has order \(\log n\) and \(2T/p\) is bounded. In both cases the coefficient of the parentheses is bounded away from zero. For \(T/(T-1)\le p\le4\) apply the transition theorem, using \(\log r=O(\log T)\) throughout and \(r\le4\) above two.

Finally suppose \(1\le p\le T/(T-1)\). The sign cube gives the lower bound also at one. For the upper bound every finite subset embeds isometrically into \(L_1\). Indeed for \(1<p<2\) the same characteristic function argument as for stable measurements gives a random linear functional with \(\mathbb E|Az|=b_p\|z\|_p\). The integral of \((1-e^{-t^p})/t^2\) is positive and finite, so division by \(b_p\) gives the isometry. The deterministic estimate of \href{https://arxiv.org/pdf/2410.21931v3\#page=14}{Chang, Naor and Ren} therefore gives \(\log c_2^n(L_p)\le T/2+O(1)\). Here \(1/p-1/2\) is within \(1/T\) of \(1/2\). This proves the formula and the criterion for convergence to one.\end{namedproof}

\section{Changing the target on a doubling set}\label{sec:16}

A set in \(L_p\) may have far fewer neighbors at each scale than its cardinality suggests. Does this help with Euclidean distortion? First we measure the cost of embedding arbitrary doubling metrics in \(L_q\). Then we exploit the fact that the points already lie in \(L_p\) to lower the exponent more cheaply. The final step applies the sharp Euclidean estimate to the image in \(L_q\).

\begin{statementblock}{Theorem}{targetlaw}{Doubling metrics in a varying target}

Let \(n\ge2\), \(\lambda\ge\lambda_0\) for an absolute constant \(\lambda_0\), \(L=\log(en)\) and \(B=\min\{\log\lambda,L\}\). For \(2\le q<\infty\) the supremum of least distortions into \(L_q\) among metrics of at most \(n\) points and doubling constant at most \(\lambda\) is of order

\[           L^{1/q}(1+B/q)^{1-1/q}.\]

For every \(2\le p\le\infty\) there is one such subset of \(L_p\) that simultaneously for \(2\le q\le p\), \(q<\infty\), requires distortion at least

\[            c L^{1/q-1/p}(1+\min\{p,B\}/q)^{1-1/q}.\]

Thus the first estimate is sharp even inside \(L_p\) if \(p\ge\max\{2,B,\log L\}\) and \(q\le p\). All constants in both estimates are absolute.

\prooflink{targetlaw}{Proof}\end{statementblock}

The first assertion is a benchmark. For fixed \(q\) its order follows from \href{https://arxiv.org/pdf/cs/0412008\#page=4}{the padded embedding theorem} and \href{https://arxiv.org/pdf/0910.0277\#page=3}{Jaffe, Lee and Moharrami, Theorem 1.1}. Their \href{https://arxiv.org/pdf/0910.0277v3\#page=9}{layer argument} also anticipates the dependence on \(q\) in the lower bound. The expander comparison costs \(O(q)\) in norm, and the gain per replacement in their Lemma 3.8 stays bounded below after taking the \(q\)th root. The extra requirement in the second assertion is a single witness inside \(L_p\) that respects the doubling bound and works for all the stated target exponents.

\begin{namedproof}{Theorem}{targetlaw}{Proof}

\textbf{Upper bound.} Use the proof of Theorem \ref{thm:distortion} with uniform mass, the identity as the image map and all points as terminals. We describe the changes. In the growth classes \(Y_i\) use \(H_i=q2^i\) starting at \(i=0\). Stop at the first \(J\) with \(H_J\ge B\). In class \(i<J\) take the normalized power vectors from that proof with coordinates

\[       \nu(a)^{1/q}(2-d(x,a)/v)_+^{\,2^i}.\]

Their \(L_q\) Lipschitz bound is \(C2^i/v\). Indeed the same power rule and normalization proof now costs the additional factor \(e^{H_i/(q2^i)}=e\). In the last class take all points as queries and use the same formula with counting measure on a maximal \(v\)-separated net. Each unnormalized norm is at least one. The union of two supports has size at most \(e^{CB}\) by packing and cardinality, so the same bound holds at \(i=J\).

Write \(a_i=\min\{1,4d(\cdot,X\setminus Y_i)/v\}\) with \(a_{-1}=0\) and \(a_i=1\) on a full class. The classes are nested. In the \(q\)-sum give the \(i\)th unit vector coefficient \(\min(a_i,1-a_{i-1})\), taking zero outside its class. Normalize again. The coefficient at the first index with \(a_i\ge1/2\) is at least \(1/2\). For \(d(x,y)\le v/8\) the sum stops at the first \(i\) with \(H_i\ge G_v(x)\) or at \(J\) if earlier. Indeed \(a_i=1\) at both points then. Each coefficient is \(4/v\)-Lipschitz. Summing geometrically gives Lipschitz cost at this pair at most

\[              C(1+\min\{B,G_v(x)\}/q)/v.\]

Use the same flat classes and cutoff as in (11), normalizing the last two summands together in the \(q\)-norm. Their combined norm before normalization is at least \(1/\sqrt2\). This makes the cost zero at a flat \(x\) and adds at most \(C/v\) otherwise. For \(G=G_v(x)\ge\log(3/2)\),

\[ (1+\min\{B,G\}/q)^q\le C^q G(1+B/q)^{q-1}.\]

Use (10) in the \(q\)-sum over scales with weights \(v\). The small scales still sum geometrically, and the separated supports at the scale of a pair give noncontraction up to an absolute rescaling. This proves the metric upper bound.

\textbf{One example for every target.} Choose the branching parameter \(b\asymp\min\{p,B\}\) and depth \(l\asymp L/b\) as in the joint lower bound. Use two points for bounded \(n\). Here \(q\) denotes the target exponent. A path has \(3b+2\) steps. In a replacement with child height \(a\), let \(Y\) be the image increment in a noncontracting map to \(L_q\), divided by \(a\), at a uniform step of a random path. Its mean is the parent increment divided by the parent height. We will couple two copies \(Y,Y'\) at the same step so that

\[  (\mathbb E\|Y-Y'\|_q^q)^{1/q}\gtrsim 1+b/q.\]

On the rising ramp take independent paths. At its top the expected separation is at least \(cab\) by the expander coordinates. The triangle inequality over the \(b\) increments pays the constant term since this ramp occupies a fixed fraction of the steps.

At a middle step take a common uniform starting index and two independent transitions of \(P\) from it. Their endpoints have joint law \(\pi P^2\) with \(\pi\) uniform. For a scalar function \(f\) on the layer, independent uniform indices \(i,j\) and \((u,v)\) drawn from this joint law satisfy

\[ \mathbb E|f(i)-f(j)|^q\le(Cq)^q\mathbb E|f(u)-f(v)|^q.\]

Indeed subtract a median and let \(g\) be either the positive or the negative part. Integrate the conductance inequality for \(P^2\) on the upper level sets of \(g^q\) to get \(\mathbb E g^q\lesssim\mathbb E|g(u)^q-g(v)^q|\). The spectral gap gives constant conductance by testing on indicators. Apply the power rule and Hölder, then combine the two parts. Integrating over coordinates on the ending layer, where independent images have mean separation at least \(cab\), proves the \(b/q\) term. Couple identically on unused steps.

The scalar inequality \(|(x+y)/2|^q+|(x-y)/2|^q\le (|x|^q+|y|^q)/2\) follows by comparing power means at two and \(q\). Integrate and use Jensen for the midpoint. Thus

\[ \mathbb E\|Y\|_q^q\ge\|\mathbb EY\|_q^q+2^{-q}\mathbb E\|Y-Y'\|_q^q .\]

Choosing a child at least as large as the average in each round forces normalized stretch at least \(c(1+b/q)l^{1/q}\). The final edge length in \(L_p\) is at most \((3l+1)^{1/p}\) times its height. Since \(b^{1/p}\lesssim1\) and \((b/(1+b/q))^{1/q}\le q^{1/q}\lesssim1\), this gives the second assertion. Taking \(p=\infty\) proves the first lower bound.\end{namedproof}

\subsection{How far can we lower the exponent?}\label{how-far-can-we-lower-the-exponent}

When the doubling constant is small we can improve the upper bound before applying any heat estimate. We first change the target exponent, keeping track of the cost of this change alone.

\begin{statementblock}{Theorem}{lowerpower}{Changing the target exponent on a doubling set}

Let \(X\subset L_p\) have \(n\ge2\) points and doubling constant at most \(\lambda\). Write \(L=\log(en)\), \(b=\log(e\lambda)\) and \(A=L^{1/p}\), with natural logarithms. For absolute \(C_0,C\) and real \(q\) satisfying

\[  C_0 b\big(1+(1-q/p)\log A\big)\le q\le p<\infty\]

the space \(X\) embeds into \(L_q\) with distortion at most \(C L^{1/q-1/p}\). Conversely, for all \(2\le q\le p<\infty\) a set with at most \(n\) points and bounded doubling constant requires distortion at least \(cL^{1/q-1/p}\). For fixed \(p,n\) one example works for every such \(q\). All constants are absolute.

\end{statementblock}

\begin{namedproof}{Theorem}{lowerpower}{Proof}

Take \(C_0\) large enough that \(q\ge2\). Equality of the exponents is immediate. Assume \(q<p\) for the upper bound.

The usual problem with adding maps for different scales is that each map can charge the same increment. We combine all scales that ask for comparable slopes of the same scalar coordinate. Only the largest relevant slope can then charge the increment up to a geometric sum. Another cost arises when a test ceases to be relevant. At scale \(r\) we pay for that change by letting its amplitude decay over distance at least \(Ar\).

\textbf{Two elementary maps.}

For \(h>0\) and a list of at most \(n\) real numbers, sort them and replace each consecutive gap at most \(h\) by zero. Keep the first number unchanged. This contracts the list, preserves order weakly and shortens each difference by at most \(nh\). Differences at most \(h\) vanish.

For \(R>0\) use the translated tent in \(L_q(\mathbb R)\)

\[ K(R,u)(s)=R^{-1/q}(R-|s-u|)_+,\quad K(0,u)=0.\]

Its norm is at most \(2R\). It is \(2\)-Lipschitz in each argument separately, by integrating the derivative along the segment between the two arguments. For the second argument the derivative is bounded by \(R^{-1/q}\) on an interval of length \(2R\), and the same holds for the first. For \(u\le v\) the interval \([u-R/2,u-R/4]\) gives

\[ \|K(R,u)-K(R,v)\|_q
 \ge 4^{-1/q}\min\{v-u,R/2\}.\]

Reflection about \(v\) fixes every \(K(S,v)\) and exchanges \(K(R,u)\) with \(K(R,2v-u)\). Thus, even for different radii,

\[ \|K(R,u)-K(S,v)\|_q\ge \tfrac18\min\{|u-v|,R\}.\]

\textbf{Giving each slope its largest useful scale.}

Write \(f_i(x)\) for the scalar coordinates of the original point in \(L_p\). Set \(\tau=\min\{1,p-q\}\) and \(U=A^2\tau^{-2/q}\). The adjustment by \(\tau\) is only needed to sum a series as \(q\) approaches \(p\). Partition the dyadic scales into bands of \(k=\lceil\tau^{-1}\log_2(100n)\rceil\) consecutive scales. In each band write \(r_0\) for its smallest member. Only use tests at scales \(r\) having a pair at distance in \([r,2r)\). Only finitely many bands have tests.

At each retained \(r\) take a maximal \(r/128\)-separated net. Use all ordered pairs \(v=(z,w)\) in that net with \(r/2\le d(z,w)\le3r\). For each center \(z\), contract the list \(d(x,z)\), \(x\in X\), by erasing gaps at most \(h=r_0/(100n)\) as above. Write \(\rho_z(x)\) for the result. For \(v\) at scale \(r\) put

\[ H_v(x)=\left(r-\frac{\rho_z(x)}{256U}\right)_+ .\]

This is \(1/(256U)\)-Lipschitz, constant on pairs at distance at most \(h\), and supported within \(257Ur\) of \(z\). At most \(N=(L/\tau)(CU)^{Cb}\) such tests are positive at a given point, by packing the net in this ball and packing its possible partners within distance \(3r\), then summing over the band.

At coordinate \(i\) let \(s_{v,i}=|f_i(z)-f_i(w)|/d(z,w)\). Group the tests by a positive dyadic coefficient \(m\) satisfying

\[             m\le s_{v,i}^{p/q-1}<2m,
             \quad R_{i,m}(x)=\max_{v\text{ in group }m} s_{v,i}H_v(x).\]

Omit zero slopes and use zero for an empty maximum. For this group, erase gaps at most \(m^{q/(p-q)}h\) from the list \(f_i(x)\), denoting the result by \(u_{i,m}(x)\). Our map for the band is the array in the \(q\)-sum over \(m,i\) of the spaces of tents

\[        m K(R_{i,m}(x),u_{i,m}(x)).\]

We integrate over \(i\). All choices are measurable since the lists and tests are finite. The full map uses the \(q\)-sum over bands.

\textbf{No pair is lost.}

For \(r\le d(x,y)<2r\) take net points \(z,w\) within \(r/128\) of \(x,y\), respectively. On the coordinates with \(s=s_{v,i}>0\) take the corresponding coefficient \(m\). Then \(R_{i,m}(x)\ge sr/2\). Retain coordinates with \(|f_i(x)-f_i(y)|\ge sd(z,w)/2\). On the lost coordinates the \(L_p\) norm of \(sd(z,w)\) is at most \(2(d(x,z)+d(y,w))\le r/32\). Thus the integral of \(s^p\) on the retained part is at least \(1/2\).

There the contracted values differ by at least \(s(d(z,w)/2-nh)\ge0.47sr\). By the reflection estimate the distance in this tent, including its coefficient, is at least \(c msr\ge c' s^{p/q}r\). Integration gives a constant multiple of \(d(x,y)\) as a lower bound.

\textbf{Counting the cost.}

For two fixed points put \(d=d(x,y)>0\). At each \(i\) let \(M_i\) be the largest \(s_{v,i}\) among tests with \(H_v(x)+H_v(y)>0\), taking zero if none exists. Then

\[ \int M_i^p\,di\le
 \sum_{v:\ H_v(x)+H_v(y)>0}\int |(f_i(z)-f_i(w))/d(z,w)|^p\,di
 \le 2N.\]

When a radius changes, use a maximizing test \(v\) at the larger endpoint. The change after multiplication by \(m\) is at most \(m s_{v,i}d/(256U)\le s_{v,i}^{p/q}d/(256U)\). At fixed \(i\) a test belongs to only one group. Thus the cost of changing radii in the band is at most \(CN^{1/q}d/U\) by summing over tests. For the cost of changing the second argument put \(g_i=|f_i(x)-f_i(y)|\). Only coefficients at most \(M_i^{p/q-1}\) matter. Summing \(m^q\) geometrically bounds the \(q\)th power by

\[ C^q \int M_i^{p-q}g_i^q\,di
 \le C^q (2N)^{1-q/p}d^q.\]

The last step is Hölder on the coordinates only, with no repetition of \(g_i\) across scales.

Put \(\alpha=1/q-1/p\). The two costs have the right order for different reasons. In the first, use \(Cb/q\le 1/2\) for the packing constant, so

\[ N^{1/q}/U\lesssim(L/\tau)^{1/q} U^{-1/2}=L^\alpha .\]

In the second, \(\alpha b\log A\) is bounded by hypothesis, and \(\alpha\log(1/\tau)\) is bounded since \(\alpha=(p-q)/(pq)\). Thus \(N^\alpha\lesssim L^\alpha\) by the same packing estimate.

For bands with largest scale \(r_*<d/U\), the norm bound on the tents gives \(C N^{1/q}r_*\) at each point by summing over maximizing tests as for the radii. Sum geometrically. Only a bounded number of bands have both \(r_*\ge d/U\) and \(h\le d\), since the band ratio \(2^k\) bounds both \(100n\) and \(U\) from above. Use the preceding two cost estimates in those bands.

Finally when \(d<h\) the radii agree. The second argument can change only if \(m<(g_i/h)^{p/q-1}\). Summing \(m^q\) up to that value gives at most \(C^q h^{q-p}\int g_i^p\,di
=C^q d^q(d/h)^{p-q}\) for the \(q\)th power of the cost. Again this is summable since \(2^{k(p-q)}\ge100n\). This proves the upper bound.\end{namedproof}

The target theorem with bounded branching gives the converse. The fixed-exponent lower bounds go back to Lafforgue and Naor, as discussed by \href{https://arxiv.org/pdf/2103.05080\#page=2}{Baudier et al., Thm. 2}.

\subsection{Consequence for Euclidean distortion}\label{consequence-for-euclidean-distortion}

\begin{statementblock}{Corollary}{doublingpower}{Euclidean distortion with a doubling bound}

For \(2\le p<\infty\) the worst Euclidean distortion at size \(n\) and doubling bound \(\lambda\) is at most

\[ C\sqrt{\min\{p,b(1+(\log L)/p)\}}\ L^{1/2-1/p},
 \quad L=\log(en),\quad b=\log(e\lambda).\]

\end{statementblock}

\begin{namedproof}{Corollary}{doublingpower}{Proof}

Take \(q=C_0 b\log(eA)\) with \(C_0\) large enough for the local coordinate maps. If \(q\le p\), apply the heat estimate to their image and multiply the distortions. Otherwise use the heat estimate directly on \(X\).\end{namedproof}

Relative to the layered examples in the range \(b\le p\le\log n\), the remaining factor is at most \(C\sqrt{\min\{p/b,1+(\log L)/p\}}\). The term \((\log L)/p\) comes entirely from overlap in the enlarged balls.

\section{Sharpness in the motion constant}\label{sec:17}

Write \(M_2(X)\) for the least constant in the second moment version of (1), replacing its left side by \((\mathbb E d(X_0,X_t)^2)^{1/2}\). For \(A\ge1\) and \(n\ge2\) the largest Euclidean distortion of at most \(n\) points satisfying (1\textquotesingle) with \(M=A\) is

\[              \asymp\min\{\log n,A\sqrt{\log n}\}.\]

The same order holds under (1) or the stronger condition \(M_2(X)\le A\). The upper bound follows from Theorem \ref{thm:distortion} and Bourgain\textquotesingle s embedding theorem.

For the lower bound take an \(n\)-vertex expander as above with graph distance \(d\). Give it the metric

\[                  \rho(x,y)=\min\{d(x,y), A\sqrt{d(x,y)}\}.\]

The transform is increasing, concave and vanishes at zero. Graph distances are integral, so \(d\le\rho^2\le A^2d\). Thus for every stationary walk mapped into the graph,

\[    \mathbb E\rho(X_0,X_t)^2\le A^2\mathbb E d(X_0,X_t)
       \le A^2t\,\mathbb E d(X_0,X_1)
       \le A^2t\,\mathbb E\rho(X_0,X_1)^2 .\]

Edges have length one. A positive fraction of pairs have graph distance at least \(c\log n\) by bounded degree. For any Hilbert map the mean squared distance on independent uniform vertices is bounded by an absolute multiple of the mean squared distance in a single lazy expander step, by the spectral gap in each coordinate. Apply this to a noncontracting map. Its Lipschitz constant has the claimed lower bound. Use a pair for bounded \(n\).

The same worst-case order holds for separation, under any of the three motion hypotheses. For the upper bound use (3) with all points as sites and \(H=\log(en)\), or the general metric bound followed by the common draw. For the lower bound use the same transformed graph. Choose \(\Delta\) a sufficiently small absolute multiple of \(\min(\log n,A\sqrt{\log n})\). Each part of diameter at most \(\Delta\) lies in a graph ball of radius at most \(c_0\log n\), with \(c_0\) small, so contains at most half the vertices. Expansion forces a constant fraction of edges to cross. Averaging over the partition proves the lower bound since edges have length one.

For separation the same formula holds with \(\lambda\) in place of \(n\) over \(\lambda\)-doubling spaces satisfying the motion condition, for \(\lambda\ge2\). Use the net argument of Theorem \ref{thm:separation}, applying (3) to finite query sets. For the lower bound take \(n=\lfloor\lambda\rfloor\).

\subsection{Can a threshold embedding supply the motion bound?}\label{can-a-threshold-embedding-supply-the-motion-bound}

A \(K\)-threshold embedding supplies, for every \(t>0\), a \(1\)-Lipschitz map sending every pair at distance at least \(t\) to distance at least \(t/K\). In the Hilbert case this implies \(M_2\lesssim K\) by Ding, Lee and Peres. The converse fails as badly as Theorem \ref{thm:distortion} permits, even with metric cotype two. The distinction matters here. Our local maps are allowed to pay for growth at the chosen scale.

\textbf{Threshold obstruction.} There is a compact metric space on which the Markov type two and metric cotype two inequalities hold with constant one. It contains arbitrarily large \(n\)-point subsets that require \(K\gtrsim\sqrt{\log n}\) for Hilbert targets. The same lower bound holds for any fixed super-reflexive Banach target with a constant depending on that target.

\href{https://arxiv.org/pdf/2510.18722v1\#page=16}{Eskenazis, Mendel and Naor, discussion before Corollary 4.12} already use square roots of metrics to answer \href{https://arxiv.org/pdf/1208.6088v5\#page=5}{Ding, Lee and Peres, Question 1.13} negatively. Their corollary treats even sharp metric cotype. We give the elementary argument for ordinary metric cotype, using side length \(m=2k\) in dimension \(k\), to see the quantitative loss on finite sets.

Indeed take the square root of any metric \(d\). Markov type follows from the triangle inequality as above. For \href{https://arxiv.org/pdf/math/0506201\#page=3}{Mendel and Naor\textquotesingle s Definition 1.1} in dimension \(k\) take \(m=2k\), let \(x\) be uniform on \((\mathbb Z/m\mathbb Z)^k\) and let \(\epsilon\) be independently uniform on \(\{-1,0,1\}^k\). For any map \(f\) write \(E=\mathbb E d(f(x),f(x+\epsilon))\). A step in direction \(e_j\) costs at most \(3E\) on average. Indeed go via \(x+\epsilon\) with \(\epsilon_j=1\). The two costs are the conditional averages for \(\epsilon_j=1\) and \(\epsilon_j=0\), by translation. Hence

\[ \sum_{j=1}^k\mathbb E d(f(x),f(x+(m/2)e_j))
       \le (3km/2) E\le m^2 E .\]

These are squared distances in the new metric.

Take the bounded-degree graphs of \href{https://arxiv.org/pdf/1207.4705\#page=4}{Mendel and Naor, Theorem 1.1}. In every fixed super-reflexive target the mean squared distance of a map on uniform pairs is controlled by its mean squared edge length. On each graph with square-root distance take \(t=c\sqrt{\log n}\) as above. A positive fraction of pairs must map at least \(t/K\) apart and edges have image length at most one. This proves the lower bound. To get one compact space, rescale the graph metrics to diameters \(2^{-j}\) in sequence, identify one vertex in each at a common point, and take the square root of the resulting path metric on the vertices. The pieces shrink to the common point. Rescaling leaves each threshold constant unchanged. For Hilbert targets Theorem \ref{thm:distortion} gives the matching upper bound on every finite subset.

\subsection{A consequence for doubling spaces}\label{a-consequence-for-doubling-spaces}

If \(X\) is finite and \(\lambda\)-doubling, then \(M_2(X)\lesssim \sqrt{\log(e\lambda)}\). Indeed put \(q=\max(2,\log\lambda)\). At each threshold \(t>0\) take a maximal \(t/8\)-separated net \(S\). Map \(x\) to \(((t/3-d(x,a))_+)_{a\in S}\) in \(\ell_q\). There are at most \(\lambda^4\) nonzero entries by packing, so the Lipschitz constant is at most \((2\lambda^4)^{1/q}\), an absolute constant. At distance at least \(t\) the supports are disjoint and each vector has norm at least \(t/3-t/8\). Pad with zeros to use the same space at every threshold. Apply the threshold embedding theorem of \href{https://arxiv.org/pdf/1208.6088\#page=3}{Ding, Lee and Peres, Theorem 1.7} since the quadratic smoothness constant of \(\ell_q\) is \(O(\sqrt q)\). Indeed differentiating \(\|x+sy\|_q^2\) twice gives an upper bound \(2(q-1)\|y\|_q^2\) by dropping the nonpositive term and applying Hölder. A line through zero is immediate. Average the Taylor bounds for opposite signs and take square roots.

Thus Theorem \ref{thm:distortion} recovers the measured descent bound \(O(\sqrt{\log(e\lambda)\log n})\), whose sharpness is discussed by \href{https://arxiv.org/pdf/0910.0277\#page=1}{Jaffe, Lee and Moharrami}. The transformed expanders give the matching order of \(M_2\) itself in the worst case. For \(\lambda\ge3\) take \(n=\lfloor\lambda\rfloor\) and \(A=\sqrt{\log n}\). The example is automatically \(\lambda\)-doubling, and Theorem \ref{thm:distortion} forces \(M_2\gtrsim\sqrt{\log n}\). For \(2\le\lambda<3\) take a pair.

\subsection{All moments from every starting point}\label{all-moments-from-every-starting-point}

\href{https://doi.org/10.1016/j.aim.2011.08.003}{Abraham, Bartal and Neiman} already obtained simultaneous bounds on all moments over uniform pairs in general finite metrics. The point here is the dependence on the motion constant, or on the exponent and doubling constant together.

For uniform weights, control from one endpoint already appears in \href{https://arxiv.org/pdf/1609.08801\#page=9}{Bartal, Filtser and Neiman, Remark 1}. Their reduction turns priority bounds into estimates for pairs far from one endpoint relative to the number of nearby points. The greedy selection in that reduction works with mass too. Among balls of mass at least \(u\), keep disjoint balls greedily in order of increasing radius. At most \(1/u\) are kept and every omitted center lies within twice its radius of a kept center. The extra freedom here is the choice of radius. Increasing it costs an additive term in distance, even if the metric has a large motion constant.

A worst pair can have tiny probability. How much can we save if we care about a moment of stretch instead? Take an \(n\)-point space \(X\) with a probability \(\nu\) and put

\[ \mathcal S_q(F)=
 \max_{x\in X} \sqrt[q]{\sum_{y\ne x}\nu(y)
   \left(\frac{\|F(x)-F(y)\|}{d(x,y)}\right)^q}.\]

The maximum is over starting points, even those of mass zero. For \(q=\infty\) take the limiting norm.

\begin{statementblock}{Theorem}{moments}{Stretch from every starting point}

If (1\textquotesingle) holds, a single noncontracting Hilbert map satisfies, for every \(1\le q\le\infty\),

\[ \mathcal S_q(F)\lesssim\min\{s,M\sqrt s\},
 \quad s=\min\{q,\log(en)\}.\]

This order is best possible even under \(M_2(X)\le M\). On subsets of \(L_p\) with doubling constant at most \(\lambda\) the corresponding worst order is

\[          \sqrt{s\min\{p,\log\lambda,s\}}
 \quad (p\ge\max\{2,\log s\},\quad \lambda\ge\lambda_0).\]

Here \(\lambda_0\) is absolute. In each assertion one map gives all the upper bounds simultaneously. Conversely, for fixed space parameters there is one \(n\)-point example forcing all the stated lower bounds on every noncontracting map, even for the \(L_q\) norm of stretch on two independent uniform points with diagonal stretch zero.

\end{statementblock}

\begin{namedproof}{Theorem}{moments}{Proof}

For the upper bound apply the ball inequality with the identity and mix \(\nu\) equally with the uniform law. The uniform half caps every stretch at \(O(\min\{\log(en),M\sqrt{\log(en)}\})\). For a fixed \(x\) and \(y\) drawn from \(\nu\), the negative log of the mixed mass at radius \(d(x,y)\) exceeds \(t\) with probability at most \(2e^{-t}\) by nesting of the balls. Thus its \(L_q\) norm is \(O(q)\) for \(1\le q<\infty\), by integration. Using the two bounds in the minimum separately gives \(O(q)\) and \(O(M\sqrt q)\) for the stretch, with the diagonal set to zero. For \(L_p\) take the better motion constant from Markov type and the doubling estimate above, using just the latter for \(p=\infty\).

\subsection{A single example for all moments}\label{a-single-example-for-all-moments}

One bad pair in a space with \(m\) points costs at least \(m^{-2/q}\) times its stretch in the \(L_q\) norm over two independent uniform points. At \(m\approx e^q\) this is a constant fraction. Using just one such space would force us to choose \(q\) in advance. We instead give each example enough mass to be visible at its own moment.

Chan, Dhamdhere, Gupta, Kleinberg and Slivkins used \href{https://doi.org/10.1137/060670511}{short lines of copies} to transfer a lower bound at one tolerance while preserving doubling. See also the partial embedding lower bounds of \href{https://doi.org/10.1016/j.aim.2011.08.003}{Abraham, Bartal and Neiman}. Here we combine all levels in one space while keeping the specified motion bound or the joint exponent and doubling bounds.

For large \(n\) take the powers of two \(4\le t\le\log n\). At each \(t\) use at most \(N_t=\lfloor e^{t/2}\rfloor\) points. For the motion bound take the transformed expander with \(A=M\). For the \(L_p\) bound use the joint example at size \(N_t\) and doubling budget \(\sqrt\lambda\), increasing \(\lambda_0\) if necessary. Use a pair at bounded sizes. Their Euclidean distortions are at least constant multiples of the asserted orders with \(s=t\), in the second case whenever \(p\ge\max\{2,\log t\}\). The level chosen for any particular moment will satisfy this condition.

Scale each space to diameter one. If it has \(m_t\) points, replace each point by a cluster of \(r_t=\lceil ne^{-t}/m_t\rceil\) distinct copies. These fit, since

\[    \sum_t m_t r_t\le n\sum_t e^{-t}+\sum_t N_t<n\]

for large \(n\). Put the remaining copies in any one cluster.

\textbf{Keeping the hypotheses.} Number the spaces by \(j\). Give every point of space \(j\) a real coordinate \(20j\). In another real coordinate separate the copies within each cluster by distinct offsets between zero and \(a_j/100\), where \(a_j\) is the smallest positive distance in space \(j\). Use one zero offset per cluster. A point projects to its original vertex in its own space and a fixed basepoint in every other space. Combine these projections and the two coordinates by the \(\ell_2\) sum in the motion case and the \(\ell_p\) sum in the other, using the maximum at infinity. The first metric has \(M_2\le M\) by adding the squared Markov type inequalities, and the second is an \(L_p\) metric.

For the latter, a ball of radius \(r<20\) meets only one space. If \(r<a_j\) it lies on one line in a single cluster. Otherwise project to that space and halve the radius twice. At most \((\sqrt\lambda)^2\) balls suffice, and their centers at offset zero cover the original ball within \(r/4+a_j/100\). For \(r\ge20\), split the first coordinate interval of length \(2r\) into eight intervals of length \(r/4\). In each occupied interval the diameter is at most \(r/4+3\le r/2\). All covers use centers from the constructed set.

\textbf{Why a map cannot hide its bad pairs.} Restrict any noncontracting map to one representative per cluster in one space. The representative distances lie between the original distances and \(1.01\) times those distances. Thus some pair has stretch at least the original distortion divided by \(1.01\). The pair could change with the choice of representatives. Choose them independently and uniformly from \(r_t\) copies per cluster. Every sample sees a bad ordered pair, while each ordered pair from different clusters appears with probability at most \(1/r_t^2\). Thus at least \(r_t^2\) ordered pairs have this much stretch. On the whole space the \(L_q\) norm is at least the stretch bound times

\[              (r_t/n)^{2/q}\ge e^{-3t/q}\]

for finite \(q\). Take the largest available \(t\le s\), so \(t\asymp s\) and this factor is bounded below. For \(q=\infty\) take the worst pair directly. For bounded \(s\) noncontraction alone suffices, using a line for bounded \(n\). This proves both lower bounds.\end{namedproof}

\subsection{What if we may discard pairs?}\label{what-if-we-may-discard-pairs}

\begin{statementblock}{Corollary}{deletions}{Sharp stretch after deletions}

Let \(n\ge2\) and \(0<\epsilon\le1/16\). Put \(s=\min\{\log(1/\epsilon),\log(en)\}\). Under the respective hypotheses of the moment theorem, write

\[ B(s)=\min\{s,M\sqrt s\}\quad\text{or}\quad
 B(s)=\sqrt{s\min\{p,\log\lambda,s\}}.\]

In the second case retain \(p\ge\max\{2,\log s\}\) and \(\lambda\ge\lambda_0\). A single noncontracting map works at all such tolerances. From every point at most \(\epsilon n\) partners have stretch greater than \(C B(s)\).

Conversely one example for each choice of space parameters forces stretch at least \(cB(s)\) on a surviving pair, even after deleting \(\epsilon n\) points and \(\epsilon n^2\) ordered pairs. The map need only be noncontracting on the surviving pairs and can be chosen after the deletions.

\end{statementblock}

\begin{namedproof}{Corollary}{deletions}{Proof}

Deleting a point removes at most \(2n\) ordered pairs. Thus allowing both kinds of deletions changes the pair budget by at most a constant factor.

Use the uniform measure in the upper bound. If \(s=\log(en)\), use the maximum. Otherwise apply Markov\textquotesingle s inequality to the \(s\)-th power with threshold \(e\) times its moment norm.

For the converse take \(s\ge16\) and the largest dyadic \(t\le s/4\). In the representative experiment a particular point has selection probability at most \(1/r_t\) and a particular ordered pair of distinct points at most \(1/r_t^2\). The probability of encountering any deletion is therefore at most

\[  \epsilon n/r_t+\epsilon n^2/r_t^2
       \le e^{-s+3t/2}+e^{-s+3t}<1.\]

Some whole representative set survives. On that set the original distortion bound applies, and \(t>s/8\) gives the claimed order. For \(s<16\) at least one off-diagonal pair survives, and noncontraction suffices.\end{namedproof}

\section{One threshold below two}\label{sec:18}

How far can one go with information at just one scale? Write \(K(X)\) for the Hilbert threshold constant. At each \(r>0\) we want a contraction taking pairs at distance at least \(r\) to distance at least \(r/K(X)\). Choosing the map after the threshold removes the loss near one.

\begin{statementblock}{Theorem}{threshold}{Threshold embeddings and Markov type}

Let \(1\le p\le2\) and \(\lambda\ge2\). Over all \(\lambda\)-doubling subsets \(X\) of \(L_p\),

\[ \sup_X K(X)\asymp\sup_X M_2(X)
       \asymp (\log(e\lambda))^{1/p-1/2}.\]

The same holds with at most \(\lambda\) points in place of the doubling bound. All constants are absolute.

\end{statementblock}

\begin{namedproof}{Theorem}{threshold}{Proof}

Here is a local version which also strengthens the recovery lemma. Normalize the site radius to one. Take finite sets of queries and positively weighted sites in \(L_p\). Write \(m\) for site mass, \(R=10^4\) and \(H\ge1\). Suppose only that \(0<m(x,1)\) and \(m(x,4R)\le e^H m(x,1)\) at each query \(x\). Then there are two Hilbert maps on the queries.

\begin{itemize}
\tightlist
\item
  A contraction separates every pair at distance at least \(4R\) by at least \(cH^{1/2-1/p}\).
\item
  Nonnegative unit vectors indexed by the sites, supported within \(R\) of each query, have Lipschitz constant at most \(CH^{1/p}\). Squaring their entries gives local laws with Lipschitz square roots.
\end{itemize}

The second map specifies a nearby label. The first only detects a long displacement and saves a factor \(\sqrt H\). The endpoint \(p=2\) follows from the identity and the weighted form of (7) used to prove Theorem \ref{thm:distortion}. A single query is immediate. For at least two queries we give one proof for the remaining exponents.

\textbf{A walk stopped by its own label.} Give the queries any positive probability weights \(s\) and symmetric conductances \(B\). Write \(L\) for the supply Laplacian with these masses. Write \(\nu\) for the site weights. Start with \(q^0_{xa}=\nu(a)/m(x,1)\) inside the unit ball about \(x\), zero elsewhere.

For each label \(a\) solve \((I+L)q_a=q^0_a\) inside its \(R\)-ball with zero values outside. This is the resolvent of the walk killed on leaving the ball. Equivalently, look at the walk at an independent exponential time of mean one and discard paths that have already left. This prevents distant regions from consuming the local information budget.

The restricted system is positive definite in \(\ell_2(s)\). The minimum principle gives \(q\ge0\). On all queries write

\[                 (I+L)q=q^0-b .\]

The lost inflow \(b\) is nonnegative and supported outside each label\textquotesingle s ball. The maximum principle applied to the row sum of \(q\) bounds it by one. Summing with weights \(s\) gives \(\sum_{x,a}s_x b_{xa}\le1\).

Put \(r_a=\nu(a)/(64m(a,2R))\). Test against \(\Phi'_a(q_a)\) from (4). The lost inflow disappears since \(\Phi'_a(0)=0\). By convexity,

\[ 4 E_B(\sqrt{q+r})\le
 \sum_{x,a}s_x(\Phi_a(q^0_{xa})-\Phi_a(q_{xa}))\lesssim H .\]

Indeed use \((u-v)(\log u-\log v)\ge4(\sqrt u-\sqrt v)^2\) after adding \(r_a\). The initial bound follows from \(q^0_{xa}/r_a\le64 e^H\). For each edge \(e\) set

\[ W_e=\sum_a|\partial_e q_a|,\qquad
                 \sum_e B_e W_e^2\lesssim H .\]

Use the difference of squares and Cauchy-Schwarz. Only sites within \(R\) of an endpoint matter. In either ball the reference masses sum to at most \(1/64\), since each \(2R\)-ball about one of its sites contains all the others.

\textbf{A coordinate test.} Realize \(d(x,y)^p\) as squared Hilbert distance between vectors \(G(x),G(y)\) whose scalar coordinate differences are bounded by one. We need a more precise property. If \(h=|G(x)-G(y)|\) coordinatewise, then

\[ \int\min\{h^2,Wh\}\lesssim W^{2-p}d(x,y)^p\qquad(W\ge0).\]

For \(p=1\) use indicators of scalar half-lines integrated over the threshold and over the coordinates of \(L_1\). For \(1<p<2\) replace each real coordinate \(u\) by ramps \(\min\{1,\max\{0,(u-a)/b\}\}\) of all widths \(b>0\). Anchor all features by subtracting their values at one fixed point. For \(z=|u(x)-u(y)|\) the ramp difference in absolute value satisfies \(\int h\,da=z\) and

\[ \int h^2\,da=
 \begin{cases}
  z-b/3 & b\le z,\\
  z^2/b-z^3/(3b^2) & b>z .
 \end{cases}\]

Indeed \(bh\) is the overlap length of a sliding interval with the interval between the two values. Its graph has two linear sides and a plateau. The last integral lies between \(2/3\) and one times \(\min(z,z^2/b)\). Now

\[ (p-1)(2-p)\int_0^\infty
       \min\{z^2/b,Wz\}\, b^{p-2}\,db=W^{2-p}z^p .\]

Split at \(b=z/W\) for positive \(z,W\). At \(W=1\) the integrated square is exactly a fixed multiple of \(z^p\) by scaling, with multiplier in \([2/3,1]\). Divide the integration measure by that multiplier. Integrating over the original coordinates proves both assertions with absolute constants.

\textbf{One array for two maps.} Take unit vectors \(F(z)\) with inner product \(e^{-\gamma\|z-z'\|^2}\), \(\gamma=10^{-3}\). The exponential series after removing diagonal factors gives positive definiteness. Write \(F_x=F(G(x))\) and put

\[ v_x=\sum_a q_{xa} F_a,\quad A=1-\langle F,v\rangle_s .\]

The number \(A\) measures both mass lost and failure to approximate the feature vector at the query. Multiply the resolvent equation by \(F_a\) and sum over labels. Testing against \(v\) gives

\[ E_B(v)\le\|v\|_s-\|v\|_s^2\le1-\|v\|_s\le A,\]

since all Gaussian inner products are nonnegative and the initial averages have norm at most one. Testing instead against \(F\) gives

\[ A\le\gamma+e^{-\gamma R^p}
       +\sum_e B_e\langle\partial_e F,\partial_e v\rangle .\]

The first term uses the initial radius one. The second uses the support of the lost inflow. On edge \(xy\) change the coordinates of \(G(x)\) to those of \(G(y)\) in two steps. First change those with \(h\le W_e\). The squared change of \(F\) is at most \(2\gamma\int_{h\le W_e}h^2\) by the kernel formula. For the remaining coordinates test against each \(F_a\) separately. The change of the inner product is at most \(2\gamma\int_{h>W_e}h\) in absolute value, since both coordinate values are within one of the label\textquotesingle s value and \(u\mapsto e^{-\gamma u}\) is \(\gamma\)-Lipschitz for \(u\ge0\).

Use Cauchy-Schwarz on the first step and sum absolute coefficients on the second. With \(h\) taken on each edge,

\[ \begin{aligned}
 J&=\sum_e B_e\int\min\{h^2,W_e h\}\\
  &\lesssim \sum_e B_e W_e^{2-p}d_e^p
   \lesssim H^{1-p/2}\left(\sum_e B_e d_e^2\right)^{p/2},\\
 A&\le\gamma+e^{-\gamma R^p}+\sqrt{2\gamma JA}+2\gamma J .
 \end{aligned}\]

Require \(\sum B_e d_e^2=c H^{1-2/p}\) with \(c\) sufficiently small that \(J\le1\). Absorbing \(A/2\) gives \(A<0.009\). As in (8) the payoff

\[        A+E_B(v)+\frac{\eta}{H}E_B(\sqrt{q+r})\]

is convex in the supported arrays \(q\) with row sums at most one and affine in the tests \(s,B\). It is below \(0.03\) for small absolute \(\eta>0\). Compactness includes zero vertex weights as before. Minimax gives a single nonnegative array meeting this bound for every test. Concentrating the tests gives \(\langle F_x,v_x\rangle\ge0.97\) at every query and

\[       \operatorname{Lip}(v)\lesssim H^{1/p-1/2},
       \qquad\operatorname{Lip}(\sqrt{q+r})\lesssim H^{1/p}.\]

At distance at least \(4R\) the two mixtures have inner product at most \(e^{-\gamma(2R)^p}\) by their supports. Rescaling \(v\) thus proves the threshold assertion. Subtract \(\sqrt r\) from \(\sqrt{q_x+r}\). The difference is supported on the allowed labels and has squared norm at least \(0.97/2-1/64\) since \((\sqrt{u+r}-\sqrt r)^2\ge u/2-r\). Normalizing proves the second assertion.

\textbf{One map at every local density.} Still at this scale, assume only \(m(x,1/2)>0\) and put \(\theta=1/p-1/2>0\). The map \(v\) can retain constant separation beyond \(4R\) and have the pairwise bound

\[ \|v_x-v_y\|\lesssim d(x,y)\min\{K_x,K_y\},\qquad
 K_x=\left(1+\log\frac{m(x,4R+1)}{m(x,1/2)}\right)^\theta .\]

Indeed let \(Y_i\) consist of queries satisfying \((1+\log(m(x,4R)/m(x,1)))^\theta\le2^i\) for \(i\ge0\). On \(Y_i\) obtain a mixture \(v^i\) of Lipschitz cost at most \(C2^i\) as above. All mixtures approximate the same \(F_x\). Set \(l_{-1}=0\) and \(l_i(x)=\min(1,4d(x,Y\setminus Y_i))\), taking one for an empty complement in the query set \(Y\). Use \(\sum_i(l_i-l_{i-1})v^i\), omitting terms of zero weight. It has the same support and correlation guarantees. For \(d(x,y)\le1/4\) both cutoffs are one as soon as \(2^i\ge K_x\), by ball inclusion throughout the half-ball about \(x\). Each term costs \(O(2^i d(x,y))\) by the product rule, also if one coefficient vanishes. A geometric sum and symmetry give the bound. For larger distances use the unit norm bound. Grouping by the cost itself keeps the constant absolute as \(p\) tends to two.

Finally take any finite subset of a \(\lambda\)-doubling space in \(L_p\). At a given threshold rescale distances to make the threshold \(4R\). A maximal one-separated net in the subset supplies the sites with \(H\lesssim\log(e\lambda)\) by packing in the ambient doubling space. For infinite sets use compactness of anchored positive semidefinite kernels as in Theorem \ref{thm:distortion}. Apply \href{https://arxiv.org/pdf/1208.6088v5\#page=2}{Ding, Lee and Peres, Theorem 1.3} to get the Markov type bound. Conversely the finite examples in Theorem \ref{thm:separation} force the corresponding Markov constant by (3), since the separation cost is at most \(CM_2\sqrt{\log(e\lambda)}\) for at most \(\lambda\) points. Those examples also force the threshold constant by the same criterion. The two local costs are sharp as well. Take all points as sites, with equal weights, and vary the scale. The first map would otherwise improve the threshold constant. The second would improve separation by the common sampler with the radius set to \(\Delta/(2R)\). This proves both sharp orders.\end{namedproof}

At \(p=1\) the threshold upper bound also follows from \href{https://arxiv.org/pdf/2410.21931v3\#page=4}{the random zero set theorem of Chang, Naor and Ren}. At half the threshold give the full finite set a measure consisting of counting measure on a maximal net at half the theorem\textquotesingle s inner radius plus total mass one spread over all queries. Packing bounds the local growth ratios by \(\lambda^{O(1)}\). Distance to the random set is a contraction into the space of square-integrable random variables.

The local argument here tracks the exponent uniformly. Combining the maps at all thresholds without a loss near one remains a different problem.

\subsection{The same law at every time}\label{the-same-law-at-every-time}

We can recover the cost of a partition from a walk, including when the time horizon is prescribed. For an integer \(t\ge1\) let \(M_2(X,t)\) impose the second moment inequality only at time \(t\). Write \(M_1(X,t)\) for the corresponding constant in (1), still with a quadratic step budget, and \(M_0(X,t)\) for the constant in (1\textquotesingle) with \(h=t\). Take all constants at least one.

\begin{statementblock}{Corollary}{motiontime}{Sharp motion at every time}

Put \(s=\min\{t,\log(e\lambda)\}\). For \(1\le p\le\infty\) and \(\lambda\ge2\) the three worst constants over \(\lambda\)-doubling subsets of \(L_p\) satisfy

\[  \sup_X M_i(X,t)\asymp F_p(s)/\sqrt s,\quad i=0,1,2.\]

The same holds for subsets with at most \(\lambda\) points. For each \(p,\lambda\) one finite set witnesses all the lower bounds at once, allowing the transition probabilities to depend on time.

\end{statementblock}

\begin{namedproof}{Corollary}{motiontime}{Proof}

The long-time upper bounds below two follow from the threshold theorem. Above two use the smaller of the \(L_p\) and doubling bounds for Markov type two. The triangle inequality also gives \(\sqrt t\), enough above two.

For \(1\le p\le2\) we need \(t^{1/p-1/2}\). Write \(X_j\) for the position and \(b_j\) for the conditional mean jump from the state at time \(j\). The sum \(M\) of the forward jumps centered by these means is a martingale sum. Form \(M'\) in reverse time. By reversibility,

\[             2(X_t-X_0)=M-M'+b_0-b_t .\]

The two means cost at most twice the root mean squared step by Jensen. The linear map sending adapted increments to the sum after conditional centering has norm at most \(2\sqrt t\) for values in \(L_1\) and one for values in \(L_2\), by the triangle inequality and orthogonality respectively. Here we take the root sum of expected squared norms on the input and the root mean squared norm on the output. Interpolation gives \((2\sqrt t)^{2/p-1}\) for \(L_p\). Indeed the outer spaces in both norms are weighted Euclidean sums over finite atoms of the respective filtrations. In the three-lines argument for each nonzero input vector \(u\) of norm \(b\) use \(b\,\operatorname{sgn}(u)|u/b|^{p(1-z/2)}\) on \(0\le\Re z\le1\). For a dual vector use the conjugate exponent \(p'\) and power \(p'z/2\) instead. Set zeros to zero, use the bilinear pairing and evaluate at \(z=2/p'\). Simple functions suffice by approximation. This gives the desired estimate for \(M\) and \(M'\) before dividing by the step budget. Jensen and Markov\textquotesingle s inequality give the other two upper bounds, using monotonicity of \(F_p(s)/\sqrt s\) at earlier times.

Use the same two realizations of the \(k\)-cube as in the separation proof, \(k=\lfloor\log_2\lambda\rfloor\). Start uniformly. With probability \(\alpha=\min(1,k/t)/2\) flip a uniform bit, otherwise stay put. At time \(j\) between \(t/4\) and \(t\) the mean Hamming displacement is

\[       \frac k2\left(1-(1-2\alpha/k)^j\right)
           \asymp \min(t,k).\]

Its variance is at most its mean. For \(k\ge2\) distinct bit indicators have nonpositive covariance since \(0\le1-4\alpha/k\le(1-2\alpha/k)^2\). Thus for sufficiently large \(\min(t,k)\) the distance is at least \(c F_p(s)\) with probability at least \(9/10\) by the sign estimate. This holds at \(j=t\) and with probability greater than one half at a uniform time in \(\{0,\ldots,t-1\}\). Since \(t\) times the mean squared jump is \(t\alpha\asymp s\), all three lower bounds follow. For bounded \(s\) use the normalization by one.\end{namedproof}

\section{Moving one atom}\label{sec:19}

Keep a finite set \(C\) of points in \(\mathbb R^3\) fixed and move one extra point \(u\) along a line. Give each point of \(C\cup\{u\}\) equal mass, taking \(u\notin C\). How complicated can the distances between these clouds be? In quadratic transport, a match can move several points in succession. For instance, match \(\{0,1\}\) to \(\{1,2\}\). Leaving \(1\) fixed costs \(2\) in mean squared distance. Moving both points one step costs only \(1\).

\begin{statementblock}{Corollary}{transport}{Quadratic transport}

In the space \(\mathcal P_2(\mathbb R^3)\) of probability measures with finite second moment, equipped with quadratic Wasserstein distance, the largest Euclidean distortion and the largest separation modulus of at most \(n\) points are both of order \(\sqrt{\log n}\) for \(n\ge2\). For separation the same holds with doubling constant at most \(n\) in place of cardinality. The moment and deletion bounds above are sharp here with \(M=1\). All these lower bounds hold for clouds of the indicated form, with \(C\) and the line fixed within each example.

\end{statementblock}

\begin{namedproof}{Corollary}{transport}{Proof}

The squared Wasserstein distance is the infimum of the mean squared distance over couplings. By \href{https://arxiv.org/pdf/1610.04886v4\#page=2}{Zolotov, first theorem, part (3)} the Markov type two constant is at most that of \(\mathbb R^3\), which is one. This gives all the upper bounds. They also hold up to absolute factors in every Alexandrov space of nonnegative curvature by \href{https://arxiv.org/pdf/1509.08677v1\#page=19}{Andoni, Naor and Neiman, Corollary 26}.

For any finite metric \(d\), the same authors realize \(\sqrt d\) up to a common scale and distortion at most two by exactly these clouds. See \href{https://arxiv.org/pdf/1509.08677v1\#page=10}{Andoni, Naor and Neiman, (20)--(22) and Lemma 15}. At \(M=1\) the transformed expander already has distance \(\sqrt{d_G}\) for graph distance \(d_G\). This proves both lower bounds, since a partition pulls back with at most the distortion factor in its cost and \(n\) points are automatically \(n\)-doubling.

To keep all moments and deletion tolerances at once, use the replicated example with \(M=1\). In both real coordinates replace \(|u-v|\) by \(\sqrt{|u-v|}\) and keep the offsets in \([0,(a_j/100)^2]\). Distances between representatives from different clusters of one level still agree with the original distances to within a factor \(1.01\). Now the squared distance on the entire example is a metric. It is a sum of scaled graph distances pulled back by the projections and two absolute differences, which together distinguish all points. Realize its square root by one family of clouds. After scaling, all distances increase by factors between one and two. On any surviving pairs a noncontracting map of the clouds therefore pulls back to a noncontracting map with at most twice the stretch on each pair.\end{namedproof}

\subsection{How many fixed atoms are necessary?}\label{how-many-fixed-atoms-are-necessary}

Each fixed point can serve as a stop along a transport path. We now charge for these stops. The two-point example above already shows why counting just the moving points would miss the change in distance.

Fix a nonempty set \(C\subset\mathbb R^3\) of at most \(m\) points. For each allowed position \(u\notin C\) let \(\mu_u\) be uniform on \(C\cup\{u\}\). Measure distances by \(W_p\), the minimum root mean \(p\)th power of displacement over couplings. Write \(H=\log(e\min\{m,n\})\).

\begin{statementblock}{Theorem}{anchors}{One moving atom}

For integers \(m\ge1\), \(n\ge2\) and \(2\le p<\infty\), the worst Euclidean distortion and the worst separation modulus over these families of at most \(n\) measures are both \(\asymp H^{1/p}\), with absolute constants. For separation one may replace the size bound by doubling constant at most \(n\), allowing infinite families. The lower bounds already hold with all moving positions on one line. The fixed set may depend on the parameters but is common to all measures in one family.

\end{statementblock}

\begin{namedproof}{Theorem}{anchors}{Proof}

\textbf{A path through the fixed points.}

Rescale distances to \(\rho(u,v)=(|C|+1)^{1/p} W_p(\mu_u,\mu_v)\). An optimal coupling can be a matching by the doubly stochastic matrix theorem. It consists of a path from \(u\) to \(v\) through points of \(C\), possibly direct, and cycles that can be discarded. Conversely any simple such path extends to a matching by fixing the unused points. Thus \(\rho^p\) is the minimum path cost with step cost \(\|x-y\|^p\). Let \(D\) be the shortest path metric with these costs on \(C\) alone.

Put \(r_u=d(u,C)\), \(R=\max\{r_u,r_v\}\) and \(s=\|u-v\|\). An indirect route costs at least \(R\) after taking the root. Hence

\[ |r_u-r_v|\le\min\{s,R\}\le\rho(u,v)\le s.\]

For any anchors \(a,b\in C\),

\[ \big|D(a,b)^{1/p}-\rho(u,v)\big|\le\|u-a\|+\|v-b\|.\]

Indeed prepend and append steps to a path in \(C\) for one direction. For the other replace the two endpoints of a minimizing path by \(a,b\) and apply Minkowski.

Choose one nearest anchor for each position and collect these in \(A\subset C\). To avoid jumps, assign \(u\) the law of the nearest point of \(A\) to a uniform point of \(B(u,r_u)\), breaking ties by a fixed order. Every output lies within \(3r_u\) of \(u\). Use the common proposal sampler, with disagreement at most twice total variation. Thus the assignments \(a(u)\) satisfy

\[ \Pr[a(u)\ne a(v)]\lesssim \min\{1,\rho(u,v)/R\}.\]

Indeed if \(\rho<R/2\) the direct step wins. The two balls then lie in a ball of radius \(R+s\) about the larger ball\textquotesingle s center and contain the concentric ball of radius \(R-2s\). Comparing volumes bounds total variation by \(O(s/R)\).

\textbf{Distortion.}

Here \(|A|\le\min\{m,n\}\). By \href{https://doi.org/10.1007/BF02776078}{Bourgain\textquotesingle s embedding theorem} on \((A,D)\) followed by raising Hilbert distances to the power \(1/p\), there is a noncontracting map \(f\) for \(D^{1/p}\) with Lipschitz constant \(L\lesssim H^{1/p}\), taking \(L\ge1\). For the power step use unit vectors \(\phi_t(x)\) with inner product \(\exp(-\|x-y\|^2/t^2)\), obtained from the cosine and sine of a Gaussian linear functional of variance \(2/t^2\) on unit vectors. Integrating their squared differences against \(t^{2/p}\,dt/t\) gives a finite positive multiple of \(\|x-y\|^{2/p}\) by substitution. Rescale to equality.

Put \(F(u)=\mathbb E f(a(u))\). The anchor and disagreement bounds give \(\|F(u)-F(v)\|\lesssim L(\rho+6R)\min(1,\rho/R)\lesssim L\rho\). For fixed nearest anchors the errors of averaging are at most \(4Lr_u\) and \(4Lr_v\). Thus \(\|F(u)-F(v)\|\ge\rho-10LR\).

Recover short distances with a second map. Take a piecewise linear cutoff \(\eta\) equal to one on \([1,2]\), zero outside \([1/2,4]\) and linear on the intervening intervals. Put

\[ G(u)=\bigoplus_{t\in2^{\mathbb Z}} t\,\eta(r_u/t)\phi_t(u).\]

Each component is uniformly Lipschitz in the ground distance and only a bounded number per point are active, so differences are \(O(\min\{s,R\})\). For \(t\le R<2t\) project perpendicular to the unit vector of the smaller-radius endpoint in that component. The difference has norm at least \(t\sqrt{1-e^{-2s^2/t^2}}\gtrsim\min\{s,R\}\). Use \(F\) when \(\rho\ge20LR\) and \(LG\) otherwise. Their direct sum gives the required bound after an absolute rescaling.

\textbf{Separation, including infinite doubling families.}

Take \(\tau=\Delta/10^4\). Split at a uniform threshold in \([\tau,2\tau]\) for \(r_u\), at cut cost \(O(\rho/\Delta)\). On the high side cut each coordinate once uniformly in every interval \([jh,(j+1)h)\), \(h=\Delta/4\), independently. Cell diameter is at most \(2h\sqrt3\). The cut probability is \(O(\min(1,s/\Delta))\), sufficient since high points have \(\rho\ge\min(s,\tau)\).

On the low side use the common assignments and independently partition the eligible anchors in \(D\) at diameter \(\sigma=(\Delta/2)^p\). Use the subset of \(A\) within \(3r_u\) of at least one position with \(r_u\le2\tau\). The anchor comparison gives diameter at most \(\Delta/2+12\tau\) after pullback.

The anchor partition can have separation coefficient \(O(H)\). Take a maximal \(\sigma/8\)-separated net in \(D\). For the finite size bound the net has at most \(\min\{m,n\}\) points. For the doubling bound, associate to each net point a witnessing low position as above. Within a \(D\)-ball of radius \(\sigma/4\) the witnesses have \(\rho\)-diameter at most \(\Delta/2+12\tau\) and mutual distances at least \(\Delta/16-12\tau\). Iterating doubling six times bounds the count by \(n^6\). Thus the local metric estimate at radius \(\sigma/8\) gives laws supported within \(\sigma/4\) with total variation at most \(O(HD(a,b)/\sigma)\). Use a common draw as above.

Two possible assignments satisfy \(D(a,b)^{1/p}\le\rho+6R\). Consequently the probability of a low-side cut is at most

\[ C_1\min(1,\rho/R)
 \min\left\{1,C_2H\left(\frac{2(\rho+6R)}{\Delta}\right)^p\right\}
 \lesssim H^{1/p}\rho/\Delta,\]

using \(\min(1,x^p)\le x\) for \(x\ge0\).

For simultaneous assignment even on an incomplete family, stop the common draws once every anchor has appeared with a mark below \(1/(2|A|)\). This almost surely covers every position since some probability is at least \(1/|A|\). For measurability, fix a test set and a candidate first accepted draw, conditioning on anchor identities and their independent partition. Existence of a low position in the test set accepting first there is monotone in each of the finitely many marks and the threshold. The analogous event for a high cell is monotone in its six bounding cuts and the threshold. After reflecting coordinates, the boundary of such an increasing event meets each line parallel to the positive diagonal at most once inside the box. Thus these events are measurable on the completed probability space. Take countable unions over draws or cells and skip empty parts in a fixed enumeration.

\textbf{The number of atoms in the lower example.}

For a bounded-degree expander on \(k\) vertices take graph distance \(d\). Its diameter is \(O(\log k)\) by expansion. For \(d^{1/p}\) the spectral argument gives distortion \(\gtrsim(\log k)^{1/p}\) because edges have length one and a constant fraction of pairs have graph distance \(\gtrsim\log k\). At diameter \(c(\log k)^{1/p}\) each part lies in a graph ball of radius \(c^p\log k\) and has at most half the vertices for small absolute \(c\). Expansion forces a constant fraction of cut edges, giving the same separation lower bound.

\href{https://arxiv.org/pdf/1509.08677v1\#page=9}{Andoni, Naor and Neiman, (12)--(22)} use a common set and one moving point on a line. Their \href{https://arxiv.org/pdf/1509.08677v1\#page=11}{Lemma 15, (23)} gives distortion at most \(3/2\) for \(d^{1/p}\) by taking an integer strictly larger than

\[ \left(\frac{10\,\operatorname{diam}(d)\,k^{2p}}p\right)^{1/(p-1)}\]

as mesh parameter. The next integer is \(O(k^4\log k)\) uniformly for \(p\ge2\). There are at most five lists per unordered pair, each of length one plus the mesh parameter. Thus \(O(k^6\log k)\) fixed atoms suffice. Both lower bounds transfer within the distortion factor by composition or pullback. Take \(k=\lfloor c'\min(n,m^{1/7})\rfloor\) for sufficiently small absolute \(c'\). Then \(\log k\asymp H\) when \(H\) is sufficiently large, and \(k\) points are \(n\)-doubling. For bounded \(H\) use two distinct positions and one fixed atom. A pair has distortion and separation modulus one.\end{namedproof}

\section{Products, quotients and repeated transport}\label{sec:20}

Fix \(2\le p<\infty\). Start with subsets of noncommutative \(L_p\) spaces, for example matrices with the \(\ell_p\) norm of their singular values. Allow any finite sequence of the following operations, taking subsets at will.

\begin{itemize}
\tightlist
\item
  Form a finite weighted \(\ell_p\) product with positive weights.
\item
  Replace each point by a finite probability distribution in the preceding space. More precisely, take a family of such distributions as the new points. Require that every two admit a coupling supported on pairs at the minimum distance between their supports. Use that minimum as their distance.
\item
  Take limits of finite distance matrices, identifying points at distance zero. A space qualifies if all its finite subsets arise in this way.
\end{itemize}

These operations include quotients by finite isometry groups. Use uniform distributions on orbits and translate a closest pair by the same random group element. They also include \(p\)-Wasserstein space for Radon measures with finite \(p\)th moment, as we detail below.

\begin{statementblock}{Theorem}{closure}{Products and quotients}

Over the whole class of resulting spaces, the worst separation modulus and Euclidean distortion on at most \(n\ge2\) points both have order \(\min\{\log n,\sqrt{p\log n}\}\), with upper bounds uniform in the number and order of the operations. The lower bounds already hold for one quotient of a Schatten class by conjugations by commuting permutation matrices of order at most two.

\end{statementblock}

\textbf{Lift one edge at a time.} The distributions give disjoint fibers since a coupling at distance zero forces equality. The triangle inequality follows by gluing couplings at the common marginal. For a reversible chain of the new points with stationary weights \(\pi_i\) and transitions \(P_{ij}\), replace each stationary flow \(\pi_iP_{ij}\) by that multiple of a minimum-distance coupling of fibers \(i,j\). Take the transpose for the reverse flow and the diagonal on loops. The resulting symmetric flow has marginal \(\pi_i\) times the fiber law. After removing zero weights, normalize each row. From every atom of fiber \(i\) the probability of entering fiber \(j\) is \(P_{ij}\). Thus the projected walk has exactly the original law. One-step distances agree and all later distances dominate the projected ones. Laziness is preserved.

This proves inheritance of (1\textquotesingle) with exactly the same constant. It also proves inheritance of Markov type two, by pulling a chain back along its map to the fibers and retaining its original state as an extra index if the map repeats a point. For finite group actions this is the argument behind \href{https://arxiv.org/pdf/1610.04886v4\#page=2}{Zolotov\textquotesingle s quotient bound}.

\textbf{Why products cost nothing here.} Keep a stronger invariant. For every finite configuration, distributions in a single noncommutative \(L_p\) satisfy both distance requirements up to arbitrarily small relative error. Every cross distance is at least \((1-\epsilon)\) times the prescribed distance and a coupling uses only distances at most \((1+\epsilon)\) times it. At the start use point masses. For products take independent couplings and use the weighted direct sum of the underlying \(L_p\) spaces, again a noncommutative \(L_p\) by the direct sum of algebras. For two successive distribution steps mix the inner laws according to the outer one. No distance between underlying atoms can be less than the outer minimum. Sampling the outer coupling and then the chosen inner coupling attains that minimum.

There is a subtlety about limits. An approximation could destroy a tie between closest pairs. This is why the invariant allows a different error on each side of the desired distance. The same product and mixing arguments apply verbatim to these inequalities. For limits pick one representative of each distinct point and use sufficiently small relative errors on this finite list. This proves the invariant through arbitrary interleavings of the operations. In the lifted walk the Markov type constant then loses a factor at most \((1+\epsilon)/(1-\epsilon)\), which tends to one.

By \href{https://arxiv.org/pdf/1405.0431\#page=2}{Ricard and Xu, Thm. 2}, the ambient norm satisfies

\[ \tfrac12(\|x+y\|^2+\|x-y\|^2)
        \le \|x\|^2+(p-1)\|y\|^2 .\]

Thus the quadratic smoothness constant is \(O(\sqrt p)\). Apply \href{https://arxiv.org/pdf/1208.6088\#page=3}{Ding, Lee and Peres, Theorem 1.7} with the identity at every threshold to obtain Markov type two with constant \(O(\sqrt p)\). The motion bounds and the general logarithmic estimates give the upper bounds. We give both matching examples with a single construction.

\subsection{Changing the transport exponent}\label{changing-the-transport-exponent}

For \(2\le p<\infty\) let \(\mathcal P_p(L_p)\) use the \(p\)th root of the least expected \(p\)th power of distance over couplings of measures with finite \(p\)th moment. Here we can determine the sharp distortion even at fixed \(p\).

\begin{statementblock}{Theorem}{parity}{Transport over Lebesgue spaces}

On at most \(n\ge2\) points of \(\mathcal P_p(L_p)\), both worst Euclidean distortion and worst separation modulus have order \(\min\{\log n,\sqrt{p\log n}\}\) with absolute constants. For separation the same holds with a doubling bound \(n\).

\end{statementblock}

\begin{namedproof}{Theorem}{parity}{Proof}

In fact \(M_2(\mathcal P_p(L_p))=M_2(L_p)\). The lower bound follows from point masses. For the upper bound approximate a finite family of measures by uniform clouds of common size \(k\). Truncate to a ball, approximate by finite supports there using separability, then round the weights to multiples of \(1/k\). The distance between two clouds is the minimum over permutations of the normalized \(\ell_p\) distance of their lists, since a doubly stochastic matrix is a convex combination of permutation matrices. The space of lists lies isometrically in \(L_p\) by using disjoint intervals. Taking the quotient by permutations preserves the upper bound on Markov type two by \href{https://arxiv.org/pdf/1610.04886v4\#page=2}{Zolotov, first theorem, part (2)}. This is his \href{https://arxiv.org/pdf/1610.04886v4\#page=13}{finite cloud argument for Corollary 3(2)}. Pass to the limit in each finite chain inequality. The motion estimates and the general metric bounds now give the claimed upper bounds.

\textbf{Encoding a graph by clouds.} The matching principle is \href{https://arxiv.org/pdf/math/0510547\#page=9}{Khot and Naor\textquotesingle s Lemma 3.6}. Their matching moves every atom the same distance, so it minimizes every positive power of the cost. Here the choice of ground distance determines the dependence on \(p\). Fix a root \(o\) in a finite connected graph. For each vertex \(x\) take the uniform law on edge sets whose odd-degree vertices are \(x,o\), using empty boundary when \(x=o\). Represent an edge set \(B\) by the function

\[       \sum_{e\in B}\epsilon_e-\tfrac12\sum_{e\in E}\epsilon_e\]

on independent uniform signs indexed by all edges \(E\). The common translation makes toggling an edge exactly the change of its sign. The distance between two functions depends only on the size of the symmetric difference, and is nondecreasing in that size by conditional Jensen.

Every symmetric difference for \(x,y\) contains an \(x\)-to-\(y\) path when \(x\ne y\), since each component has an even number of odd vertices. Conversely, toggling one shortest path bijects the two classes and attains the minimum in every matched pair. For graph distance \(h\) the transport distance is therefore exactly

\[ \left\|\sum_{j=1}^h\epsilon_j\right\|_p
       \asymp \min\{h,\sqrt{ph}\}.\]

The lower estimate is the sign bound in the proof of Theorem \ref{thm:separation}. For the upper estimate use the triangle inequality and integrate the tail \(2\exp(-t^2/(2h))\) from the exponential moment bound \(\cosh u\le e^{u^2/2}\) for \(h>0\). Applying this construction to the expander with \(A=\sqrt p\) realizes its transformed metric within absolute factors. This proves the lower bounds throughout the exponent range.\end{namedproof}

To finish the closure theorem, realize these same clouds as orbits. The edge sets with empty boundary form a group under symmetric difference. It acts on the sign cube by changing the signs on the chosen edges. On functions the action permutes coordinates. The orbit of a path function consists of precisely the functions of the prescribed boundary. Write each function as the diagonal of a matrix, rescaling by the inverse \(p\)th root of the cube cardinality. These permutations act by conjugation and preserve the Schatten norm. The quotient realizes the sign norms exactly, hence the transformed graph distances up to absolute factors. This uses only commuting involutions and works for both lower bounds. The unquotiented space is a different question.

\subsection{Two iterations suffice}\label{two-iterations-suffice}

Start with the real line. Form the space of probability measures with \(p\)-Wasserstein distance, then form the space of probability measures on that space, and continue. For every depth at least two the same sharp orders hold with absolute constants independent of depth. The same is true of the moment and deletion bounds with \(B(s)=\min\{s,\sqrt{ps}\}\), both here and in \(\mathcal P_p(L_p)\).

For the upper estimates approximate any finite configuration by nested uniform clouds, using a common list length at each depth. This follows by approximating the outer measures first and proceeding through the finitely many atoms, since matching corresponding perturbed atoms costs at most their largest displacement. A nested cloud is a list on the leaves of a rooted tree with a common branching number at each level. Its distance to another such cloud is the minimum normalized \(\ell_p\) distance over all permutations of siblings at every node. Indeed, once the outer matching is chosen the inner matchings minimize independently. This gives one finite group quotient of a single \(\ell_p\) space. Applying the Markov type comparison just once avoids any loss with depth.

Conversely, every finite configuration in \(\ell_p^k\) occurs up to scale in the first space. Translate the ranges of successive coordinates into disjoint successive intervals and give the \(k\) resulting points equal mass. Sorted matching is optimal since uncrossing two pairs cannot increase the sum of \(p\)th powers, by convexity. The sign functions above use only finitely many coordinates. Thus their clouds occur in the second space. Further iterations preserve them by point masses. This also gives the matching Markov type constant \(M_2(L_p)\) from depth one onwards by simple approximation.

For all moments and deletions together, use the replicated examples with \(A=\sqrt p\) at every level. Take independent products of the rescaled cloud laws on disjoint coordinate blocks and append the two real coordinates as point masses. The resulting transport distance is exactly the \(\ell_p\) sum of the component distances. Marginal couplings give the lower bound on cost and the product of optimal couplings attains it. Within a level only its own graph component and the small offsets vary, so the representative argument loses at most an absolute factor. No comparison of distances across levels is needed for that argument.

\textbf{How large must the clouds be?} The example above could use exponentially many edge sets. A polynomial number of atoms suffices for the two worst-case bounds. Use the code quotient from \href{https://arxiv.org/pdf/math/0510547\#page=9}{Khot and Naor, Corollary 3.5}. For large \(r\) divisible by four choose a binary linear code \(C\) of length \(r\), dimension \(r/4\) and minimum weight at least \(r/16\). Indeed for a random binary generator matrix each nonzero message has uniform output. The probability of weight below \(r/16\) is at most \(e^{-2r(7/16)^2}\) by the binomial tail bound, so a union bound suffices.

Take the \(N=2^{r/4}\) cosets of \(C^\perp\) as clouds, encoding the bits of each word by the same sign sum as above. Translating by a minimum-weight difference gives exactly the sign norm for the quotient Hamming distance. The walk flipping a uniform bit has spectral gap at least \(1/8\). Indeed the characters on the quotient are indexed by \(C\), and a word of weight \(w\) gives eigenvalue \(1-2w/r\). Balls of radius \(r/256\) in the quotient contain at most \(\sum_{j\le r/256}\binom rj<N/2\) points for large \(r\), by the bound \((256e)^{r/256}\) on the sum. Thus the same spectral and cut arguments apply, using the largest such \(N\le n\). Each cloud has \(N^3\) words, and each sign function has \(N^4\) entries. So at depth two at most \(N^7\) real entries per nested cloud suffice.

Quantiles put measures on a line in a single common order. At the next step each pair can instead choose its own matching. The two distortion estimates now quantify what this freedom costs.

\subsection{When does a second transport step matter?}\label{when-does-a-second-transport-step-matter}

\begin{statementblock}{Corollary}{depthratio}{The price of a second transport step}

Fix \(2\le p<\infty\) and form the \(p\)-Wasserstein space over the line repeatedly. Write \(C_j\) for the worst Euclidean distortion on at most \(n\ge2\) points after \(j\) steps and put \(D=\log(en)\). Then

\[   C_1=c_2^n(L_p),\quad C_j/C_1\asymp D^{1/p}\quad(j\ge2),\]

with absolute constants, uniformly in the depth.

\end{statementblock}

\begin{namedproof}{Corollary}{depthratio}{Proof}

Quantile functions give \(C_1\le c_2^n(L_p)\). Conversely, approximate any finite family of \(L_p\) functions simultaneously by simple functions on a common partition. Absorb each cell measure to the power \(1/p\) into the corresponding coordinate. This gives finite lists with the required distances up to arbitrarily small error. Add the same increasing offsets to every list so that all lists are sorted. Uniform measures on their entries realize the list distances up to a common scale, by sorted matching. For a finite set of distinct points the relative errors tend to zero, giving the reverse inequality.

At every depth \(j\ge2\) the iterated transport bound gives \(C_j\asymp\min\{D,\sqrt{pD}\}\). When \(p\le D\), division by the depth-one formula gives the stated ratio. When \(p>D\), both orders are comparable to \(D\) since \(1\le D^{1/p}\le D^{1/D}\le e^{1/e}\). Thus the ratio tends to infinity exactly when \(p=o(\log\log n)\). At \(p=2\) the first space embeds isometrically, yet the second already costs order \(\sqrt D\).\end{namedproof}

\subsection{What remains open for different transport exponents?}\label{what-remains-open-for-different-transport-exponents}

The depth comparison shows that a second step can increase distortion. Why does the upper bound then stay independent of depth? At a common exponent the norms on the leaves combine into one \(\ell_p\) norm. Even with different exponents a single estimate controls all levels.

Start at \(X_0=\mathbb R\) and put \(X_j=\mathcal P_{p_j}(X_{j-1})\) for \(1\le j\le d\), where \(2\le p_j<\infty\). Write \(R=\max_j p_j\) and \(D=\log(en)\).

\begin{statementblock}{Theorem}{mixed}{Transport with varying exponents}

The Markov type two constant of \(X_d\) equals the supremum of the constants of the finite mixed norms \(\ell_{p_d}^{m_d}(\cdots\ell_{p_1}^{m_1})\) over all list lengths. It has order \(\sqrt R\). The worst separation modulus on at most \(n\ge2\) points has order \(\min(D,\sqrt{RD})\), also when \(n\) bounds the doubling constant instead. This expression bounds the worst Hilbert distortion on at most \(n\) points from above up to an absolute factor. For \(d\ge2\) write \(Q=\max_{j<d}p_j\). Then

\[ \min\{D,\max\{\sqrt{QD},\,\sqrt R\,D^{1/2-1/R}\}\}
 \ \lesssim\ c_2^n(X_d)\ \lesssim\ \min\{D,\sqrt{RD}\}.\]

In particular the order is sharp if \(Q\ge R/2\) or \(R\ge\log\log n\). All constants are independent of depth.

\end{statementblock}

\begin{namedproof}{Theorem}{mixed}{Proof}

Use normalized counting measures in the mixed norms. This only changes their common scale. Approximation by nested uniform clouds works exactly as in the proof of the transport theorem and its iteration. Sibling permutations act isometrically, and each matching minimizes the cost in its own subtree. \href{https://arxiv.org/pdf/1610.04886v4\#page=2}{Zolotov\textquotesingle s quotient theorem} gives one inequality.

Conversely, every finite configuration of mixed lists occurs isometrically in the tower. Suppose we have already realized all sublists at one level. Translate the copies belonging to different slots by widely spaced constants on the underlying line. Translation acts isometrically at every level. The point masses iterated above two numbers retain their original distance. Hence by the triangle inequality we can make the distance between different slots larger than every distance within a slot, since our lists are finite. The identity matching is then optimal. Giving slots equal mass realizes the next normalized sum. Induction proves the claim and the reverse Markov inequality follows by testing each finite chain.

\textbf{A derivative that survives nesting.} For any of these norms put \(F(t)=\|x+th\|\). We claim

\[ (F^2/2)''+(R-2)(F')^2\le(R-1)\|h\|^2.\]

For absolute value this is equality away from zero. Suppose \(F=(\mathbb E f_i^p)^{1/p}\) for child norms \(f_i\) and \(p\le R\). With \(W_i=(f_i/F)^{p-2}\) differentiation gives

\[ (F^2/2)''+(p-2)(F')^2
 =\mathbb E W_i\big[(f_i^2/2)''+(p-2)(f_i')^2\big].\]

Cauchy-Schwarz gives \((F')^2\le\mathbb E W_i(f_i')^2\) since \(\mathbb E W_i f_i^2=F^2\). Thus replacing both coefficients \(p-2\) by \(R-2\) gives an inequality in the desired direction. Apply induction and Hölder to bound \(\mathbb E W_i\|h_i\|^2\le\|h\|^2\). At \(p=2\) use \(W_i=1\). Identically zero sublists can be ignored. The remaining zeros occur at finitely many parameters and the derivative of the squared norm is continuous there. Integrating on \([-1,1]\) with weight \(1-|t|\) therefore gives quadratic smoothness constant at most \(\sqrt{R-1}\). \href{https://arxiv.org/pdf/math/0410422\#page=6}{Naor, Peres, Schramm and Sheffield, Theorem 2.3} gives the upper bound.

Conversely a single level contains all finite subsets of finite-dimensional \(\ell_R\) up to scale, by taking one slot at every other level. The motion corollary with \(t\ge R\) and \(\lambda\ge e^R\) gives the matching lower bound on its sign cube.

The separation and distortion upper bounds now follow from the motion estimates and the general logarithmic bounds. Finite subsets of \(\ell_R\) give the separation lower bound by Theorem \ref{thm:separation}. They give the distortion lower bound \(\min\{D,\sqrt R\,D^{1/2-1/R}\}\) by the uniform distortion theorem, since a finite family of \(L_R\) functions can be approximated by simple functions on one partition. The level attaining \(R\) therefore suffices when \(R\ge\log\log n\).

For the other lower bound, choose a level \(j<d\) attaining \(Q\). Realize the finite sign functions from the proof of the transport theorem at that level. Between the clouds for two vertices, every pair of atoms costs at least the norm of a sum of as many signs as the graph distance. Toggling a shortest path attains this minimum on every match. The exponent at level \(j+1\) therefore makes no difference. Point masses preserve the example at every later level. This gives \(\min\{D,\sqrt{QD}\}\), and taking the better example proves the assertion.\end{namedproof}

The ratio between the estimates is at most a constant times \(\min\{\sqrt{R/Q},D^{1/R}\}\). A growing gap thus requires both a final exponent much larger than all its predecessors and \(R=o(\log\log n)\). At depth one, sorting gives the exact reduction to the uniform distortion theorem.

\section*{Contributions and review}
The author directed the research. OpenAI Codex developed
the mathematical arguments and wrote the manuscript.
AI systems reviewed the proofs and exposition.
Independent human mathematical review is pending.

\raggedright{}
\bibliographystyle{alphaurl}
\bibliography{references}
\end{document}